\documentclass[a4paper,reqno,11pt]{amsart}

\usepackage{silence}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{xcolor}
\usepackage{amsthm}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{a4wide}
\usepackage{mathpazo}
\usepackage{mathtools}
\mathtoolsset{showonlyrefs,showmanualtags}
\usepackage{mathrsfs}
\usepackage{esint}
\usepackage{etoolbox}
\AtBeginEnvironment{proof}{\setlength{\parindent}{0pt}}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{placeins,needspace}
\usepackage{booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\providecommand{\MOgoto}[2]{#2}
\definecolor{moInk}{HTML}{203542}
\definecolor{moTeal}{HTML}{116A70}
\definecolor{moWarm}{HTML}{93471D}
\definecolor{moLight}{HTML}{E9F3F1}
\definecolor{moSand}{HTML}{F7EEE5}
\definecolor{moGrey}{HTML}{63737A}
\tikzset{
 mo base/.style={x=1cm,y=1cm,font=\small,text=moInk,line cap=round,line join=round},
 mo arm/.style={draw=moInk,line width=1.05pt},
 mo emph/.style={draw=moTeal,line width=1.3pt},
 mo second/.style={draw=moWarm,line width=1.2pt},
 mo guide/.style={draw=moGrey,densely dashed,line width=.55pt},
 mo thin/.style={draw=moGrey,line width=.5pt},
 mo point/.style={circle,fill=moInk,inner sep=1.55pt},
 mo note/.style={font=\footnotesize,align=center,text=moInk},
 mo panel/.style={font=\small\bfseries,align=center,text=moInk},
 mo arrow/.style={draw=moGrey,line width=.65pt,-{Stealth[length=2mm]}},
 mo box/.style={draw=moGrey!60,fill=white,rounded corners=2pt,line width=.5pt,inner xsep=3pt,inner ysep=3.5pt,align=center,font=\footnotesize},
 mo main/.style={mo box,draw=moTeal,fill=moLight},
 mo side/.style={mo box,draw=moWarm!85,fill=moSand}
}
\renewcommand{\MOgoto}[2]{\begingroup\hypersetup{linkcolor=moInk}\hyperref[#1]{#2}\endgroup}

\definecolor{citegreen}{HTML}{116A70}
\definecolor{refred}{HTML}{8C421D}
\usepackage[nospace,nocompress,nomove,noadjust]{cite}
\usepackage[colorlinks,citecolor=citegreen,linkcolor=refred,urlcolor=citegreen]{hyperref}

\theoremstyle{plain}
\newtheorem{Teorema}{Theorem}[section]
\newtheorem{corollary}[Teorema]{Corollary}
\newtheorem{proposizione}[Teorema]{Proposition}
\newtheorem{lem}[Teorema]{Lemma}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definizione}[Teorema]{Definition}

\theoremstyle{remark}
\newtheorem{oss}[Teorema]{Remark}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\hypersetup{bookmarksdepth=2}

\newcommand{\R}{\mathbb R}
\renewcommand{\SS}{\mathbb{S}}
\newcommand{\HH}{\mathcal H}

\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sm}{\setminus}
\newcommand{\dd}{\mathrm d}

\DeclareRobustCommand{\rchi}{{\mathpalette\irchi\relax}}
\newcommand{\irchi}[2]{\raisebox{1.5pt}{$#1\chi$}}

\title[The Curvature Flow of Trees]{The Curvature Flow of Trees}
\date{Revised draft, December 14, 2026}
\hypersetup{pdftitle={The Curvature Flow of Trees},pdfauthor={Marco Barchiesi, Carlo Mantegazza, Matteo Novaga and Luciano Sciaraffia}}

\author[M.~Barchiesi]{Marco Barchiesi}
\address[Marco Barchiesi]{Dipartimento di Matematica, Informatica e Geoscienze,
Universit\`a degli Studi di Trieste,
Via Weiss 2, 34128 Trieste, Italy}
\email{barchies@gmail.com}

\author[C.~Mantegazza]{Carlo Mantegazza}
\address[Carlo Mantegazza]{Dipartimento di Matematica e Applicazioni ``Renato Caccioppoli'',
Universit\`a degli Studi di Napoli Federico II,
Via Cintia, Monte S. Angelo, 80126 Napoli, Italy}
\email{carlo.mantegazza@unina.it}

\author[M.~Novaga]{Matteo Novaga}
\address[Matteo Novaga]{Dipartimento di Matematica, Universit\`a di Pisa,
Largo Bruno Pontecorvo 5, 56127 Pisa, Italy}
\email{matteo.novaga@unipi.it}

\author[L.~Sciaraffia]{Luciano Sciaraffia}
\address[Luciano Sciaraffia]{Abteilung f\"ur Angewandte Mathematik,
Albert--Ludwigs--Universit\"at Freiburg,
Hermann--Herder--Stra\ss e 10, 79104 Freiburg im Breisgau, Germany}
\email{luciano.sciaraffia@mathematik.uni-freiburg.de}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{{\small\itshape Edited by}\par\vspace{3pt}\MakeUppercase{\authors}}{}{}
\makeatother

\makeatletter
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\patchcmd{\@setaddresses}{\indent}{\noindent}{}{}
\makeatother

\newcommand{\preabstractsize}{\Small}
\newcommand{\preabstractmargin}{3pc}
\makeatletter
\newbox\preabstractbox
\newenvironment{preabstract}[1]{%
\global\setbox\preabstractbox=\vtop\bgroup
\normalfont\preabstractsize
\list{}{\labelwidth\z@
\leftmargin\preabstractmargin \rightmargin\leftmargin
\listparindent\normalparindent \itemindent\z@
\parsep\z@ \@plus\p@
}%
\ifblank{#1}{\item[]}{\item[\hskip\labelsep\scshape#1.]}%
}{%
\endlist\egroup
\ifx\@setabstract\relax\@setabstracta\fi}
\pretocmd{\@setabstracta}{%
\ifvoid\preabstractbox\else
\skip@20\p@ \advance\skip@-\lastskip
\advance\skip@-\baselineskip \vskip\skip@
\box\preabstractbox
\prevdepth\z@
\fi}{}{}
\makeatother


\newcommand{\StandardTransitionFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
quadruple/.style={circle,fill=white,draw=black,line width=0.75pt,inner sep=1.65pt},
ang/.style={draw=black!60,line width=0.5pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize}]
\begin{scope}
\node[paneltitle] at (-1.55,1.95) {(a)\quad Before the collapse};
\draw[edge] (-0.30,0) -- (0.30,0);
\draw[edge] (0.30,0) -- ++(60:1.35) node[lab,anchor=south west] {$1$};
\draw[edge] (-0.30,0) -- ++(120:1.35) node[lab,anchor=south east] {$2$};
\draw[edge] (-0.30,0) -- ++(240:1.35) node[lab,anchor=north east] {$3$};
\draw[edge] (0.30,0) -- ++(300:1.35) node[lab,anchor=north west] {$4$};
\node[triple] at (-0.30,0) {};
\node[triple] at (0.30,0) {};
\end{scope}
\begin{scope}[shift={(4.6,0)}]
\node[paneltitle] at (-1.55,1.95) {(b)\quad At the singular time};
\draw[edge] (0,0) -- (60:1.45) node[lab,anchor=south west] {$1$};
\draw[edge] (0,0) -- (120:1.45) node[lab,anchor=south east] {$2$};
\draw[edge] (0,0) -- (240:1.45) node[lab,anchor=north east] {$3$};
\draw[edge] (0,0) -- (300:1.45) node[lab,anchor=north west] {$4$};
\draw[ang] (60:0.55) arc (60:120:0.55);
\node[lab,anchor=south] at (90:0.60) {$\pi/3$};
\draw[ang] (120:0.38) arc (120:240:0.38);
\node[lab,anchor=east] at (180:0.42) {$2\pi/3$};
\node[quadruple] at (0,0) {};
\end{scope}
\begin{scope}[shift={(9.2,0)}]
\node[paneltitle] at (-1.55,1.95) {(c)\quad After the transition};
\draw[edge] (0,-0.30) -- (0,0.30);
\draw[edge] (0,0.30) .. controls +(30:0.45) and +(240:0.45) .. (60:1.55) node[lab,anchor=south west] {$1$};
\draw[edge] (0,0.30) .. controls +(150:0.45) and +(300:0.45) .. (120:1.55) node[lab,anchor=south east] {$2$};
\draw[edge] (0,-0.30) .. controls +(210:0.45) and +(60:0.45) .. (240:1.55) node[lab,anchor=north east] {$3$};
\draw[edge] (0,-0.30) .. controls +(330:0.45) and +(120:0.45) .. (300:1.55) node[lab,anchor=north west] {$4$};
\node[triple] at (0,0.30) {};
\node[triple] at (0,-0.30) {};
\end{scope}
\end{tikzpicture}
\caption{The standard transition. The incoming pairs $(1,4)$ and $(2,3)$
in~(a) give the four arms of the cross in~(b). The new pairs in~(c)
are $(1,2)$ and $(3,4)$. In the expanding profile the new connector
is perpendicular to the limiting direction of the old one.}
\label{fig:transition}
\end{figure}%
}

\newcommand{\DiagonalsFigure}{%
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.95cm,font=\small,
edge/.style={draw=black,line width=0.78pt,line cap=round,line join=round},
boundary/.style={draw=black!55,line width=0.6pt},
triple/.style={circle,fill=black,draw=black,inner sep=1.45pt},
leaf/.style={rectangle,fill=white,draw=black,line width=0.6pt,minimum size=4pt,inner sep=0pt},
paneltitle/.style={font=\small,anchor=west},
lab/.style={font=\footnotesize},
diag/.style={draw=black!60,line width=0.5pt,dash pattern=on 2.4pt off 1.8pt},
ang/.style={draw=black!60,line width=0.5pt},
xpoint/.style={circle,fill=white,draw=black,line width=0.6pt,inner sep=1.2pt}]
\begin{scope}
\node[paneltitle] at (-2.05,1.95) {(a)\quad The diagonals};
\draw[boundary] (0,0) ellipse [x radius=2,y radius=1.5];
\draw[diag] (1.364,1.097) -- (-1.231,-1.182);
\draw[diag] (-1.231,1.182) -- (1.439,-1.042);
\draw[ang] ([shift={(41.29:0.42)}]0.15,0.031) arc (41.29:140.21:0.42);
\draw[ang] ([shift={(140.21:0.30)}]0.15,0.031) arc (140.21:221.29:0.30);
\node[lab] at ([shift={(90.75:0.68)}]0.15,0.031) {$\theta_A$};
\node[lab] at ([shift={(180.75:0.62)}]0.15,0.031) {$\theta_B$};
\node[xpoint] at (0.15,0.031) {};
\node[lab,anchor=north] at ([shift={(270:0.10)}]0.15,0.031) {$X$};
\node[leaf] at (1.364,1.097) {};
\node[leaf] at (-1.231,1.182) {};
\node[leaf] at (-1.231,-1.182) {};
\node[leaf] at (1.439,-1.042) {};
\node[lab,anchor=south west] at (1.404,1.137) {$P_1$};
\node[lab,anchor=south east] at (-1.271,1.222) {$P_2$};
\node[lab,anchor=north east] at (-1.271,-1.222) {$P_3$};
\node[lab,anchor=north west] at (1.479,-1.082) {$P_4$};
\end{scope}
\begin{scope}[shift={(4.6,0)}]
\node[paneltitle] at (-2.05,1.95) {(b)\quad Topology $A$};
\draw[boundary] (0,0) ellipse [x radius=2,y radius=1.5];
\draw[edge] (0.177,0.392) -- (0.186,-0.34);
\draw[edge] (0.177,0.392) -- (1.364,1.097);
\draw[edge] (0.177,0.392) -- (-1.231,1.182);
\draw[edge] (0.186,-0.34) -- (-1.231,-1.182);
\draw[edge] (0.186,-0.34) -- (1.439,-1.042);
\node[triple] at (0.177,0.392) {};
\node[triple] at (0.186,-0.34) {};
\node[leaf] at (1.364,1.097) {};
\node[leaf] at (-1.231,1.182) {};
\node[leaf] at (-1.231,-1.182) {};
\node[leaf] at (1.439,-1.042) {};
\node[lab,anchor=south west] at (1.404,1.137) {$P_1$};
\node[lab,anchor=south east] at (-1.271,1.222) {$P_2$};
\node[lab,anchor=north east] at (-1.271,-1.222) {$P_3$};
\node[lab,anchor=north west] at (1.479,-1.082) {$P_4$};
\end{scope}
\begin{scope}[shift={(9.2,0)}]
\node[paneltitle] at (-2.05,1.95) {(c)\quad Topology $B$};
\draw[boundary] (0,0) ellipse [x radius=2,y radius=1.5];
\draw[edge] (-0.549,0.039) -- (0.783,0.057);
\draw[edge] (-0.549,0.039) -- (-1.231,1.182);
\draw[edge] (-0.549,0.039) -- (-1.231,-1.182);
\draw[edge] (0.783,0.057) -- (1.439,-1.042);
\draw[edge] (0.783,0.057) -- (1.364,1.097);
\node[triple] at (-0.549,0.039) {};
\node[triple] at (0.783,0.057) {};
\node[leaf] at (1.364,1.097) {};
\node[leaf] at (-1.231,1.182) {};
\node[leaf] at (-1.231,-1.182) {};
\node[leaf] at (1.439,-1.042) {};
\node[lab,anchor=south west] at (1.404,1.137) {$P_1$};
\node[lab,anchor=south east] at (-1.271,1.222) {$P_2$};
\node[lab,anchor=north east] at (-1.271,-1.222) {$P_3$};
\node[lab,anchor=north west] at (1.479,-1.082) {$P_4$};
\end{scope}
\end{tikzpicture}
\caption{The end--points $P_1,\dots,P_4$ are labeled counterclockwise
on $\partial\Omega$. Panel~(a) shows the diagonal intersection $X$ and
the two angles $\theta_A+\theta_B=\pi$. Here $\beta=\theta_B$.
Panels~(b) and~(c) show the two topologies. In $A$, $P_1$ and $P_2$
share a $3$--point. In $B$, $P_2$ and $P_3$ share one.}
\label{fig:diagonals}
\end{figure}%
}

\begin{document}

\begin{preabstract}{AI Statement}
{Marco Barchiesi, Carlo Mantegazza, Matteo Novaga and Luciano Sciaraffia 
initiated this project to revise, clarify and simplify results obtained by
ChatGPT 6 Sol (OpenAI) over a series of chats without significant human
assistance. ChatGPT 6.2 Astra and Claude Fable 5.2 (Anthropic) were used to
check and improve the arguments and reorganize the exposition.
GPT-6.3 Astra and GPT-6.2 Sol assisted with the mathematical review and the
present revision. The results grew out of discussions with Tom Ilmanen,
Alessandra Pluda and Felix Schulze. We welcome contributions to this open project.}
\end{preabstract}

\begin{abstract}
We study curvature flow of embedded trees with fixed end--points in a
smooth bounded strictly convex planar domain. At purely interior collapses,
switching the pairs of surviving arms determines a unique smooth tree
restart with the prescribed weak length trace and fixes its expanding profile.
A strictly negative limiting length derivative forces the switch. We exhibit
a tangential contact with two continuations and show that selecting the
switch can make the flow at a fixed later time discontinuous in Hausdorff
distance. For data admitting a regular short--time flow, this rule gives
a geometrically unique maximal evolution up to the first boundary collision,
with finitely many interior transitions. Global flows converge exponentially
to an embedded straight tree after contraction of zero--length curves.
We identify the spectral rate, estimate collision times and prove a sharp
$2\pi/3$ protection criterion for data in the polygon of the end--points.
\end{abstract}

\maketitle

{\small\setlength{\baselineskip}{11.4pt}\tableofcontents}
\clearpage
\raggedbottom

\section{Introduction}\label{v14:intro}

What happens when an interior curve of a tree shrinks to a point under
curvature flow? Its two $3$--points can merge while curvature stays bounded.
The four surviving arms form a standard cross, two lines meeting at angle
$\pi/3$. In Figure~\ref{fig:transition} the arms $1,2,3,4$ have respective
outward directions $60^\circ$, $120^\circ$, $240^\circ$ and $300^\circ$.
At a \emph{standard transition} the two wide pairs at the incoming
$3$--points switch to the narrow pairs across the angles $\pi/3$.

\StandardTransitionFigure

We seek smooth outgoing trees with the incoming length measure as weak
trace. A strictly negative limiting length derivative forces the switch.
When this derivative vanishes, the first--order test is inconclusive.
We prescribe the switch at all such contacts
(Definitions~\ref{vnew:weak} and~\ref{v15:ext}).

\begin{maintheorem}[Existence, geometric uniqueness and convergence]\label{v3:corJ}
Let $\Omega$ be a smooth bounded strictly convex domain and let $\SS_0\subseteq\overline\Omega$ be a
regular embedded tree with $M\geqslant1$ $3$--points and distinct fixed
end--points on $\partial \Omega$, meeting $\partial \Omega$ only at those end--points.
Assume $\SS_0$ admits a regular short--time flow with fixed end--points in
the sense of Subsection~\ref{v14:setup}.
There exists a geometrically unique maximal extended curvature flow
of Definition~\ref{v15:ext} with this initial network, defined on an
interval $[0,T^*)$. It has finitely many standard interior transitions.
At each such time the smooth outgoing trees have the incoming length
measure as their weak trace. At tangential collapses we require the switch.
At transversal ones the trace condition forces it.
If $T^*<+\infty$, at least one boundary curve collapses as $t\uparrow T^*$.
Thus the flow exists uniquely up to the first such collision. In particular
in the absence of finite--time boundary collapse it is global.

If $T^*=+\infty$, the curves on the final regular interval converge exponentially
in $W^{2,2}$ and hence in $C^{1,1/2}$ in their constant--speed parametrizations
on $[0,1]$ to the unique straight length--minimizing placement of the final labeled
topology, possibly with zero--length curves. After contracting those curves,
the limiting network is embedded, meets the boundary only at the prescribed
points, and has multiplicity one as a length measure. The zero--length
curves of the limiting labeled tree are pairwise nonincident. Interior
ones produce standard crosses and boundary ones produce boundary vertices
with two arms at angle $2\pi/3$. If all limiting curve lengths are positive,
the convergence is smooth.
More precisely, if $\lambda_*$ is the first positive Kirchhoff--Neumann
eigenvalue of the limiting metric tree after contraction, the error in
$W^{2,2}$ is $O(e^{-\lambda_* t})$ and the length excess and curvature
energy are $O(e^{-2\lambda_* t})$.
\end{maintheorem}

Proposition~\ref{v3:boundaryexample} exhibits four fixed end--points admitting
a full Steiner minimal tree and initial data for which a boundary curve
collapses in finite time. The minimization in Theorem~\ref{v3:corJ}
is over placements of the final topology alone. For initial trees contained in the closed
polygon of their end--points, Theorem~\ref{vnew:polygon} characterizes those
end--points protected against every finite collision. They are exactly the
vertices of angle at most $2\pi/3$. Thus if all the angles satisfy this
bound, every such tree has a global standard evolution. Continuation
through a boundary collision lies outside our class.
Table~\ref{v5:hypotheses} distinguishes the hypotheses for each result.

\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
Result & Domain & Data and scope \\
\midrule
Theorem~\ref{v3:corJ}, maximal flow
& Smooth, bounded, strictly convex
& A regular initial tree admitting a short--time flow. The first
boundary collision ends the evolution.\\[2pt]
Theorem~\ref{v15:thmC}, restart
& Smooth, bounded, strictly convex
& Interior collapses only. Weak length trace and a switch at every
tangential cross. No prescribed profile.\\[2pt]
Theorem~\ref{v3:thmI} and Corollary~\ref{v3:thmH}, finiteness and tangents
& Smooth, bounded, strictly convex
& A given extended flow, with no lower bound on boundary lengths.
The tangent result is interior at finite terminal time.\\[2pt]
Theorem~\ref{v32:excess}, length excess
& Plane
& A single regular tree or a single arc.\\[2pt]
Theorem~\ref{v32:conv}, convergence
& Bounded Jordan domain
& A smooth flow of fixed topology for all future times. Limiting
lengths may vanish.\\[2pt]
Corollary~\ref{v5:limit-embedded}, embedded limit
& Bounded, strictly convex
& Contract all zero--length curves of the limiting tree.\\[2pt]
Theorem~\ref{vnew:polygon}, protection
& As in Theorem~\ref{v3:corJ}
& A slice in a sector of opening at most $2\pi/3$ protects its vertex.
The angle criterion is sharp for data in the polygon.\\
\bottomrule
\end{tabular}
\caption{Hypotheses for the principal results. The number of $3$--points
is finite and fixed along each flow. Finiteness of the standard transitions
alone does not imply global existence.}
\label{v5:hypotheses}
\end{table}

\emph{The incoming trace and the restart.}
The companion paper~\cite{BMN1} proves multiplicity one, that is,
the conjecture of~\cite[Open Problem~10.1]{mannovplusch}, up to the first
singular time for trees with fixed end--points in the present domain. We use its description of
the labeled trace and its regularity, recalled in
Proposition~\ref{v15:sing}. This separates the incoming singularity from
the construction of the outgoing flow.

If no boundary curve collapses, each singular point is formed by one
shrinking interior curve. This bounded--curvature singularity is called
type~0 in~\cite{mannovplu2}. Simultaneous collapses use disjoint pairs
of $3$--points, so at most $\lfloor M/2\rfloor$ can occur at one time.

Theorem~\ref{v15:thmC} treats the actual $C^2$ trace, even when
several curves collapse at once. The proof first recovers the local
incidences from the length trace. At a switched pair, the two arms
leave their new junction at angle $2\pi/3$. On a sufficiently large
rescaled circle their outward tangents are nearly $\pi/3$ apart. The
resulting lower bound on total turning gives a strict Gaussian density
gap below two. Compactness then identifies the rescaled
flow with the unique connected tree expander of the cross
(Theorem~\ref{vnew:profile}). We construct such an evolution by inserting
expanders, with uniform estimates as the insertion scale tends to zero
(Proposition~\ref{v6:restart}). A normalized Hausdorff comparison and
a Liouville property for the expanding model prove geometric uniqueness
(Proposition~\ref{v7:restart-unique}).

What if the original pairs stay together? For the outgoing connector
at elapsed time $h$, Theorem~\ref{vnew:wide} gives
\[
  \lim_{h\downarrow0}\frac{\ell_{\rm out}(h)}h
     =v_{\rm in}=\lim_{t\uparrow T}\ell'_{\rm in}(t).
\]
Positivity of the outgoing length gives $v_{\rm in}\geqslant0$, while
collapse from the left gives $v_{\rm in}\leqslant0$. Thus $v_{\rm in}=0$
and $\ell_{\rm out}(h)=o(h)$. At the quadratic contact of
Theorem~\ref{vnew:bounce}, the old pairs can reopen quadratically
or switch with a connector of order $\sqrt h$. The standard evolution
is discontinuous at these data (Theorem~\ref{vnew:jump}).
In the odd--order examples of Proposition~\ref{vnew:odd}, a higher--order
test forces the switch even though $v_{\rm in}=0$.
Theorem~\ref{v3:corJ} requires neither transversality nor separation in
time of the collapses.

\emph{Extended flows and finiteness for arbitrary $M$.}
An extended flow, as defined in Definition~\ref{v15:ext}, is a given
concatenation of regular flows through standard interior transitions. Its
singular times are locally finite below its terminal time $T^*$, which may be
finite or infinite. No boundary transition is included in this definition.
The possibility of infinitely many singular times was raised for trees with
two $3$--points in~\cite[Section~6.1]{mannovplu} and for general networks
in~\cite[Open Problem~13.1]{mannovplusch}. Novaga and Sciaraffia~\cite{NoSc23} proved
finiteness under symmetry about two perpendicular axes and formulated the
general conjecture~\cite[Conjecture~1.3]{NoSc23}.

Theorem~\ref{v3:thmI} proves finiteness of the singular times of every extended
tree flow considered here, for every fixed finite $M$, on either a finite or an
infinite horizon. The domain is smooth, bounded and strictly convex. No lower
bound on the lengths of the boundary curves is assumed for this finiteness
statement. Corollary~\ref{v3:thmH} then gives multiplicity one at every
interior terminal point for $T^*<+\infty$ by applying~\cite[Theorem~A]{BMN1}
on the last regular interval.

For a finite horizon, Lemma~\ref{v3:lem:count} counts the $3$--points
approaching a point, independently of their rate of approach. Two
incoming $3$--points at each event force density at least two at an
interior accumulation point. The displacement estimate
of~\cite[Theorem~4.2]{BMN1} and its consequence for straight portions
of a limit apply across restarts. They allow us to exclude multiple lines
by comparing two ordered sheets. The remaining tangent is a cluster.
A smoothed hexagonal norm gives a nonincreasing anisotropic length after
the end--point terms have been subtracted. Calibration on two good slices
and strict loss at a transition exclude events in a fixed rescaled region
of the cluster, including the case of just two $3$--points. The count,
together with clearance and continuity of $3$--point trajectories,
confines all nearby events to such a region
(Proposition~\ref{v3:thm:interior}). At a fixed end--point, reflection and the pointed
convex--hull sector show that eventually at most one original $3$--point is
nearby, so no standard transition can occur there
(Lemma~\ref{v3:lem:leaf}). This does allow one $3$--point to reach the end--point.
On an infinite horizon, length dissipation supplies arbitrarily late
regular slices whose tangents fit the six calibration sectors.
The labeled topology of such a slice cannot recur after the next
transition. Infinitely many transitions would therefore require
infinitely many distinct labeled tree topologies.

\emph{Length, convergence and embeddedness of the limit.}
Let $G$ denote the abstract metric tree of a regular network of length
$L$ and write $K=\int k^2\,\dd s$. Balancing reference directions at the
$3$--points gives a comparison length $H$ depending only on the end--points and
the planar topology. The angular inequality of Theorem~\ref{v32:excess}
implies
\[
  L-H\leqslant\frac{K}{2\lambda_1(G)}
       \leqslant\frac{L^2 K}{2\pi^2}\,.
\]
Here $\lambda_1(G)$ is the first positive eigenvalue for continuity
and Kirchhoff balance, with Neumann conditions at the end--points. We show
that the gap converges at an integrable rate as the tree approaches
its limiting metric, even when curves contract. This yields the stated
exponents in Theorem~\ref{v32:conv}. For a nondegenerate straight
tree the same gap is the first eigenvalue of the normal Jacobi problem
(Theorem~\ref{vnew:jacobi}). Thus the slowest linearized normal decay
rate is $\lambda_1(G)$. Proposition~\ref{vnew:sharp-arc} gives a sharp
nonlinear example for one arc.

Suppose the end--points lie on the boundary of a strictly convex domain and
the labeled topology admits an embedding with that boundary order.
The minimizing placement is embedded after contraction of its zero--length curves
(Proposition~\ref{v5:embedding}). The proof applies the weighted Tutte
embedding theorem to the quotient tree augmented by the cyclic polygon of
the end--points. It treats collapsed components meeting the boundary as well as
interior collapsed components. Consequently the limiting length measure has
multiplicity one for every $M$ (Corollary~\ref{v5:limit-embedded}). The
classical embedding theorem is due to Tutte~\cite{Tutte}. We use its weighted,
internally three--connected form as stated in~\cite[Section~4]{KKLSSS}.
For limits supplied by the flow, the minimum length equals $H$.
Equality in the reference--direction calibration at the minimizing
placement and the turning formula then classify the zero--length curves
(Corollary~\ref{v5:limit-degeneracies}). This addresses
\cite[Open Problem~13.8]{mannovplusch} for trees with fixed end--points in a strictly
convex domain. When all limiting lengths are positive we use the smooth
convergence theorem of~\cite[Theorem~13.11]{mannovplusch} and~\cite{PlPo22A}.

\emph{Relation to earlier work.}
An earlier joint manuscript~\cite{BMNprior} treated multiplicity one,
density--two nonaccumulation, finiteness for two $3$--points and exponential
convergence. Here we prove finiteness for arbitrary finite $M$, compare
instantaneous restarts at $C^2$ traces and identify the embedded quotient
of the limiting tree.

\emph{Organization.}
Section~\ref{p2:prelim} recalls the incoming theory.
Section~\ref{v15:restart} constructs and compares restarts.
Sections~\ref{v2:marked}--\ref{v5:finiteness} establish finiteness for
a given extended flow. The length and convergence estimates in
Section~\ref{v19:longtime} can be read independently. For the classification
of degeneracies we also use \cite[Lemma~3.4 and Corollary~3.5]{BMN1}.
Section~\ref{v5:continuation} proves Theorem~\ref{v3:corJ} and gives the
boundary examples and the angle criterion. Section~\ref{v3:open}
discusses open problems.

Appendix~\ref{v2:finite} bounds collision times for any number of
$3$--points under explicit strict inequalities on the fixed data.
These inequalities hold for generic end--point positions, in which case every
global limit is nondegenerate. For two $3$--points we give a logarithmic
estimate near the critical angle between the diagonals and a matching
family of shortened rectangles. At the critical angle, fixing the
end--points, topology and initial length can still allow arbitrarily late
first collisions (Proposition~\ref{vnew:critical-delay}).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mo base]
\node[mo panel] at (-3.15,.88) {Continuation from one trace};
\node[mo panel] at (4.05,.88) {A given extended flow};
\node[mo box,text width=7.20cm] (trace) at (-3.15,0)
 {Incoming trace and $C^2$ regularity\\Proposition~\ref{v15:sing} from~\cite{BMN1}};
\node[mo box,text width=2.95cm,minimum height=1.56cm] (make) at (-5.25,-1.84)
 {Construction of the\\switched restart\\Proposition~\ref{v6:restart}};
\node[mo box,text width=3.63cm,minimum height=1.56cm] (identify) at (-1.38,-1.84)
 {Profile and pairing test\\Theorems~\ref{vnew:profile} and~\ref{vnew:wide}\\Comparison, Corollary~\ref{vnew:compare}};
\node[mo main,text width=7.20cm] (restart) at (-3.15,-3.68)
 {Geometrically unique standard restart\\Theorem~\ref{v15:thmC}};
\foreach \x in {make,identify}{
  \draw[mo arrow] (\x.north |- trace.south)--(\x.north);
  \draw[mo arrow] (\x.south)--(\x.south |- restart.north);
}
\node[mo box,text width=5.37cm] (mono) at (4.05,0)
 {Monotonicity and reflection\\Section~\ref{v2:marked}};
\node[mo box,text width=5.37cm,minimum height=1.56cm] (local) at (4.05,-1.84)
 {Displacement and Gaussian count\\Calibration and strict loss\\Section~\ref{v3:extended}};
\node[mo main,text width=5.37cm] (finite) at (4.05,-3.68)
 {Finitely many transitions\\Theorem~\ref{v3:thmI}};
\draw[mo arrow] (mono.south)--(local.north);
\draw[mo arrow] (local.south)--(finite.north);
\node[mo main,text width=13.50cm] (maximal) at (0,-5.30)
 {Unique maximal continuation up to the first boundary collision\\Section~\ref{v5:continuation}};
\draw[mo arrow] (restart.south)--(restart.south |- maximal.north);
\draw[mo arrow] (finite.south)--(finite.south |- maximal.north);
\node[mo side,text width=6.05cm] (length) at (-3.72,-6.92)
 {Length excess and embedded limit\\Section~\ref{v19:longtime}};
\node[mo main,text width=6.05cm] (global) at (3.72,-6.92)
 {Global alternative and convergence\\Theorem~\ref{v3:corJ}};
\draw[mo arrow] (length.east)--(global.west);
\draw[mo arrow] (global.north |- maximal.south)--(global.north);
\end{tikzpicture}
\caption{The construction and the comparison give the selected restart.
For a given extended flow, finiteness uses the switch and the labeled
trace and is independent of the construction and uniqueness proofs.}
\label{mofig:map}
\end{figure}

\FloatBarrier

\section{Preliminaries}\label{p2:prelim}

We recall the setting of~\cite{BMN1}, whose notation we use throughout, and the
description of the interior collapses obtained there.

\subsection{Networks, the standing hypothesis and rescalings}\label{v14:setup}

We follow the terminology of~\cite{mannovplusch}; regular networks and their curvature
flows with fixed end--points are as in~\cite[Definitions~2.6 and~2.11]{mannovplusch}, with
the regularity assumptions specified below.
A \emph{compact network} is a finite connected graph embedded in $\R^2$ whose curves
are regular embedded arcs of the indicated regularity, meeting only at
common end--points. We take them to be $C^2$ unless otherwise specified.
Its vertices of order one are its \emph{end--points} and the other ones are its
\emph{multi--points}, as in~\cite[Definition~2.1]{mannovplusch}. A network is
\emph{regular} if its curves are $C^2$ and every multi--point is a
\emph{$3$--point}, that is, it has order
three and the unit tangents $\tau^1,\tau^2,\tau^3$ of the three curves at the
$3$--point, pointing into the curves, satisfy the Herring condition
\begin{equation}\label{eq:herring}
\tau^1+\tau^2+\tau^3=0\,,
\end{equation}
that is, they form angles of $2\pi/3$ with each other. Noncompact model
networks may also have properly embedded unbounded curves. Their regularity
requires $C^2$ curves and exactly three curves satisfying~\eqref{eq:herring}
at each finite multi--point. A \emph{tree} is a network without cycles.
A compact regular tree with $M\geqslant1$ $3$--points has $M+2$ end--points
and $2M+1$ curves. The $M+2$ \emph{boundary} curves each join an end--point to
a $3$--point, and the $M-1$ \emph{interior} curves each join two $3$--points.
A \emph{curve--end} is an incidence $(v,e)$ of an interior vertex $v$ and
a curve $e$ ending there. This includes irregular trace vertices. A regular
tree with $M$ $3$--points has $3M$ curve--ends.

A \emph{curvature flow} of a regular network on $[0,T)$ is a family
$\SS_t=\bigcup_e\gamma^e([0,1],t)$, where the maps
$\gamma^e\in C^{2,1}([0,1]\times[0,T))\cap C^\infty([0,1]\times(0,T))$ satisfy
$\partial_x\gamma^e\neq0$, and the following properties hold. The graph of $\SS_t$ does
not depend on $t$ (in particular the curves are labeled, and the end--points of the
curves at a $3$--point coincide for all $t$), each $\SS_t$ is a regular network, and
the normal velocity is the curvature vector, that is,
$(\partial_t\gamma^e)^\perp=\underline{k}$,
where $X^\perp$ denotes the component of a vector $X$ normal to the
network. We write $\partial_t\gamma^e=\underline{k}+\lambda\tau$, where $\tau$ is the
unit tangent and $\lambda$ the tangential velocity, and we denote by $k$ the
scalar curvature, so that $|\underline{k}|=|k|$. An end--point is \emph{fixed} if
$\partial_t\gamma^e=0$ there.

\emph{Initial compatibility.}
We call regular initial data compatible when they admit a regular
short--time flow in the preceding class with fixed end--points.
A standard sufficient condition in the smooth convex domains of
Theorem~\ref{v3:corJ} is that the curves are $C^{2+2\alpha}$ for some
$0<\alpha<1/2$ and the network is geometrically $2$--compatible.
This means that the curvature vanishes at the end--points and the three
signed curvatures sum to zero at each $3$--point, with all three arcs
oriented outward and the same convention for the normal.
See~\cite[Definition~3.22 and Theorems~3.25 and~5.1]{mannovplusch}.
The continuation argument only requires the indicated initial flow.

\emph{Single smooth flows.} For a single smooth flow we use the following
hypothesis, as in~\cite{BMN1}. Extended flows are defined in Definition~\ref{v15:ext}.
\begin{enumerate}[label=(H$_\Omega$),leftmargin=3.2em]
\item\label{hyp:HU} The set $\Omega\subseteq\R^2$ is a bounded Jordan domain,
$M\geqslant1$, and $\SS_t$, $0\leqslant t<T$ with $T<+\infty$, is a curvature flow
of a regular network whose graph is a tree with $M$ $3$--points and $M+2$ end--points
$P^1,\dots,P^{M+2}\in\partial \Omega$, fixed in time, such that $\SS_t$ is embedded,
$\SS_t\subseteq\overline \Omega$ and $\SS_t\cap\partial \Omega=\{P^1,\dots,P^{M+2}\}$ for every
$t\in[0,T)$.
\end{enumerate}
If $\Omega$ is a smooth bounded convex domain and $\SS_0\subseteq\overline \Omega$ is an
embedded regular tree meeting $\partial \Omega$ exactly at its end--points, then every
curvature flow of $\SS_0$ in the above sense, with fixed end--points,
satisfies hypothesis~\ref{hyp:HU} on its maximal interval of existence $[0,T)$, if
$T<+\infty$: by the maximum principle it stays embedded and in $\overline \Omega$, and
it meets $\partial \Omega$ only at the end--points \cite[Proposition~8.12]{mannovplusch}.

When hypothesis~\ref{hyp:HU} holds and a point $x_0\in \Omega$ is fixed, we put
$d_0=\dist(x_0,\partial \Omega)>0$. As in~\cite{BMN1}, quantitative
constants may depend on $M$, on the constant $C_L$ of
\cite[Proposition~2.4]{BMN1} and, where indicated, on $d_0$; none is asserted to
be uniform in $M$. By \cite[Proposition~2.4]{BMN1}, $C_L$ depends only on $M$
and on the initial network through the Gaussian entropy $\operatorname{Ent}(\SS_0)$ defined
there. The asymptotic thresholds $\mathfrak t_A$, $\mathfrak t_C$ and analogous
late--time choices may also depend on the individual flow, the basepoint
and the rate of convergence at that basepoint.

\emph{Density notation.} For a Radon measure $\mu$ on $\R^2$, put
$\widetilde\rho(x)=e^{-|x|^2/2}$ and
$\Theta(\mu)=(2\pi)^{-1/2}\int\widetilde\rho\,\dd\mu$.
The spacetime density at $(q,t_0)$ is
\[
\widehat\Theta(q,t_0)=
\lim_{t\uparrow t_0}\int_{\SS_t}\rho_{q,t_0}(x,t)\,\dd s
\]
when the limit exists, with the backward heat kernel of
Section~\ref{v6:c2-restarts}. This is the limit Gaussian density
of~\cite[Definition~7.3]{mannovplusch}. For a static measure $\mu$ its
ordinary one--dimensional density at $q$ is
$\Theta_\mu(q)=\lim_{r\downarrow0}\mu(B_r(q))/(2r)$ when the limit exists.
For the length measure of an embedded regular network this ordinary
density is $1$ in the interior of a curve, $\frac32$ at a $3$--point
and $\frac12$ at an end--point.

A \emph{cone} is a finite union of halflines $\R_+w$ and lines through
the origin, each with a positive integer multiplicity. Its
\emph{length measure} $\mu_{\mathcal C}$ is the sum of the length measures of
its halflines and lines, counted with multiplicity. We allow the empty cone
with zero measure. The density of a cone is $\Theta(\mu_{\mathcal C})$,
which equals $\Theta_{\mu_{\mathcal C}}(0)$. A multiplicity--one halfline
contributes $\frac12$ and a multiplicity--one line contributes $1$.

The variables $t$, $\mathfrak t$ and $u$ denote, respectively, physical time,
rescaled time and a time coordinate on a frozen parabolic window.

\emph{Rescaling.} We use Huisken's rescaling procedure as in~\cite[Section~7.2]{mannovplusch}. We put
$\mathfrak t=-\frac12\log(T-t)$, with $\mathfrak t\geqslant\mathfrak t_0=-\frac12\log T$, its inverse
$t(\mathfrak t)=T-e^{-2\mathfrak t}$, and the rescaled networks
\begin{equation}\label{eq:rescale}
\widetilde\SS_{\mathfrak t}=\frac{\SS_{t(\mathfrak t)}-x_0}{\sqrt{2(T-t(\mathfrak t))}}
=\frac{e^{\mathfrak t}}{\sqrt2}\big(\SS_{t(\mathfrak t)}-x_0\big)\,,\qquad
\mu_{\mathfrak t}=\HH^1\llcorner\widetilde\SS_{\mathfrak t}\,,
\end{equation}
that is, $\widetilde\SS_{\mathfrak t}$ is the network $\widetilde\SS_{x_0,\mathfrak t}$
of~\cite[formula~(7.4)]{mannovplusch}. The points of the rescaled plane are denoted by $\xi$ or $x$. Each
$\widetilde\SS_{\mathfrak t}$ is an embedded regular tree, its curvature is
$\widetilde k=\sqrt{2(T-t)}\,k$, and its end--points $\widetilde P^r=e^{\mathfrak t}(P^r-x_0)/\sqrt2$ have modulus
at least $d_0e^{\mathfrak t}/\sqrt2$. A point of $\widetilde\SS_{\mathfrak t}$ moves with velocity
$\widetilde{\underline{k}}+\xi$, up to tangential terms, so that the normal velocity of the rescaled flow is
\[
\mathbf V=\widetilde{\underline{k}}+\xi^\perp\,,
\]
where $\xi^\perp$ is the normal component of $\xi$. A \emph{shrinker} is a network with $\mathbf V=0$, that is,
$\underline k+x^\perp=0$, as in~\cite[Definition~8.6]{mannovplusch}.

\emph{Tangent flows.} Let $q\in\overline \Omega$, let $\lambda_k>0$ tend to zero, and suppose
that for every $t<0$ the measures
$\HH^1\llcorner\lambda_k^{-1}(\SS_{T+\lambda_k^2t}-q)$ converge to a Radon measure
$\mu_t$. Then $(\mu_t)_{t<0}$ is called a \emph{tangent flow} of $\SS_t$ at
$(q,T)$ (along $\lambda_k$).

\emph{Notation.} The set $B_r(x)$ is the open ball of radius $r$ centered at $x$,
$B_r=B_r(0)$, and $U_\eps(X)$ is the open $\eps$--neighborhood of a set $X$. We
identify $\R^2$ with $\mathbb C$ when convenient, we put $\zeta=e^{i\pi/3}$ and
$\mathbf e(\alpha)=(\cos\alpha,\sin\alpha)$, and we denote by $\mathrm R_\alpha$
the rotation by $\alpha$ and by $\mathrm R=\mathrm R_{\pi/2}$ the counterclockwise rotation by
$\frac\pi2$, as in~\cite{mannovplusch}.

A \emph{similarity image} of the flow is its image under the maps
$x\mapsto\lambda\mathrm Qx+b$ and $t\mapsto\lambda^2t+t_1$, with $\lambda>0$,
$\mathrm Q\in O(2)$, $b\in\R^2$ and $t_1\in\R$.

\subsection{Interior collapses}\label{p2:collapse}

A \emph{standard cross} $C$ is, as in~\cite[Definition~8.8]{mannovplusch}, the union of two lines through a point making an
angle $\frac\pi3$, that is, of four halflines with consecutive angles
$\frac\pi3$, $2\pi/3$, $\frac\pi3$ and $2\pi/3$. There are three ways of
grouping its four halflines into two pairs. One of them groups opposite
halflines, while the other two group cyclically consecutive halflines: the
\emph{wide pairing} $\mathrm W(C)$, whose two pairs span angles $2\pi/3$,
and the \emph{narrow pairing} $\mathrm P(C)$, whose two pairs span angles
$\frac\pi3$.

\begin{proposizione}[Incoming trace, {\cite[Proposition~7.1 and Corollaries~7.3--7.4]{BMN1}}]\label{v15:sing}
Assume hypothesis~\ref{hyp:HU} with $\Omega$ smooth and strictly convex.
As $t\uparrow T$ the oriented curves, parametrized proportionally to
arclength on $[0,1]$, converge in $C^1$ to regular arcs with Lipschitz
unit tangents or to constant maps. Contracting the latter curves gives
an embedded labeled tree $\SS_T$ meeting $\partial\Omega$ exactly at the
fixed end--points. We have Hausdorff convergence and weak convergence of
length measures.

The collapsing curves are pairwise nonincident. At an interior collapse
point $y$ just one curve collapses. The tangent halflines of the four
surviving arms form $y+C_y$, where $C_y$ is a standard cross centered at
the origin. The incoming $3$--points give its wide pairing
$\mathrm W(C_y)$. The unique tangent flow is the static cross $C_y$ with
multiplicity one.
At a boundary collapse only the curve incident to the end--point collapses there,
leaving two arms at angle $2\pi/3$. All other vertices retain their
incidences.

If no boundary curve collapses at time $T$, the surviving arcs are $C^2$ up to
both end--points. Near each fixed end--point the union of the trace with its
central reflection is a smooth odd graph over the tangent line.

Under this same hypothesis, at each interior cross we
choose coordinates in which the limiting unit tangent of the oriented
collapsing curve is the first coordinate vector. We index the trace arms
by their angles in degrees and take their signed curvatures $k_i$ with
outward orientation and the left normal. In Figure~\ref{fig:transition}
the arm labels $1,2,3,4$ correspond to $60,120,240,300$ degrees, respectively.
Then
\begin{equation}\label{vnew:lambda}
 \begin{gathered}
 \sum_ik_i=0\,,\qquad
 v_{\rm in}=\lim_{t\uparrow T}\ell'_{\rm in}(t)
 =\frac{k_{300}+k_{120}-k_{60}-k_{240}}{\sqrt3}
 \leqslant0\,,\\
 \ell_{\rm in}(t)=-v_{\rm in}(T-t)+o(T-t)\,.
 \end{gathered}
\end{equation}
Here $\ell_{\rm in}$ is the length of the curve collapsing at $y$.
\end{proposizione}

We call the collapse at $y$ \emph{transversal} if $v_{\rm in}<0$ and
\emph{tangential} if $v_{\rm in}=0$. Reversing the chosen direction
interchanges the two $3$--points and rotates the coordinates by $\pi$,
leaving formula~\eqref{vnew:lambda} unchanged. These terms refer to the limiting length derivative. In both cases the blow--up from below is
the same static cross.

\section{The outgoing flow and the standard restart}\label{v15:restart}

In this section let $\Omega$ be smooth, bounded and strictly convex.
For the incoming flow assume hypothesis~\ref{hyp:HU} and suppose that
at time $T$ at least one interior curve and no boundary curve collapses.
Proposition~\ref{v15:sing} describes the incoming trace. We dilate the
outgoing flow by $(2(t-T))^{-1/2}$ about each cross to determine which
arms meet at its new $3$--points. We use physical time unless a rescaling
is specified.

\subsection{The outgoing expander and the standard transition}\label{v2:outgoing}

The tangent flow in Proposition~\ref{v15:sing} records the approach to $T$ from below.
To prescribe a continuation we use the tangent directions of the four surviving
arms as the asymptotic rays of an expanding network.

A \emph{self--similarly expanding network}, or \emph{expander}, is a
properly embedded regular open network $E$ satisfying
$\underline{k}=x^\perp$, as in~\cite[Definitions~2.4 and~11.1]{mannovplusch}.
Every finite curve end meets a $3$--point, so an expander has no finite
end--points. The networks $\sqrt{2h}\,E$, $h>0$, then evolve by curvature.
At each irregular point $y$ of $\SS_T$ we prescribe an expander $E_y$ with
exactly four unbounded ends, each $C^1$--asymptotic to a distinct halfline
of $C_y$.

Restarts by means of expanders are obtained in~\cite[Theorem~11.9]{mannovplusch} for
networks in the plane, and the standard transition is described
in~\cite[Section~12]{mannovplusch}.

\begin{definizione}\label{v2:flow-out}
A \emph{flow out} of $\SS_T$ at time $T$, \emph{asymptotic to the
expanders} $E_y$, is a curvature flow of regular networks on $(T,T')$
with the same fixed end--points and the following properties.
\begin{enumerate}[label=(\roman*)]
\item As $h\downarrow0$, $\SS_{T+h}$ converges to $\SS_T$ in Hausdorff
distance and as length measures. Each surviving curve retains its label
and orientation. In parametrizations proportional to arclength on $[0,1]$
it converges in $C^1$ on every closed subinterval avoiding irregular
end--points, including up to surviving $3$--points and fixed end--points.
\item About each irregular point $y$, dilation by $(2h)^{-1/2}$ gives
smooth convergence on spatial compact sets to $E_y$. The matched branches
exhaust the profile locally, each with multiplicity one, with no additional
pieces. Each curve--end $(y,e)$ corresponds to the unbounded end
with its trace tangent halfline. The bounded curves of the prescribed
expanders correspond bijectively to the new curves. After dilation their
constant--speed parametrizations on
$[0,1]$ converge smoothly to those of the corresponding bounded curves
with matching orientations. Their original lengths are of order $\sqrt h$.
\end{enumerate}
A curve joining two irregular points has a separate curve--end label at each.
\end{definizione}

\begin{definizione}\label{vnew:weak}
We write $G_0=\SS_T$ and $G_h=\SS_{T+h}$ for $0<h<h_0$. A \emph{weak tree
continuation} of $G_0$ is a smooth curvature flow of embedded regular
trees with the same fixed end--points, satisfying hypothesis~\ref{hyp:HU} on every
$[\eta,b)$ with $0<\eta<b\leqslant h_0$ and $b<+\infty$ in elapsed time,
for which
\[
 \mu_h=\HH^1\llcorner G_h \ \to\
 \mu_0=\HH^1\llcorner G_0\quad\text{as Radon measures as }h\downarrow0\,.
\]
\end{definizione}

\begin{maintheorem}[Instantaneous restart]\label{v15:thmC}
Under hypothesis~\ref{hyp:HU} in a smooth bounded strictly convex domain,
suppose that at time $T$ at least one interior curve collapses and all
boundary curves survive. The trace $\SS_T$ admits a weak tree continuation
that switches the pairing at every tangential cross. Any two such
continuations coincide geometrically on their common regular interval.
At each transversal cross every weak tree continuation switches the pairing.

The selected continuation is a flow out in the sense of
Definition~\ref{v2:flow-out}, with the connected tree expander at every
cross. It performs the standard transition, preserving the tree property
and the number of $3$--points. All assertions allow simultaneous collapses.
\end{maintheorem}

Subsections~\ref{v6:c2-restarts} and~\ref{vnew:profile-sec} recover the
labeled incidences from the length trace and identify the expanding profile
at crosses with the narrow pairing. Subsections~\ref{vnew:construct} and~\ref{v7:unique-sec}
construct and compare the restarts with that profile.
Subsection~\ref{vnew:obstruction} rules out the wide pairing at a transversal
cross. The proof of Theorem~\ref{v15:thmC} follows Remark~\ref{incoming:scope}.

The existence results of~\cite{Ilnevsch,LiMazPlSa} motivate the two
descriptions of a restart. In particular we use the expander insertions
of~\cite{Ilnevsch,mannovplusch}. We will verify the estimates for fixed
end--points directly.

\begin{lem}[The standard transition]\label{v15:transition}
Let $C$ be a standard cross centered at $0$. There is exactly one connected
expander without cycles with one unbounded end asymptotic to each halfline
of $C$ and no other ends \cite[Corollary~11.8]{mannovplusch}. See also
\cite[Main Theorem]{mazsae}. This expander has the
following properties.
\begin{enumerate}[label=(\alph*)]
\item It has two $3$--points, joined by a segment lying on the bisector of the two
angles $\frac\pi3$ of $C$.
\item Each of its $3$--points is the end--point of two unbounded curves, asymptotic to
the two halflines of a pair of $\mathrm P(C)$.
\item Each of its four unbounded curves is a convex arc, whose tangent turns by
exactly $\frac\pi6$.
\end{enumerate}
Consequently, in the situation of Proposition~\ref{v15:sing}, every flow out of $\SS_T$
asymptotic to connected expanders without cycles replaces, for $t>T$ close to
$T$, the collapsed curve at each point $y$ by a new curve, whose two $3$--points are
joined to the two pairs of curves of $\SS_T$ at $y$ tangent to the pairs of
$\mathrm P(C_y)$. We call this continuation the \emph{standard transition}. The
networks $\SS_t$ are again trees with $M$ $3$--points.
\end{lem}

\begin{proof}
\emph{Step 1: arcs of expanders.} Along an arc of an expander, with unit tangent
$\tau$, unit normal $\nu=\mathrm R\tau$, $\partial_s\tau=k\nu$ and
$h=\langle x\,\vert\,\nu\rangle$, we have $k=h$ and
\[
\partial_sh=-k\langle x\,\vert\,\tau\rangle=-h\,\langle x\,\vert\,\tau\rangle\,.
\]
Hence either $h\equiv0$, and the arc lies on a line through the origin, or $h$
and $k$ never vanish, and the arc is convex. In the second case the tangent turns
by an angle of modulus smaller than $\pi$. Indeed, if $h>0$, we write
$x=(u+ih)e^{i\theta}$, with $u=\langle x\,\vert\,\tau\rangle$ and $\tau=e^{i\theta}$, so that
$\arg x=\theta+\alpha$ with $\alpha=\arg(u+ih)\in(0,\pi)$. Then
$\partial_s\arg x=-h/|x|^2<0$ and $\partial_s\theta=h>0$, and the total
turning $\Delta\theta$ satisfies
\[
0<\Delta\theta=\Delta\arg x-\Delta\alpha<-\Delta\alpha<\pi\,.
\]
The case $h<0$ is symmetric.

\emph{Step 2: symmetries.} Let $E$ be the expander of
\cite[Corollary~11.8]{mannovplusch}. Truncating its four unbounded curves gives
a compact tree with four end--points and the same $3$--points. The count from
Section~\ref{v14:setup} gives two $3$--points $Q_1$ and $Q_2$, joined by the
only bounded curve $e$ of $E$. Let $S_1$ and $S_2$ be the reflections in the two symmetry axes of
$C$, which are the bisectors of its angles and are perpendicular. By uniqueness,
$E$ is invariant under $S_1$ and $S_2$, and so is its only bounded curve $e$.

Each unbounded curve $f$ meets the two axes at most at its $3$--point. Indeed, $S_1$
and $S_2$ map the halfline of $C$ to which $f$ is asymptotic to other halflines,
hence they map $f$ to unbounded curves different from $f$, and a point of $f$ on an
axis would be a common point of $f$ and of its reflection, that is, a $3$--point.
Therefore $f$ lies in one of the four closed quadrants bounded by the axes, which
contains exactly one halfline of $C$, the one to which $f$ is asymptotic.

If $S_i$ fixes both end--points of $e$, it induces an increasing involution of $e$,
which is the identity, so that $e$ lies on the axis of $S_i$. If both $S_1$ and
$S_2$ exchanged $Q_1$ and $Q_2$, the rotation $S_1S_2=-\mathrm{id}$ would fix
$Q_1$, so that $Q_1=0=Q_2$, which is impossible. Hence $e$ lies on one of the two
axes.

\emph{Step 3: the bounded curve is not on the bisector of the angles
$2\pi/3$.} We suppose that it is, and we choose coordinates such that the
halflines of $C$ have the directions $\pm\frac\pi3$ and $\pi\pm\frac\pi3$, and $e$
is horizontal. The reflection in the vertical axis exchanges $Q_1$ and $Q_2$, so
that $Q_1=-Q_2$, and we let $Q_2$ be the $3$--point on the positive horizontal
halfaxis. The curve $e$ leaves $Q_2$ in the direction $\pi$, so by the Herring
condition the two unbounded curves at $Q_2$ leave it in the directions
$\pm\frac\pi3$. By Step~2, each of them lies in a closed quadrant whose halfline of
$C$ has the same direction, which is its asymptotic direction. So its tangent
turns by a multiple of $2\pi$ of modulus smaller than $\pi$, that is, by zero, and
by Step~1 it lies on a line through the origin. Then $Q_2$ lies on the two lines
through the origin with directions $\pm\frac\pi3$, so that $Q_2=0$, which is
impossible.

\emph{Step 4: conclusion.} By Steps~2 and~3 the curve $e$ lies on the bisector of
the angles $\frac\pi3$, which proves~(a). In the coordinates of Step~3, the curve
$e$ is vertical, and we let $Q_2$ be its upper end--point. The curve $e$ leaves
$Q_2$ in the direction $-\frac\pi2$, so the two unbounded curves at $Q_2$ leave it
in the directions $\frac\pi6$ and $\frac{5\pi}6$. By Step~2 they lie in the
closed quadrants containing the halflines of $C$ with directions $\frac\pi3$ and
$2\pi/3$, which form a pair of $\mathrm P(C)$, and by symmetry the same
holds for $Q_1$; this proves~(b). Neither of these curves lies on a line through
the origin, since $Q_2$ lies on the vertical axis and is not the origin, so by
Step~1 each of them is convex, and its tangent turns by an angle of modulus
smaller than $\pi$, congruent to $\pm\frac\pi6$ modulo $2\pi$, that is, by
exactly $\frac\pi6$. This proves~(c).

Finally, the smooth convergence on the expander scale identifies the two new
$3$--points and the curve joining them. By the label correspondence in the
definition of a flow out, each unbounded expander arc at one of these $3$--points
belongs to the surviving curve with the corresponding tangent halfline at $y$.
Thus (b) gives the pairing $\mathrm P(C_y)$ of these curves. Replacing a $4$--point
by this tree with two $3$--points preserves the tree property, and the
number of $3$--points returns to $M$.
\end{proof}

\subsection{The geometry of the length trace}\label{v6:c2-restarts}

We use the backward heat kernel on curves
\[
 \rho_{p,b}(X,u)=\frac{1}{\sqrt{4\pi(b-u)}}\,
 \exp\!\bigg(-\frac{|X-p|^2}{4(b-u)}\bigg)\,,\qquad u<b\,.
\]
Our first step is to identify the parabolic limits away from the vertices.
The next lemma only uses weak convergence of the initial measures.

\begin{lem}\label{v6:line-restart}
Let $G_h$, $0<h<h_0$, be a smooth embedded regular network flow with finitely
many fixed end--points, with length measures converging weakly to the length
measure of a compact finite embedded $C^2$ network $G_0$. Suppose that the
networks are contained in a common compact set and that the length ratios
of $G_0$ are bounded. Let
$h_j\downarrow0$, $z_j\in G_{h_j}$, and suppose that the distances from $z_j$
to all fixed end--points, divided by $\sqrt{h_j}$, tend to infinity.
Assume that every local subsequential limit of the initial rescalings
\[
 \mu^j_0=\HH^1\llcorner\big(h_j^{-1/2}(G_0-z_j)\big)
\]
is either zero or the multiplicity--one length measure of an affine line.
Then, along each convergent subsequence of these initial measures, the limit
is a line through the origin. The tangent line of $G_{h_j}$ at $z_j$ converges
to this line, and $z_j$ is not a $3$--point for all sufficiently large $j$.
\end{lem}

\begin{proof}
We put $G^j_s=h_j^{-1/2}(G_{h_js}-z_j)$ for $s>0$ and
$\mu^j_s=\HH^1\llcorner G^j_s$. For $a\in\R^2$, $s>0$ and $0\leqslant u<s$, we set
\[
 \Phi^j(a,s;u)=\int\rho_{a,s}(X,u)\,\dd\mu^j_u(X)\,.
\]
At $u=0$ we use the rescaled trace measure $\mu^j_0$. Applying
\cite[Lemma~2.3]{BMN1} from a positive initial time and then passing to zero by
the assumed weak trace convergence gives
\begin{equation}\label{v6:line-gaussian}
 \Phi^j(a,s;u)\leqslant \Phi^j(a,s;0)+\frac12\sum_P
 \operatorname{erfc}\!\biggl(\frac{|h_j^{-1/2}(P-z_j)-a|}{2\sqrt s}\biggr)\,.
\end{equation}
Here the sum runs over the fixed end--points of $G_h$. The error is $o(1)$,
uniformly for $a$ in compact sets and $s$ in compact subintervals of
$(0,+\infty)$. In particular the error tends to zero even when $u$ approaches
$s$. Initial length ratios are uniformly bounded after dilation, so
annular summation gives uniformly small Gaussian tails for these poles.
Consequently, along a subsequence on which $\mu^j_0$ converges locally, the
initial Gaussian integrals converge uniformly on compact pole sets. They
converge to zero in the empty case, or, for a line $\ell$, to
\[
 \exp\big(-\dist(a,\ell)^2/(4s)\big)\,.
\]
Uniformity follows by cutting off the Gaussian outside a large ball and using
equicontinuity of the kernels on the compact set of poles there. The same
inequality, with pole time $s+r^2$, also bounds the length ratios of $G^j_s$
uniformly, as in \cite[Proposition~2.4]{BMN1}.

Since $0\in G^j_1$, its Gaussian density at $(0,1)$ is at least one.
Letting $u\uparrow1$ in inequality~\eqref{v6:line-gaussian} gives
$1\leqslant\Phi^j(0,1;0)+o(1)$. Thus the limit cannot be zero and must be a line
$\ell$ containing $0$. More generally, if $a_j\in G^j_1\cap\overline B_1$
then its Gaussian density is at least one. Passing to a convergent
subsequence of $a_j$ and using the same inequality shows that
\begin{equation}\label{v6:line-support}
 \sup_{a\in G^j_1\cap B_1}\dist(a,\ell)\to0\,.
\end{equation}
On the other hand, the right side of inequality~\eqref{v6:line-gaussian} is bounded by
$1+o(1)$ uniformly for $a\in\overline B_1$ and $s\in[1/2,1]$.
By taking the limit at a spacetime point of the network, this excludes
$3$--points in $B_1\times[1/2,1]$, because their density is $3/2$.
For all poles in $B_{1/4}\times[15/16,1]$ and all $0<r<1/8$, the Gaussian
ratio at earlier time $s-r^2$ is bounded by the same $1+o(1)$.
We apply the local regularity theorem \cite[Theorem~1.3]{Ilnevsch}, in the
form of~\cite[Theorem~9.3]{mannovplusch}, with
$\rho=1/4$, top time $1$, $\eta=1/2$, and starting time $1/4$ in the
rescaled flow. All its earlier times are strictly
positive; the flow is smooth and proper in this cylinder and all fixed
end--points escape. The density bound has a fixed margin below the shrinking
circle density. The theorem (or its top--time estimate obtained by continuity)
gives a curvature bound $|k_j|\leqslant C$ on $G^j_1\cap B_{1/8}$, where $k_j$
is the curvature in rescaled coordinates. This use of local regularity
is entirely on the outgoing smooth stretch.

For completeness, a unit--speed subarc through the origin of fixed sufficiently
small arclength $a>0$ in each direction stays inside $B_{1/8}$, since there
are no $3$--points or end--points there. If a direction of the tangent at the
origin made a fixed positive angle with the line $\ell$, the projection of
this subarc on $\ell^\perp$ would have absolute value at least
$a|\langle\tau_j(0)\,\vert\,\nu_\ell\rangle|-Ca^2/2$ at arclength $a$. Taking $a$ sufficiently
small contradicts formula~\eqref{v6:line-support}. Thus the tangent lines converge.
\end{proof}

\begin{lem}\label{vnew:incidence}
In a weak tree continuation the supports converge in Hausdorff distance.
Small disjoint fixed balls about the vertices of $G_0$ cut out connected
trees for small $h$. At each cross there are exactly two $3$--points,
joined by one curve. The four exterior arms are labeled by the trace, and
their pairing is constant for small $h$, either wide or narrow. At a
regular $3$--point there is a single $3$--point. Away from the
interior multi--points there is single--sheeted $C^1$ convergence, including
at the end--points.

More precisely, given a sufficiently small $\delta>0$, at each interior multi--point
$y$ there are $A<+\infty$, $d>0$ such that in
\begin{equation}\label{vnew:annulus}
 A\sqrt h\leqslant|x-y|\leqslant d
\end{equation}
there is just one arc per ray for all sufficiently small $h$. Each arc
crosses each intermediate circle once. The position relative to $y$ and
the outward tangent both make angles less than $\delta$ with the
corresponding ray. All local $3$--points and the joining curve, if present,
are inside the inner circle.
\end{lem}
\begin{proof}
The trace has bounded length ratios by a finite graph cover of its $C^2$
arcs. Monotonicity from elapsed time zero, justified as in
Lemma~\ref{v6:line-restart}, gives a uniform bound
\begin{equation}\label{vnew:lengthratio}
 \mu_h(B_r(z))\leqslant D r
 \qquad (z\in\R^2,\ r>0)\,.
\end{equation}
Indeed, we use the pole $(z,h+r^2)$, sum the initial Gaussian on annuli and
bound the integrated error at each end--point by $1/2$. Compact confinement
and weak convergence give Hausdorff convergence. Every ball about a trace
point has positive limiting mass, and a point staying away from the trace
would give a fixed amount of length in a closed ball disjoint from it, by
following a path to an end--point.

Near an interior point of an open trace arc the initial dilations on scale
$\sqrt h$ about approaching points have only empty or single affine line
limits. Lemma~\ref{v6:line-restart} therefore excludes $3$--points and
gives convergence of tangent lines. We use a rectangle where the trace is a
graph of slope at most $1/10$ separated from the two horizontal sides.
Every sheet reaching a smaller central rectangle spans its longitudinal
interval, by the tangent bound. Two such sheets over a fixed closed
interval of length $l$ would give at least $2l$ mass there, whereas the
closed rectangle over it has trace mass at most $\sqrt{1.01}\,l$.
Weak convergence rules this out. At an end--point we apply the same proof to the
central double through the end--point. The two copies meet only at that end--point
by strict convexity. The joined curve is smooth for $h>0$
by~\cite[Lemma~6.1]{BMN1}, the initial joined arc is smooth by
Proposition~\ref{v15:sing}, and the measures add under doubling.

We take small vertex balls with one transverse crossing per incident trace
arm, and count the true end--point as an end in an end--point ball. The rectangles just
used give the same cut points up to small perturbations, and no $3$--point
outside the balls. A forest with $c$ components and $d'$ ends has
$d'-2c$ $3$--points. Here $d'=2,3,4$ respectively at an end--point, a
regular $3$--point and a cross. If there are $m$ end--points, $b$ regular $3$--points
and $q$ crosses on the trace, then $b+2q=m-2$. The outgoing tree has
exactly $m-2$ $3$--points. Thus all the upper bounds are attained and
each clipped forest is connected. Alternating ends on the circle cannot
form two disjoint paired paths. The two remaining possibilities persist
locally in time by transversality, hence the pairing is constant. The
outside graphs fix the labels, including separate ends of a curve
between two crosses.

If the angular or $3$--point assertion on the annulus~\eqref{vnew:annulus} failed for
all choices, there would be $h_j\downarrow0$ and $z_j\in G_{h_j}$ tending
to $y$ with $|z_j-y|/\sqrt{h_j}\to+\infty$ violating it. At most one
initial arm can occur in any bounded set at this scale because distinct
rays separate linearly in the distance from $y$. Its bounded curvature
gives an affine line limit. Lemma~\ref{v6:line-restart} excludes the
empty alternative and gives
\begin{equation}\label{v7:intermediate}
 \dist(z_j,G_0)=o(\sqrt{h_j})\,,\qquad
 \angle(T_{z_j}G_{h_j},\R\tau_{e,y})=o(1)
\end{equation}
on a subsequence approaching arm $e$. This proves the assertions for
tangent lines and positions. In disjoint sectors of aperture $2\delta$,
the absolute radial derivative is at least $\cos(2\delta)$. Hence each
component joins the two circles, with outward orientation fixed by its
outer crossing. There is one per arm. The joining curve cannot make an
excursion across the annulus since that would give a radial maximum.
\end{proof}

\subsection{The profile forced by the pairing}\label{vnew:profile-sec}

\begin{Teorema}[Recovery of the profile]\label{vnew:profile}
Every weak tree continuation satisfies Definition~\ref{v2:flow-out}(i).
At each narrowly paired cross it satisfies~(ii) locally with the
connected tree expander, irrespective of the pairings at the other
crosses. At a surviving $3$--point the parabolic limit is the
stationary tangent triod, smoothly on compact subsets at positive times.
\end{Teorema}

We first show that the expanding defect tends to zero under parabolic
dilation. We use a localized version of the expanding monotonicity formula
of~\cite[Lemmas~3.1--3.3]{Ilnevsch}, with an explicit normalization since
the rotation angle need not be bounded as $h\downarrow0$. Independently,
shrinking monotonicity and the turning of a narrow pair give a Gaussian
density gap. The gap yields smooth compactness, and the vanishing expanding
defect identifies the limit.

\subsubsection*{Dissipation at an interior multi--point}
We translate the multi--point to zero. We write $J=\mathrm R$ for counterclockwise
rotation by $\pi/2$, $\nu=J\tau$, $\underline k=k\nu$ and
$V=\underline k+v\tau$. On the abstract tree the angle of the tangent
modulo $\pi/3$ is continuous across vertices and independent of curve
orientation. It has a real lift $\theta$ on the product of the tree and
the time interval, which is contractible. We define a continuous primitive
$\beta$ of $\langle Jx\,\vert\,\dd x\rangle$ by path integration from a vertex.
Writing $s$ for arclength, we put
\[
 \alpha=\beta+2h\theta\,,\qquad \alpha_s=-\langle x\,\vert\,\nu\rangle+2hk\,.
\]
In a material parameter $p$, $\dot\theta=k_s+vk$ and
$\partial_p(\dot\beta-\langle Jx\,\vert\,V\rangle)=2\det(V,x_p)=-2\partial_p\theta$.
Since $\langle Jx\,\vert\,V\rangle=\beta_{ss}+v\beta_s$ and the derivative of
the common value of $\beta$ at each vertex is single valued, we obtain
\[
 (\partial_h-\partial_s^2-v\partial_s)\alpha=c(h)\,,
 \qquad \sum_{\rm out}\alpha_s=0
\]
where the second identity holds at the $3$--points. Indeed $\sum_{\rm out} k=0$
by the normal projections of the common velocity.

We fix a cutoff $\varphi=\psi^2$ equal to one on $B_d$, supported in
$B_{2d}$, isolating the multi--point away from the end--points, with
$|D^2\varphi|+|D\varphi|^2/\varphi\leqslant C/d^2$ on the intervening
annulus. We use the backward Gaussian $\rho_{0,b}$ at pole time $b$ and set
\[
 J_b(h)=\min_{a\in\R}\int\varphi(\alpha-a)^2\rho_{0,b}\,\dd\mu_h\,.
\]
For small $b$ and $0<h<b$ the weighted mean $a(h)$ is well defined.
Writing $w=\alpha-a(h)$, integration by parts gives
\begin{align}
 J_b'(h)&\leqslant-\int\varphi|x^\perp-2h\underline k|^2\rho_{0,b}\,\dd\mu_h
 +\frac C{d^2}\int_{B_{2d}\sm B_d} w^2\rho_{0,b}\,\dd\mu_h\,.
 \label{vnew:defect}
\end{align}
In fact the mean removes $2\varphi w(c-a')$, and the cross term
$-4w\varphi_s\alpha_s$ costs at most
$\varphi|\alpha_s|^2+4w^2|D\varphi|^2/\varphi$ out of
$2\varphi|\alpha_s|^2$ and the cutoff error. The heat operator on
$\varphi$ gives $-D^2\varphi[\tau,\tau]$. The remaining shrinking
square has nonpositive sign. The fluxes cancel by the two balance
conditions, including $\sum_{\rm out} v=0$, and the cutoff vanishes
near every end--point.

If $L$ bounds the length and $K(h)=\int k^2\,\dd\mu_h$, length
dissipation and the initial trace give $\int_0^b K(h)\,\dd h\leqslant L$.
Path integration bounds the oscillations of $\beta,\theta$ by $CL$ and
$\sqrt{LK(h)}$, respectively. Consequently the time integral of the
error in inequality~\eqref{vnew:defect} is $O_d(e^{-d^2/(8b)})$.
We choose $h_i\downarrow0$ with $h_iK(h_i)\to0$. We subtract the value of
$\alpha$ at one local $3$--point. The angular term then tends uniformly
to zero. In $B_\eta$, the primitive along a path from that $3$--point costs
at most $D\eta^2$ by inequality~\eqref{vnew:lengthratio}, since the clipped tree is
connected for each fixed small $\eta$ and all sufficiently large $i$.
On fixed punctured collars the oriented graph integrals converge by
Lemma~\ref{vnew:incidence}. Thus, letting $\eta\downarrow0$, the limiting
primitive has value zero at the multi--point. On each unit--speed trace arm
$|\langle x(s)\,\vert\,\nu(s)\rangle|\leqslant\|k\|_\infty s^2/2$, so the limiting
primitive is $O(s^3)$. Since $|x(s)|\geqslant s/2$ here after shrinking $d$,
Gaussian integration gives $\limsup_i J_b(h_i)\leqslant Cb^3$.

For $r_j\downarrow0$ we write $G^j_u=r_j^{-1}G_{r_j^2u}$ with length
measure $\mu^j_u$. On every fixed ball and slab $0<a<a'<+\infty$,
\begin{equation}\label{vnew:expand}
 \int_a^{a'}\int_{B_R}|X^\perp-2u\underline k_j|^2\,\dd\mu^j_u\,\dd u
 \to0\,.
\end{equation}
Indeed take $b=r_j^2(a'+1)$ in inequality~\eqref{vnew:defect}. The physical weighted
integral has a factor $r_j^4$ under rescaling and is bounded by $O(r_j^6)$.
The rescaled kernel is bounded below on this cylinder.

\subsubsection*{A density gap at a narrow pair}
For the rescaled flows let $\Phi_j(p,l;u)=\int\rho_{p,l}(X,u)\,\dd\mu^j_u$
for $u<l$. Uniformly for bounded $p$ and $l$ in a compact subinterval
of $(0,+\infty)$, monotonicity~\cite[Lemma~2.3]{BMN1} gives
\begin{equation}\label{vnew:shrink}
 \Phi_j(p,l;v)+\int_0^v\int
 \bigg|\underline k_j+\frac{(X-p)^\perp}{2(l-u)}\bigg|^2
 \rho_{p,l}\,\dd\mu^j_u\,\dd u
 \leqslant\Phi_j(p,l;0)+o(1)\,,\qquad 0<v<l\,.
\end{equation}
The end--point errors tend to zero uniformly up to the pole time as
in inequality~\eqref{v6:line-gaussian}. The initial integrals converge uniformly by
the tangent cone of the trace and the tail bound from inequality~\eqref{vnew:lengthratio}.
For a cross of lines $L_1,L_2$ their limit is
$\sum_i\exp(-\dist(p,L_i)^2/(4l))$, which equals two only at $p=0$.

For a narrowly paired cross we claim that given $M_0<+\infty$ and $0<a<a'$, for some $\eps>0$
and all large $j$,
\begin{equation}\label{vnew:density-gap}
 \Phi_j(p,l;l-\sigma^2)\leqslant2-\eps
 \quad\text{if } |p|\leqslant M_0,\ a\leqslant l\leqslant a'\,,
 \quad 0<\sigma^2\leqslant a/4\,.
\end{equation}
Suppose there is no such gap. By~\eqref{vnew:shrink} and the initial
bound we can take a subsequence with
$\Phi_j(p_j,l_j;l_j-\sigma_j^2)\to2$. Then $p_j\to0$, and the integral
of the shrinking square in~\eqref{vnew:shrink} tends to zero. Set
\[
 H_j=\underline k_j+\frac{(X-p_j)^\perp}{2(l_j-u)}\,.
\]
Every measured slice has time at least $3a/4$. On any fixed
$B_R\times I$ with $I\subset(0,a/2)$ the Gaussian is bounded below
uniformly, whence
\[
 \int_I\int_{B_R}|H_j|^2\,\dd\mu^j_u\,\dd u\to0\,.
\]

Fix a sufficiently small angular tolerance $\delta_*$ in
Lemma~\ref{vnew:incidence} and put $\gamma=\pi/3-2\delta_*>0$.
With $D$ from~\eqref{vnew:lengthratio}, first choose $R>0$ so small
that $2DR^2/a<\gamma/2$. Then choose $u_0>0$ with $2u_0<a/2$ and
$A\sqrt{2u_0}<R/2$, and set $I=[u_0,2u_0]$. For every $u\in I$
and all large $j$, the circle of radius $R$ lies in the rescaled
annulus~\eqref{vnew:annulus}, since $A\sqrt u<R<d/r_j$.
The two arms of a narrow pair leave their common $3$--point at angle
$2\pi/3$ and exit $B_R$ with outward tangents at most $\pi/3+2\delta_*$
apart. The sum of their absolute turnings is therefore at least $\gamma$.
For large $j$ we have $|p_j|\leqslant R$ and $2(l_j-u)\geqslant a$.
Thus $|k_j|\leqslant |H_j|+2R/a$ in $B_R$, so by Cauchy--Schwarz
\[
 \gamma\leqslant\int_{B_R}|k_j|\,\dd\mu^j_u
 \leqslant\bigg(DR\int_{B_R}|H_j|^2\,\dd\mu^j_u\bigg)^{1/2}
           +\frac{2DR^2}{a}\,.
\]
Thus the integral of $|H_j|^2$ over this cylinder is at least
$u_0\gamma^2/(4DR)$, a contradiction. This argument uses no
information at any other cross.

For a surviving $3$--point the initial Gaussian is already at most
$3/2+o(1)$. Indeed the stationary triod has
Gaussian integral increasing in the backward variance to $3/2$, strictly
increasing for nonzero center by the shrinking square.

\subsubsection*{Identification of the local limits}
We use inequality~\eqref{vnew:density-gap} on a slightly larger ball and time slab. At any flow point
of the smaller slab we take a backward cylinder with that point at its top
center and fixed radius
$\rho<\min(1/2,\sqrt a/4)$ and use the gap for pole times in
$[a/2,2a']$. The regularity theorem for flows without short loops
\cite[Theorem~8.8 and Remark~8.9]{Ilnevsch} applies with $\eta=1/2$,
interior fraction $1/2$, loop parameter one and initial time $a/4$.
Indeed each tested pole time $l$ lies in $[a/2,2a']$ and
$\sigma^2<\rho^2/4<a/64$, so the earlier slice lies after $a/4$
and~\eqref{vnew:density-gap} with lower time bound $a/2$ covers every
tested scale. The local flows are proper, the enlarged cylinders are
free of end--points and there are no loops. The restricted Gaussian is
bounded by the full one. We obtain bounds on curvature and all
its arclength derivatives and a positive lower bound for the joining
length, taking the cylinder at a $3$--point and using continuity up to its
top. Here the threshold two for loop--free flows is essential.

One can also see the length bound directly. If a rescaled joining
length tended to zero, its two $3$--points would approach the same point
$p$ along a subsequence. Each of the four arms would extend a fixed
arclength $c_0>0$ inside a larger ball, at distance at most $s+o(1)$
from $p$ at arclength $s$ from its $3$--point. The lower limit of their
Gaussian mass at any fixed small scale $\sigma$ is at least
\[
 4\int_0^{c_0}(4\pi\sigma^2)^{-1/2} e^{-s^2/(4\sigma^2)}\,\dd s\,.
\]
This tends to two as $\sigma\downarrow0$, contradicting
inequality~\eqref{vnew:density-gap} with pole time $\sigma^2$ after the tested
slice and the gap taken on a slightly larger slab.

We trim the arms by a transverse circle of radius $S>A\sqrt{a'}+2$.
All the labeled lengths on the trimmed graph have uniform upper and
positive lower bounds, by the previous estimates and
Lemma~\ref{vnew:incidence}. The speeds of the cuts are bounded by radial
transversality, those of the $3$--points by their normal projections.
In constant--speed parameters on a curve of length $\ell$ one has
\[
 \partial_s v=k^2+\ell'/\ell\,,\qquad
 \ell'=v(\ell)-v(0)-\int k^2\,\dd s\,.
\]
Thus time derivatives of the maps are bounded. Spatial derivative
bounds and interpolation give subsequential convergence uniformly in
time in every spatial $C^m$ norm. For mixed derivatives we use the flow
equation and these two identities recursively, recovering the $3$--point
velocities from the curvatures and the cut velocities from the circle
constraint. We exhaust by such circles and compact positive time intervals.

The limit satisfies $2u\underline k=X^\perp$ on every curve by
the limit~\eqref{vnew:expand} and continuity. It is embedded. Indeed a coincidence
of distinct abstract points gives at least four incident half--arcs
counted with multiplicity. For fixed small $\sigma>0$ we pass to the limit
in their Gaussian integrals with pole $(p,u+\sigma^2)$ at such a point.
Sending $\sigma$ to zero gives at least two, contrary to the same gap
for all small $\sigma$. The annuli identify exactly one end in each
prescribed direction. Along an outward end
\[
 k(s)=k(s_0)\exp\big((|X(s_0)|^2-|X(s)|^2)/(4u)\big)\,.
\]
Since the radial derivative is eventually at least $1/2$, the tangent
approaches its limiting direction $a_i$ with error at most
$C\int_{|X|}^{+\infty} e^{-z^2/(4u)}\,\dd z$. The distance to the ray
is at most $2u|k|+|X||\tau-a_i|$, hence tends to zero. At a narrow
cross Lemma~\ref{v15:transition} identifies the limit as $\sqrt{2u}E_y$.
The joining curve has been retained in full with its normalized
parametrization. In particular
\begin{equation}\label{vnew:joining}
 \lim_{h\downarrow0}\frac{\ell_{\rm out}(h)}{\sqrt{2h}}
 =\HH^1(\text{bounded curve of }E_y)>0\,.
\end{equation}
At a surviving $3$--point the $3$--point has bounded rescaled position.
Its density $3/2$ and~\eqref{vnew:shrink} force its limit to be zero by
the strict triod inequality off center. The expander equation with
initial point zero and given tangent has the straight ray as its unique
solution. The limit is the stationary labeled triod. All subsequences
therefore give the asserted profiles.

Finally the oriented tangents converge up to surviving $3$--points
by this triod limit at bounded rescaled distance and
Lemma~\ref{vnew:incidence} at diverging rescaled distance. At an end--point we use the
double. Outside fixed vertex balls of radius $\eta$ the graphs give
convergence of cumulative arclengths on each labeled curve. The omitted
pieces have total length $O(\eta)$ uniformly by inequality~\eqref{vnew:lengthratio}.
Their end labels are fixed by the incidences in the balls. Sending $\eta$
to zero gives length convergence curve by curve and uniform convergence in
normalized arclength since the limiting surviving lengths are positive.
Multiplication of the oriented tangents by those lengths gives the
required $C^1$ convergence away from irregular ends. This completes the
proof of Theorem~\ref{vnew:profile}.

\subsection{Existence for the incoming trace}\label{vnew:construct}
\begin{proposizione}\label{v6:restart}
Under the assumptions of this section there is a weak tree continuation
with the narrow pairing at every cross. It is a flow out in the sense of
Definition~\ref{v2:flow-out}, with the connected tree expander at each
cross, and for some $c,C,h_0>0$ it satisfies
\[
 \sup_{G_h}|k|\leqslant C/\sqrt h\,,\qquad
 \min_e\ell_e(h)\geqslant c\sqrt h
 \quad (0<h<h_0)\,.
\]
\end{proposizione}
\begin{proof}
We give a construction adapted to the trace in Proposition~\ref{v15:sing}.
The point is to obtain a time interval and a strict density bound uniform
in the insertion scale. This also separates the existence proof from any
regularity of a limiting parametrization at the corner of the resolved
space in~\cite{LiMazPlSa}.

\emph{Compatible approximations.}
We use disjoint small graph neighborhoods at the vertices. At an interior multi--point
the graphs over the outward rays satisfy $|f(x)|\leqslant Cx^2$,
$|f'(x)|\leqslant Cx$. We straighten them for $0\leqslant x\leqslant\delta$
by a cutoff on $[\delta,2\delta]$. This preserves a common curvature
bound. At a fixed end--point we use instead the line $xf(2\delta)/(2\delta)$ and
interpolate with the graph on the same interval. The chord and the
interpolating segments between points of the same abscissa lie in the
closed domain, strictly inside except at the end--point. The same derivative
bounds apply to the difference on the transition interval. We smooth the
remaining compact portions in graph charts, keeping the straight collars
and taking the $C^2$ errors there to zero. The resulting arcs converge on each curve in $C^1$ and have uniformly bounded curvature. Distinct tangent
rays and separation away from their common vertices preserve embeddedness.

Let $\delta\downarrow0$ and choose $\xi=\xi(\delta)>0$ with
$d_\xi=\sqrt{2\xi}=o(\delta)$. At each cross we insert $d_\xi E_y$ with
the specified labels. We keep the model inside radius $\delta/4$ and cut
its graphical ends to the straight rays between radii $\delta/3$ and
$2\delta/3$, using a smooth radial cutoff on the longitudinal coordinate.
By Lemma~\ref{v15:transition} these are the narrow incidences. In local
coordinates centered at the cross the ends, outside a fixed multiple of
$d_\xi$, obey
\begin{equation}\label{vnew:ends}
 |f(x)|+x|f'(x)|\leqslant
 C\big(x^2+d_\xi e^{-c x^2/d_\xi^2}\big)\,.
\end{equation}
For the model this follows from $k_s=-\langle X\,\vert\,\tau\rangle k$
and integration on the radial ends, as in the identification of the
profile. The cutoff derivative is $O(1/x)$ in the joining region.
Thus the approximations are embedded trees, straight near the old regular
vertices and end--points, and exact expander slices near the new $3$--points.
They satisfy the geometric compatibility conditions of
Subsection~\ref{v14:setup}. Their lengths converge to $\HH^1(G_0)$,
since the modified cross neighborhoods have length $O(\delta)$.
Graph covers of the old arcs and ends and a fixed rescaled compact
model at each cross give common initial length ratios.

We start the ordinary regular flows with these data. Confinement and
embeddedness hold on their regular intervals by
Subsection~\ref{v14:setup}. We use $\mu_h^\xi$ for their length measures.
By monotonicity their length ratios are uniformly bounded there,
as in~\cite[Proposition~2.4]{BMN1}. We claim
that in a smaller fixed neighborhood of each cross there are uniform
$\eps,h_0>0$ such that, while the flows exist,
\begin{equation}\label{vnew:approx-gap}
 \int\rho_{z,h+r^2}(\cdot,h)\,\dd\mu_h^\xi
 \leqslant2-\eps
 \qquad(0<h<h_0,\ 0<r\leqslant\sqrt h)\,.
\end{equation}

\emph{Uniform collars.}
For each fixed sufficiently small angular tolerance $\delta_*$ the
annular assertion of Lemma~\ref{vnew:incidence} holds for the approximations
with inner radius $A\sqrt{h+\xi}$ and the same four labels.
Indeed if $z_j\in\operatorname{spt}\mu_{h_j}^{\xi_j}$, $z_j\to y$, $h_j\to0$ and
$|z_j-y|/\sqrt{h_j+\xi_j}\to+\infty$, the initial measures on scale
$\sqrt{h_j}$ about $z_j$ have only empty or single affine line limits.
Different ends are separated on that scale, and~\eqref{vnew:ends}
gives convergence of the slopes. The proof of Lemma~\ref{v6:line-restart}
applies verbatim to these varying initial measures. It uses uniform
Gaussian tails and only times up to the tested slice. The same proof
on the fixed outer circle gives transversality for small times, with no
$3$--point there. Its four intersections and their labels therefore
persist from time zero. We continue inward by radial transversality as in
Lemma~\ref{vnew:incidence}. No $3$--point can leave the ball, so the two
narrow pairs keep their attachments. These arguments apply after
discarding finitely many approximations.

\emph{Proof of the uniform gap.}
For the approximations shrinking monotonicity alone suffices. It applies
up to any measured slice even if the pole lies beyond the interval of
existence, as in~\cite[Lemma~2.3]{BMN1}.
Suppose~\eqref{vnew:approx-gap} fails. Choose $h_j\downarrow0$, centers
$z_j$ and scales $0<r_j\leqslant\sqrt{h_j}$ for which the measured
Gaussian integrals are at least $2-1/j$. Put $b_j=h_j+r_j^2$, so
$1/2\leqslant h_j/b_j<1$. We may take $\xi_j\to0$ since an individual
smooth initial network has only regular small--scale models. The fixed
end--point errors near a cross vanish. If the centers stay away from
the cross the initial limits there are empty or single lines, giving
an upper bound $1+o(1)$ by monotonicity. Thus, translating the cross
to zero, we have $z_j\to0$. We distinguish three cases after passage
to subsequences.
\begin{enumerate}[label=(\roman*)]
\item If $\xi_j/b_j\to+\infty$, the initial viewing radius $\sqrt{b_j}$
is negligible in core units. On compact model sets the possible limits
are empty, an affine line or a translated balanced triod. Outside
bounded model sets we see at most one sheet by inequality~\eqref{vnew:ends}.
These give initial Gaussian at most $3/2+o(1)$. Likewise if
$\xi_j/b_j$ is bounded and $|z_j|/\sqrt{b_j}\to+\infty$ there is at most
one sheet.
\item If $\xi_j/b_j\to q\in(0,+\infty)$ and $z_j/\sqrt{b_j}\to p$,
the initial limit on scale $\sqrt{b_j}$ is the exact expander at age
$q$, since $\delta_j/d_{\xi_j}\to+\infty$. Its Gaussian integral
at center $p$ and variance parameter one is strictly below two.
Indeed, we apply shrinking monotonicity with pole $(p,q+1)$ from
the two--line cone at age zero. For $p\neq0$ the initial inequality
is strict. At $p=0$ the shrinking dissipation on the nonstraight
expander is positive.
The graphical ends justify truncation at infinity.
\item If $\xi_j=o(b_j)$ and $p_j=z_j/\sqrt{b_j}$ stays bounded,
dilate by $1/\sqrt{b_j}$ about the cross and write $u=h/b_j$.
On compact annuli~\eqref{vnew:ends} gives initial $C^1$ convergence to
the four rays, and the length ratios exclude an atom at zero.
Thus the initial limit is the cross. With pole $(p_j,1)$
and measured time $h_j/b_j\geqslant1/2$, inequality~\eqref{vnew:shrink}
forces $p_j\to0$ and the integral of the shrinking square to tend to
zero. Choose $R$ and then $u_0$ as in the proof of~\eqref{vnew:density-gap}
with $a=1$, using the common length--ratio bound $D$ and the uniform collars.
For $u\in I=[u_0,2u_0]$ and all large $j$ we have
\[
 A\sqrt{u+\xi_j/b_j}\leqslant A\sqrt{2u_0+\xi_j/b_j}<R<d/\sqrt{b_j}\,,
\]
where $d$ is the fixed outer radius of the collars. The prescribed
narrow pair therefore has total absolute turning at least
$\gamma=\pi/3-2\delta_*>0$ inside $B_R$ at each such time. As above,
the unweighted integral of the shrinking square on $B_R\times I$ is
at least $u_0\gamma^2/(4DR)$. The Gaussian is uniformly positive there,
giving a contradiction.
\end{enumerate}
Uniform tail control follows in all three cases from the length ratios.
This proves inequality~\eqref{vnew:approx-gap}.

\emph{The complement and passage to a flow.}
Away from the smaller cross balls the only initial local models at
vanishing scales are empty, a single line or a translated regular triod,
using the central double near each fixed end--point. Indeed the old arcs there
have bounded curvature and converge on each curve in $C^1$. The joined
initial line at an end--point has no corner. At positive times the double is
smooth and embedded as in Lemma~\ref{vnew:incidence}. All other
end--points stay away from the neighborhood under consideration.
Monotonicity and the initial bound $3/2+o(1)$ therefore give
inequality~\eqref{vnew:approx-gap} for the original or doubled flow, as appropriate.
At a point of the flow at time $h$ we apply the same loop--free regularity
theorem as above on a backward cylinder of radius $\sqrt h/4$, decreasing
$h_0$ to fit a finite cover by these neighborhoods. The enlarged
cylinders are free of end--points, using the double where necessary.
Joining two trees at a single end--point introduces no loop.
For $\eta=1/2$ each tested pole time $l$ exceeds $15h/16$ and
$r^2<h/64$. Thus the earlier slice has time $l-r^2>h/2$ and
$r^2<l-r^2$, as required in~\eqref{vnew:approx-gap}. We get the claimed
curvature and curve--length bounds uniformly, with a factor two for a
doubled boundary curve, and derivative estimates on compact positive--time slabs.
By~\cite[Theorem~5.7]{mannovplusch} the regular flows cannot end before
$h_0$.

Compactness in constant--speed parameters now follows as in the proof of
Theorem~\ref{vnew:profile}. In the limit each curve has positive length
on positive--time slabs, and the same Gaussian gap excludes any
unprescribed intersection, also at end--points by doubling. The limit stays
in the convex hull of $G_0$ by the affine maximum principle on the
approximations, as in the proof of~\cite[Lemma~6.1]{BMN1}. Strict convexity gives hypothesis~\ref{hyp:HU} on positive--time
windows.

To check the trace, we choose on each approximating flow a tangential speed
affine in arclength between the required end values. The velocity at a
$3$--point has modulus at most twice the curvature bound by its
normal projections. Thus every point can be transported a distance at
most $C\sqrt h$ from its initial position. This proves Hausdorff
convergence and assigns the $3$--points to their respective vertices.
For a nonnegative continuous test function partition compact interior
subarcs of the old curves into finitely many intervals. Each transported
interval contributes at least its end--point distance times the infimum
of the test on the $C\sqrt h+o_\xi(1)$ neighborhood of the initial
subarc. The distance is at least the initial chord minus $2C\sqrt h$.
We pass first to the positive--time limit, then let $h\downarrow0$,
refine and exhaust the open curves. The lower limit dominates the
integral on the trace. Total length is at most $\HH^1(G_0)$ by
dissipation on the approximations, so testing also with a constant minus
the given function proves weak convergence. The labeled transverse cuts
and narrow incidences persist in the limit at every sufficiently small
positive time. Theorem~\ref{vnew:profile} supplies both conditions of
Definition~\ref{v2:flow-out}.
\end{proof}

\subsection{Geometric uniqueness of the instantaneous restart}\label{v7:unique-sec}

Theorem~\ref{vnew:profile} reduces comparison for the narrow pairing
to uniqueness for a given profile. If two restarts disagree arbitrarily
close to the initial time, we maximize their Hausdorff distance divided
by $\sqrt h$ on successively shorter intervals. At each maximizing time
we rescale about a point realizing the distance, or a nearby trace vertex.
Both rescaled flows approach the same model. Dividing their normal
difference by the maximum gives in the limit a nonzero solution of the
linearized equation bounded by $\sqrt t$ in rescaled time. The maximum
principle for the heat equation rules this out on a line, a halfline or
a triod. On the expander we use the Liouville property proved below.

Our argument uses only the geometric limits and requires no smooth
extension to the corner of the resolved space of~\cite{LiMazPlSa}.
For comparison with other regularization classes
see~\cite[Open Problems~11.31 and~11.33]{mannovplusch}. S\'aez Trumper~\cite{saez1}
approaches uniqueness in a prescribed topological class via the parabolic
Allen--Cahn approximation.

\subsubsection*{A Liouville property on the expanding model}

We orient each curve locally by a unit tangent $\tau$ and put $\nu=\mathrm R\tau$;
near a $3$--point all three orientations are outgoing. A scalar normal
variation $f$ changes sign if the curve orientation is reversed. We denote
arclength by $l$. Let $E$ be the connected tree expander of a standard cross,
with the normalization $k=\langle x\,\vert\,\nu\rangle$. In the logarithmic time of
the parabolic dilation the normal velocity is $k-\langle x\,\vert\,\nu\rangle$.
The linearization at $E$ is
\begin{equation}\label{v7:linearE}
 \mathcal L_E f=f_{ll}+a f_l+(k^2-1)f\,,
 \qquad \phi=|x|^2/2\,,\qquad a=\phi_l=\langle x\,\vert\,\tau\rangle\,.
\end{equation}
Indeed, writing a variation as $X=f\nu+\zeta\tau$, the curvature variation is
$f_{ll}+k^2f+\zeta k_l$ and the variation of $\langle x\,\vert\,\nu\rangle$ is
$f-\langle x\,\vert\,\tau\rangle(f_l+k\zeta)$. The terms in $\zeta$ cancel by
differentiating the expander equation. The differentiated concurrency and
angle conditions at each $3$--point are
\begin{equation}\label{v7:anglesE}
 \sum_{i=1}^3 f_i=0\,,\qquad (Df)_1=(Df)_2=(Df)_3\,,
 \qquad Df=f_l+af\,,
\end{equation}
where all expressions are written in outgoing orientations. To check the
second condition, the displacement of the $3$--point is a common vector $X$,
and $f_i=\langle X\,\vert\,\nu_i\rangle$, $\zeta_i=\langle X\,\vert\,\tau_i\rangle$. The infinitesimal angle
changes $f_{i,l}+k_i\zeta_i$ are equal. Since
$k_i\zeta_i-a_i f_i=-\det(x,X)$ is independent of $i$, these equalities
are exactly those in formula~\eqref{v7:anglesE}. Conversely, the first condition
is sufficient for the three normal values to be the projections of a unique
common displacement, since the three outgoing unit normals sum to zero and
span the plane. These conditions do not impose an artificial tangential
velocity or an extra constraint on the normal field.

\begin{lem}\label{v7:weight}
There exists a positive function $w$ on $E$, smooth on each closed curve,
with $w=e^\phi$ in a neighborhood of the two $3$--points and on the bounded
curve, and $w(l)\sim c_e l^{-3/2}$ at infinity on each unbounded curve, such that
\begin{equation}\label{v7:coercive}
 -\sum_e\int_e wf\mathcal L_E f\,\dd l
 \geqslant \frac14\sum_e\int_e wf^2\,\dd l
\end{equation}
for every compactly supported smooth normal field satisfying
formula~\eqref{v7:anglesE}. In particular $\int_Ew\,\dd l<+\infty$.
\end{lem}
\begin{proof}
The expander equation gives $a_l=1+k^2$; hence
$\mathcal L_Ef=(Df)_l-2f$. Integration by parts with $w=e^\phi$ gives
\begin{equation}\label{v7:natural}
 -\int_E e^\phi f\mathcal L_E f\,\dd l
 =\int_E e^\phi\big((Df)^2+2f^2\big)\,\dd l\,.
\end{equation}
Here and below integrals on $E$ are sums of curve integrals. The $3$--point
terms are zero because $e^\phi$ is common at the $3$--point, $Df_i$ is
common in the outgoing orientations and $\sum f_i=0$. Reversing a curve
orientation changes the sign of $f$ but not that of $Df$; this also
verifies the sign of the outgoing boundary terms.

For fields supported on an open unbounded curve away from its $3$--point,
we write $b=(\log w)_l$. A separate integration by parts gives
\begin{equation}\label{v7:potential}
 -\int wf\mathcal L_E f\,\dd l=\int w(f_l^2+V_w f^2)\,\dd l\,,
 \quad V_w=1-k^2+\frac12(a_l-b_l+ab-b^2)\,.
\end{equation}
The asymptotics of the expander ends (or the expander ODE in the proof of
Lemma~\ref{v15:transition}) give $k\to0$ and $a/l\to1$ as $l\to+\infty$.
For example $k_l=-ak$ and $a_l\geqslant1$ give Gaussian decay of $k$ on an
outgoing end, and integration gives $a=l+O(1)$. We choose the beginning of
all the following modifications so far out that $a>0$ and $k^2<1/12$.
First we leave $b=a$ on a long interval, then we set $b=\rchi a$ with $\rchi$ a
smooth nonincreasing cutoff from $1$ to $0$. In this part
$a_l-b_l=(1-\rchi)a_l-\rchi_l a\geqslant0$ and
$ab-b^2=\rchi(1-\rchi)a^2\geqslant0$, so $V_w\geqslant 1-k^2$.
Afterwards set $b=-p\psi(l)/l$, where $p=3/2$ and $\psi$ is a smooth
nondecreasing cutoff from $0$ to $1$, supported sufficiently far out.
Because $-b_l\geqslant-p/l^2$, $ab\geqslant-pa/l$ and $-b^2\geqslant-p^2/l^2$ there,
\[
 V_w\geqslant\frac32-\frac{k^2}2-\frac{pa}{2l}-\frac{p+p^2}{2l^2}\,.
\]
The lower bound tends to $3/4$, so the second modification can be made
where it is at least $1/3$. With the initial value $w=e^\phi$ on the core,
integration of $b$ determines the weight, and $b=-p/l$ on the tails gives
its asserted decay.

For completeness the estimates on the core and ends are joined using a
quadratic partition $\eta_0^2+\eta_1^2=1$, with $\eta_0=1$ near the
$3$--points and zero sufficiently far out, and $\eta_1=0$ near the $3$--points.
We take the transition in the long interval in which $w=e^\phi$ and
$V_w\geqslant1/3$, with $|\eta_{0,l}|^2+|\eta_{1,l}|^2\leqslant1/12$ (use the sine
and cosine of a slowly varying angle on each end). We write
$Q_w(f)=-\int wf\mathcal L_E f\,\dd l$. Direct expansion, using
$\sum_i\eta_i\eta_{i,l}=0$, gives
\[
 Q_w(f)=Q_w(\eta_0 f)+Q_w(\eta_1f)
        -\int w\big(|\eta_{0,l}|^2+|\eta_{1,l}|^2\big)f^2\,\dd l\,.
\]
Both cutoffs preserve the $3$--point conditions. The first term is at least
$\int w\eta_0^2f^2\,\dd l$ by formula~\eqref{v7:natural}, and the second is at
least $(1/3)\int w\eta_1^2f^2\,\dd l$ by formula~\eqref{v7:potential}.
This proves inequality~\eqref{v7:coercive}.
\end{proof}

\begin{lem}\label{v7:liouville}
A smooth solution $f$ of $f_\sigma=\mathcal L_E f$ on
$E\times(-\infty,0]$, with formula~\eqref{v7:anglesE} and
$\sup_{\sigma\leqslant0}\|f(\cdot,\sigma)\|_{L^\infty(E)}<+\infty$, is zero.
No weighted derivative bound or rate of decay at infinity is assumed.
\end{lem}
\begin{proof}
Let $\rchi_R$ equal one on the compact core and on each end up to $l=R$,
and vanish beyond $2R$, with $|\rchi_{R,l}|\leqslant C/R$. We take $R$ large enough
that all changes of the cutoffs are in the polynomial tails. With
$\mathscr E_R(\sigma)=\int w\rchi_R^2 f^2\,\dd l$, the equation and
integration by parts give exactly
\[
 \frac12\mathscr E_R'=-Q_w(\rchi_Rf)
  +\int w\big(\rchi_{R,l}^2+(b-a)\rchi_R\rchi_{R,l}\big) f^2\,\dd l\,.
\]
This identity follows by expanding $\mathcal L_E(\rchi_Rf)$ and integrating
the term $2\rchi_R\rchi_{R,l}ff_l$ once; there is no derivative of $f$ in the
error. The error has absolute value bounded by $C\|f\|_\infty^2$
times the $w$--measure of the union of the annuli $R\leqslant l\leqslant2R$,
using $a=O(l)$ and $b=O(1/l)$ there. Thus it tends uniformly to zero.
By Lemma~\ref{v7:weight}, we integrate the resulting scalar differential
inequality between finite times $\sigma_0$ and $\sigma_1$, then let
$R\to+\infty$ by dominated convergence. This gives
\[
 \int_Ewf(\sigma_1)^2\,\dd l
 \leqslant e^{-(\sigma_1-\sigma_0)/2}\int_Ewf(\sigma_0)^2\,\dd l\,.
\]
The last integral is bounded independently of $\sigma_0$, because $w$ is
integrable. Sending $\sigma_0\to-\infty$ proves the assertion.
\end{proof}

\subsubsection*{Common models at the parabolic scale}

In the next two lemmas we work with arbitrary flow outs, not just the
particular ones constructed in Proposition~\ref{v6:restart}. We write $G_0$
for the compact embedded trace, with its $C^2$ arcs, fixed end--points, surviving
regular $3$--points and finitely many distinct interior standard
crosses. The hypotheses on the trace in Proposition~\ref{v6:restart}
are in force. Let $G_h^1,G_h^2$, $0<h<h_0$, be two admissible flow outs of
$G_0$ satisfying hypothesis~\ref{hyp:HU} on their positive--time intervals. The
$C^1$ trace in Definition~\ref{v2:flow-out}(i) includes the regular
$3$--points and fixed end--points, away from the irregular points. At a cross,
condition (ii) specifies smooth local convergence with the given arms and
bounded curve. For either flow, monotonicity can be integrated back to $h=0$
by the weak trace convergence. Thus inequality~\eqref{v6:line-gaussian}, and its
uniform Gaussian--tail argument, apply to arbitrary spatial centers and
parabolic dilations of these flows. The initial length ratios are bounded
by the finiteness and regularity of the trace arcs. The same inequality,
with pole time later than the slice being estimated, supplies a uniform
length--ratio bound at positive times: the initial Gaussian integrals are
uniformly bounded by annular summation, and each fixed--end--point term is
at most $1/2$. This bound is invariant under parabolic dilation.

\begin{lem}\label{v7:models}
The two flow outs satisfy
\begin{equation}\label{v7:small}
 d_{\mathcal H}(G_h^1,G_h^2)=o(\sqrt h)\qquad(h\downarrow0)\,.
\end{equation}
More precisely, let $h_j\downarrow0$, $r_j=\sqrt{h_j}$ and
$z_j\in G^1_{h_j}$ (the roles may be exchanged). After taking a
subsequence, one can choose centers $y_j$ with $|y_j-z_j|=O(r_j)$ so that
both flows $(G^\alpha_{h_jt}-y_j)/r_j$, $\alpha=1,2$, converge to the
same smooth flow on spatial compact sets and on every compact positive
rescaled time interval. The possibilities are a static line, a static
standard triod, a static halfline with its end--point fixed, or
$\sqrt{2t} E$, where $E$ is the connected expander of a standard cross.
Convergence is smooth up to the regular $3$--points and fixed end--points
of the model, with the appropriate local branches matched, and there
are no extra sheets on compact sets.
\end{lem}
\begin{proof}
We provide the details of the coverage of all scales, since convergence
only at the cross centers would not suffice for uniqueness.

\emph{Vertex models.}
If $|z_j-q|=O(r_j)$ for some vertex $q$ of $G_0$, we take $y_j=q$.
At a cross or surviving $3$--point, Theorem~\ref{vnew:profile}
gives the common smooth limit for both flows on compact subsets at
positive rescaled times. At a fixed end--point the central doubles converge
as single $C^1$ graphs over a fixed neighborhood by the proof of
Lemma~\ref{vnew:incidence}. Each graph passes through the center of
dilation, so on the parabolic scale it converges to the tangent line.
Interior estimates for the uniformly parabolic graphical equation on
the double give smooth convergence on every smaller positive time
slab. Restriction to the original half gives the claimed halfline.

\emph{Matching at intermediate scales.}
Let $q$ be a trace vertex approached by $z_j$ with
$|z_j-q|/r_j\to+\infty$. At an interior multi--point, the annular description
in Lemma~\ref{vnew:incidence} and~\eqref{v7:intermediate} apply to
both flows. At an end--point the doubled graph gives radial transversality
and a single crossing on the original side. Since the end--point escapes on
the scale $r_j$ about $z_j$, Lemma~\ref{v6:line-restart} again gives
formula~\eqref{v7:intermediate}. In each case the corresponding trace arms
are radial graphs with radial derivative at least $1/2$ in outward
arclength near $q$. The same conclusions hold for $h=h_jt$ uniformly
on each compact positive time interval, by applying the argument to
arbitrary sequences of times in that interval.

\emph{The line model.} Suppose now that the chosen $z_j\in G^1_{h_j}$
has distances to all trace vertices much larger than $r_j$. Along a
subsequence it tends either to a point of an open trace arc or to a
vertex in the intermediate regime. The first alternative follows away
from the vertices from the Hausdorff trace. In both alternatives the
initial rescalings about $z_j$ limit to an empty set or a line with
multiplicity one, so Lemma~\ref{v6:line-restart} gives a line $\ell$
through the origin. We put $y_j=z_j$. For any positive compact rescaled time
interval, the initial Gaussian estimate~\eqref{v6:line-gaussian} implies
that all points of either rescaled flow in a fixed ball approach $\ell$,
uniformly there, and that there are no $3$--points there. The tangent
lines approach $\ell$ too: we apply Lemma~\ref{v6:line-restart} at the actual
points, with $h=h_jt$ and centers differing from $z_j$ by a bounded
rescaled amount. The hypotheses are valid since the initial line
limits are translates and dilates of the same line.

We also need existence of a nearby sheet of \emph{both} flows, at every
rescaled time under consideration. Let $p_j\in G_0$ be a closest point
to $z_j$, so $|p_j-z_j|=o(r_j)$. Away from trace vertices the $C^1$ trace
collar on its curve crosses the perpendicular line through $p_j$ to the
trace tangent (on a fixed small longitudinal interval); the Gaussian
estimate or Lemma~\ref{v6:line-restart} at that point then gives a point
at distance $o(r_j)$ from $p_j$. More explicitly, on the collar the
projection onto a fixed direction close to the trace tangent is strictly
monotone, and the point with the same projection as $p_j$ approaches the
same trace point. Its distance to the trace is $o(r_j)$ by the lemma;
local graphicality of the trace turns this into distance $o(r_j)$ to
$p_j$. In the intermediate regime we take instead the unique point of the
matched annular arc of radius $|p_j-q|$, in the sector of $p_j$. It lies
at distance $o(r_j)$ from the trace by formula~\eqref{v7:intermediate}; the
uniform lower bound on the radial derivative of the trace arm turns
this into distance $o(r_j)$ from $p_j$. These applications hold for
$h=h_jt_j$ for any $t_j$ in the given compact time interval. This proves
the required existence and matching uniformly in that interval.

The sheet through this point extends across any prescribed compact
longitudinal interval of $\ell$, for large $j$, by the just--proved
support and tangent control on a larger ball and the absence of
$3$--points and end--points. Indeed its projection is strictly monotone
until it leaves the larger ball, and it cannot leave that ball while
its projection stays in a smaller compact interval. Its local graph
converges in $C^1$ to $\ell$. There can be no second sheet meeting a
fixed ball: such a sheet would, by the same reasoning, extend in the
larger ball as another graph and contribute a definite additional
Gaussian mass. At a fixed time $t$ the Gaussian integral of either
rescaled network with center $0$ and variance $2R^2$ is at most
$1+o(1)$, by the pole time $t+R^2$ in inequality~\eqref{v6:line-gaussian}. The
first sheet alone exhausts this bound as the retained compact interval
is enlarged. Thus the convergence to the static line is local $C^1$
with multiplicity one, uniformly on positive compact time intervals.
In these local graph charts the scalar graphical curvature equation
is uniformly parabolic. Interior estimates upgrade the convergence to
smooth convergence on compact time intervals in $(0,+\infty)$, by using
slightly larger spatial and temporal cylinders. This last assertion is
also a consequence of the local regularity theorem in
\cite[Theorem~9.3]{mannovplusch}. We also record why convergence of spatial derivatives here gives the
required time regularity in a common geometric gauge. In a short slab
near a model $3$--point, we choose fixed directions $\tau_i$ along its
three outgoing tangents at the middle time. For a fixed origin $q$ and
the moving $3$--point $Q(t)$ we write each nearby arm as
\[
 q+(a_i(t)+z)\tau_i+u_i(z,t)\nu_i\,,\qquad
 \nu_i=\mathrm R\tau_i\,,\quad a_i(t)=\langle Q(t)-q\,\vert\,\tau_i\rangle\,.
\]
Only the longitudinal coordinate is translated. The scalar
curvature equation becomes $u_{i,t}=u_{i,zz}/(1+u_{i,z}^2)+a_i'u_{i,z}$.
The velocity $Q'$ is obtained from the two normal projections $\langle Q'\,\vert\,\nu_i^{\rm geom}\rangle=k_i$ on any two incident branches, whose normal vectors
are uniformly independent. Thus $a_i'$ is a smooth algebraic function
of the first and second spatial derivatives at the $3$--point. The
spatial convergence gives convergence of $a_i'$ and $u_{i,t}$ and all
their spatial derivatives. Differentiating this formula for $Q'$ and
the graph equations then gives convergence of the next time derivatives;
induction gives convergence of all mixed derivatives on the smaller slab.
On an open curve or at a fixed end--point the same argument uses a fixed
graph coordinate and has no moving longitudinal origin. This justifies
the smooth space--time convergence used below, without choosing a global
parametrization or differentiating the initial trace at $h=0$.

Finally, if $z_j$ is at bounded rescaled distance from a trace vertex,
we choose that vertex as $y_j$ and use the core convergence established
above. If no such vertex exists, we use the line case with $y_j=z_j$.
At time $1$ the rescaled point $z_j$ has a subsequential limit on the
common model; the other flow converges to the same model with every
local branch present. Thus $\dist(z_j,G^2_{h_j})/r_j\to0$. We apply the
same argument with the roles interchanged to a point realizing the
maximum in the Hausdorff distance. This proves formula~\eqref{v7:small}.
\end{proof}

\subsubsection*{Compactness of the divided differences}

The following local argument is made entirely at positive rescaled
times, where all curves of the model are nondegenerate. In particular the
shrinking length of the newly created curve in the original coordinates
causes no loss of parabolicity in the compactness argument.

\begin{lem}\label{v7:diff}
Let $F_t^{1,j},F_t^{2,j}$ be two sequences of smooth embedded regular
network flows. For each $j$ the two flows have the same fixed end--points.
Suppose both sequences converge smoothly to the same model flow $F_t$
on spatial compact sets and compact time intervals in $(0,1]$, with each
local branch present once, as in Lemma~\ref{v7:models}. Suppose also that
$\eps_j>0$, $\eps_j\to0$, and
\begin{equation}\label{v7:comparison-bound}
 d_{\mathcal H}(F_t^{1,j},F_t^{2,j})\leqslant \eps_j\sqrt t
 \qquad(0<t\leqslant1)\,.
\end{equation}
After passage to a subsequence the geometric normal differences divided
by $\eps_j$ converge locally uniformly, up to $3$--points and fixed
end--points, to a smooth normal field $v$ along $F_t$, $0<t\leqslant1$.
This field solves the linearized curvature flow with the linearized
concurrency and Herring conditions, vanishes at fixed end--points and
satisfies $|v|\leqslant\sqrt t$. If for each $j$ a point of either flow
in a fixed compact set realizes distance $\eps_j$ from the other
flow at $t=1$, then $v$ is nonzero.
\end{lem}
\begin{proof}
We work on compact time intervals in $(0,1]$. All local estimates below
allow the upper time of the interval to be $1$ and use a slightly
earlier positive starting time. Away from the vertices we use fixed
orthogonal graph coordinates. On a smaller chart each point of the
first graph has a nearest point on the matched second branch, by smooth
convergence with one sheet. Projection and the uniform slope bound give
a graph difference bounded by $C\eps_j$. Subtraction of the two
graphical equations gives a uniformly parabolic scalar linear equation
with uniformly smooth coefficients. Scalar interior estimates give
compactness of the difference divided by $\eps_j$. At a fixed
end--point we start the longitudinal coordinate at the common end--point
of the two approximants, using the same fixed axes for both. The
difference vanishes there, so the scalar Dirichlet estimates apply.

\emph{Comparison near a moving $3$--point.}
We fix $0<t_0\leqslant1$ and a model $3$--point at $t_0$. We choose a
fixed origin $q$ near it and axes $\tau_i$, $i=1,2,3$, equal to its
outgoing tangents at $t_0$, with $\nu_i=\mathrm R\tau_i$. On a short
time interval about $t_0$ in $(0,1]$ and a common collar
$0\leqslant z\leqslant l_0$ we translate only the longitudinal coordinate,
writing
\[
 X_i^\alpha(z,t)=q+(a_i^\alpha(t)+z)\tau_i
                          +u_i^\alpha(z,t)\nu_i\,,
 \qquad a_i^\alpha=\langle Q^\alpha-q\,\vert\,\tau_i\rangle\,,
 \quad u_i^\alpha(0,t)=\langle Q^\alpha-q\,\vert\,\nu_i\rangle\,,
\]
where $Q^\alpha$ are the respective $3$--points. We omit $j$ in these
expressions. These charts and all their coefficients converge smoothly
on a slightly smaller slab, by the assumed smooth geometric convergence.

First $|Q^1-Q^2|\leqslant C d$, with $d=d_{\mathcal H}(F_t^{1,j},F_t^{2,j})$,
uniformly on smaller positive time intervals. Otherwise, along a sequence
of times in the interval, rescaling the two $3$--point neighborhoods by
$|Q^1-Q^2|^{-1}$ about the first $3$--point gives two standard triods with
$3$--points separated by one. The local smooth convergence before this
additional dilation gives uniform curvature bounds and the same three
limiting directions, with no other branch in these neighborhoods. But their
local Hausdorff distance would tend to zero since
$d/|Q^1-Q^2|\to0$, so the two triods would coincide, impossible since
their $3$--points are distinct. Consequently $b_i=a_i^1-a_i^2$ and
$u_i^1(0)-u_i^2(0)$ are bounded by $Cd$. For $z>C_0d$ in a smaller
collar, a nearest point of the second flow to $X_i^1(z,t)$ must be on
the matched branch. Indeed, the distinct directions and small slopes
separate the other branches from $X_i^1(z,t)$ by at least $cz-Cd$
with $c>0$, and we take $C_0$ sufficiently large. The nearest point
stays away from the outer edge of the chart and its coordinate differs
from $z$ by at most $d+|b_i|$. The slope bound therefore gives
$|u_i^1(z)-u_i^2(z)|\leqslant Cd$.
For $z\leqslant C_0d$ the same conclusion follows from the estimates at the $3$--points and
the slope bounds. This proves the claimed uniform divided--difference
bound up to the $3$--point. The constants may depend on the compact slab
and model chart, which is sufficient here.

We write $A(p)=(1+p^2)^{-1}$. On one of these charts the exact graphical
equation, with the translating longitudinal coordinate, is
\[
 u_t^\alpha=A(u_z^\alpha)u_{zz}^\alpha+(a^\alpha)'u_z^\alpha\,.
\]
We set $D=u^1-u^2$, $b=a^1-a^2$, $A_i=A(u_z^i)$ (here $i=1,2$ indexes the
two flows on this one branch), and
\[
 B=u^2_{zz}\int_0^1 A'((1-\theta)u_z^2+\theta u_z^1)\,\dd\theta\,.
\]
Subtraction gives
$D_t=A_1D_{zz}+(B+(a^1)')D_z+b' u_z^2$. The term with $b'$ would not be
controlled by the Hausdorff distance. Instead, we put $V=D-bu_z^2$.
Differentiating exactly and using the second graphical equation gives
\begin{align}
 V_t&=A_1V_{zz}+(B+(a^1)')V_z+b R,\notag\\
 R&=(A_1-A_2)u^2_{zzz}
   +(B-A'(u_z^2)u^2_{zz}+(a^1)'-(a^2)')u^2_{zz}\,.
 \label{v7:goodunknown}
\end{align}
All these coefficients are uniformly smooth on the chart and $R\to0$
there. In particular $bR/\eps_j\to0$ in $L^p$ for every finite $p$,
by the bound on $b/\eps_j$. No bound on $b'/\eps_j$ has been used.

We return to the indices $i=1,2,3$ for the three branches. We put
$p_i^\alpha=u_{i,z}^\alpha(0,t)$ and $\Delta Q=Q^1-Q^2$. Then
\[
 V_i(0,t)=\langle\Delta Q\,\vert\,\nu_i-p_i^2\tau_i\rangle\,,\qquad
 \sum_i\alpha_i V_i(0,t)=0\,,
 \quad \alpha_i=(1+(p_i^2)^2)^{-1/2}>0\,.
\]
The last equality follows from the exact Herring condition of the second
flow, since the three vectors $\alpha_i(\nu_i-p_i^2\tau_i)$ are its
outgoing unit normals. In particular $\Delta Q$ and the three $b_i$ are
linear functions of the three boundary values $V_i(0,t)$ with smooth
uniformly bounded coefficients. Indeed one can use the left inverse of the rank--two
matrix whose rows are $(\nu_i-p_i^2\tau_i)^T$.

Since each of the two triods has angles $2\pi/3$, the three differences
$\arctan p_i^1-\arctan p_i^2$ are one common angle $\omega$ (take their
small continuous determinations in these charts). Hence
\begin{equation}\label{v7:exactbc}
 (V_i)_z(0,t)+b_i u_{i,zz}^2(0,t)=c_i\omega\,,\qquad
 c_i=\biggl(\int_0^1\frac{\dd\theta}{1+((1-\theta)p_i^2+\theta p_i^1)^2}\biggr)^{-1}>0\,.
\end{equation}

\emph{Reduction to scalar heat estimates.}
We fix $3<p<+\infty$ and write $U_i=V_i/\eps_j$. In vector form
the equations for the three divided differences read
\[
 U_t=\mathcal A U_{zz}+\mathcal B U_z+f\,,\qquad
 \mathcal A=\operatorname{diag}\big(A(u_{i,z}^1)\big)_{i=1}^3\,,\qquad
 f_i=b_iR_i/\eps_j\,,
\]
where $\mathcal B$ collects the first--order coefficients. We have
uniform bounds on $U$ and $f$, with $f\to0$ uniformly. The matrices
$\mathcal A,\mathcal B$ converge smoothly. Let $\alpha$ be the row
$(\alpha_1,\alpha_2,\alpha_3)$ and let $H(t)$ be the matrix given by
the reconstruction above, so that $(b_i/\eps_j)_{i=1}^3=H U(0,t)$.
Eliminating $\omega$ in equation~\eqref{v7:exactbc}, we obtain at $z=0$
the conditions $\alpha U=0$ and $N U_z+K U=0$, where
\[
 N=\begin{pmatrix}1/c_1&-1/c_2&0\\1/c_1&0&-1/c_3\end{pmatrix}\,,
 \qquad K=N\operatorname{diag}\big(u_{i,zz}^2(0,t)\big)H\,.
\]
These boundary matrices converge smoothly in time. We put
\[
 P(z,t)=\begin{pmatrix}\alpha(t)\\ N(t)+zK(t)\end{pmatrix}\,,
 \qquad Y=PU\,.
\]
The kernel of $N$ is spanned by $(c_1,c_2,c_3)^T$ and
$\sum_i\alpha_i c_i$ is bounded away from zero. Thus $P$ and $P^{-1}$
are uniformly bounded with all derivatives on a sufficiently short
collar. At $z=0$ we have $Y_1=0$ and $Y_{2,z}=Y_{3,z}=0$.
The equation for $Y$ is
\[
 Y_t-Y_{zz}=E Y_{zz}+B_1 Y_z+B_0 Y+Pf\,,\qquad
 E=P(\mathcal A-I)P^{-1}\,,
\]
with uniformly smooth $B_1,B_0$. The limiting slopes vanish at $(0,t_0)$
by the choice of axes. We can therefore make $\|E\|_\infty$ arbitrarily
small by shrinking the chart and then taking $j$ large.

We choose a common smooth cutoff $\rchi$ equal to one on a smaller chart
and constant in space near the $3$--point, vanishing near the outer edge
of the collar and near the initial time of the slab. We allow $\rchi=1$
at the terminal time on the smaller collar. The field $W=\rchi Y$
satisfies the same boundary conditions and
\[
 W_t-W_{zz}=E W_{zz}+B_1 W_z+B_0 W+g\,.
\]
Here $g$ consists of $\rchi Pf$ and terms involving derivatives of $\rchi$.
Only the terms supported where $\rchi_z\ne0$ involve $Y_z$. There,
scalar interior $L^p$ estimates for the three equations for $U_i$
on a slightly larger chart bound $U_z$ in $L^p$, since $U$ and $f$
are bounded. Thus $\|g\|_p$ is uniformly bounded.

We extend $W$ by zero past the outer edge of the collar and reflect its
first component oddly and the other two evenly across $z=0$. The value
and first derivative match across zero by the boundary conditions, so
the weak second derivative has no singular part. We apply the scalar
whole--line heat estimate with zero initial data to each component,
taking $r=p$ in \cite[Section~2.4, (14)--(15) and the paragraph following
(15)]{DanchinHeat}. The constant is independent of the slab length,
since one may extend the heat source by zero beyond its upper time and
restrict the resulting solution to the slab. On the original half--cylinder
this gives
\[
 \|W_t\|_p+\|W_{zz}\|_p
 \leqslant C_p\big(\|E\|_\infty\|W_{zz}\|_p+C\|W_z\|_p
                   +C\|W\|_p+\|g\|_p\big)\,.
\]
We choose the chart so that $C_p\|E\|_\infty<1/2$. By spatial interpolation
$\|W_z\|_p\leqslant\delta\|W_{zz}\|_p+C_\delta\|W\|_p$ for every
$\delta>0$. Absorbing the derivative terms and using the known bound
on $W$ gives a uniform bound on $W_t,W_{zz}$ in $L^p$. Inverting $P$
where $\rchi=1$ gives a uniform $W_p^{2,1}$ bound for $U$, including the
$3$--point and the upper time of the smaller chart.

By parabolic Sobolev embedding and compactness for $p>3$, a subsequence
of $U$ and its first spatial derivative converges uniformly on smaller
closed charts. Weak convergence of the second spatial and first time
derivatives and strong convergence of the traces give the limiting
equation with $f=0$ and the limiting boundary conditions.
For clarity, the same estimate gives smoothness of this limit up to
the $3$--point. In the limiting $Y$ coordinates we take backward time
difference quotients on a slightly shorter slab. They satisfy the same
homogeneous Dirichlet and Neumann conditions and are bounded in $L^p$
by the bound on $Y_t$. The additional forcing terms are differences
of the coefficients divided by the time step times translates of
$Y_{zz},Y_z,Y$, hence bounded in $L^p$. On the support of the spatial
cutoff derivatives the limit is already smooth by scalar interior
regularity. The preceding estimate thus bounds the quotients in
$W_p^{2,1}$ locally, giving $Y_t\in W_p^{2,1}$ there. Repetition gives
the same conclusion for all time derivatives. Solving the equation
for $Y_{zz}$ using the invertibility of $I+E$ then gives all higher
spatial derivatives. This argument uses only earlier times, also at $t=1$.

\emph{The geometric limit.}
On an interior subchart the difference at a common longitudinal
coordinate is $u^1(z-b,t)-u^2(z,t)$. This equals $V+o(\eps_j)$
uniformly by Taylor's formula, $|b|=O(\eps_j)$ and smooth convergence
of the slopes. We write $U^*$ for the limit of $U$, $u$ for the model
graph and $\lambda=(1+u_z^2)^{-1/2}$. The limiting normal displacement
in the orientation of increasing $z$ is $v=\lambda U^*$.

To check both chart independence and the sharp bound, we fix an interior
point of the limiting branch and use fixed orthogonal graph coordinates
there. We write the two approximating graphs as $g_j^1,g_j^2$ and let
$X_j=(s,g_j^1(s,t))$ tend to that point. A nearest point $Z_j$ of the
second flow lies on the matched branch. By inequality~\eqref{v7:comparison-bound},
$|X_j-Z_j|\leqslant\eps_j\sqrt t$. Its longitudinal coordinate is
$s+O(\eps_j)$. If $n_j$ is the unit normal to the second graph
at $s$, oriented as above, Taylor's formula gives
\[
 \langle X_j-Z_j\,\vert\,n_j\rangle
 =\frac{g_j^1(s,t)-g_j^2(s,t)}
        {\sqrt{1+(\partial_s g_j^2(s,t))^2}}+O(\eps_j^2)\,.
\]
The same computation applies in the translated charts at a common
longitudinal coordinate. In each chart the normal tends to the same
oriented model normal, so the limits agree on overlaps. Dividing by
$\eps_j$ gives $|v|\leqslant\sqrt t$ on every open curve, hence
also at its end--points by continuity. At a common fixed end--point
the limit vanishes.

On an open curve let $g$ be the limiting graph in these fixed coordinates
and $w$ the limit of $(g_j^1-g_j^2)/\eps_j$. Then
$w_t=A(g_s)w_{ss}+A'(g_s)g_{ss}w_s$. Writing
$m=(1+g_s^2)^{-1/2}$, we have $v=mw$, $\partial_l=m\partial_s$
and $k=m^3 g_{ss}$. Substitution using $g_t=m^2g_{ss}$ gives
\[
 v_t=v_{ll}+k^2v+\Lambda v_l\,,\qquad \Lambda=m g_s g_t\,.
\]
Here $\Lambda$ is the tangential velocity of the graph at fixed $s$.
This is the geometric normal linearization in that parametrization.

At a $3$--point let $X=\lim\Delta Q/\eps_j$, which exists by the
rank--two reconstruction, and write $\beta_i=\langle X\,\vert\,\tau_i\rangle$.
Let $s_i=u_{i,z}(0,t)$ be the model slopes, so
$\lambda_i(0,t)=(1+s_i^2)^{-1/2}$. The boundary values
$v_i=\lambda_i U_i^*$ are the projections of $X$ on the three outgoing
unit normals and sum to zero. We write $\zeta_i$ for the projection of
$X$ on the outgoing unit tangent $\lambda_i(\tau_i+s_i\nu_i)$.
Using $\partial_l=\lambda_i\partial_z$,
$k_i=\lambda_i^3 u_{i,zz}$ and
$U_i^*(0,t)=\langle X\,\vert\,\nu_i-s_i\tau_i\rangle$, we get at $z=0$
\[
 v_{i,l}+k_i\zeta_i
 =\lambda_i^2\big((U_i^*)_z+\beta_i u_{i,zz}\big)\,.
\]
These three quantities are equal by equation~\eqref{v7:exactbc} after division
by $c_i\eps_j$, since $c_i^{-1}\to\lambda_i^2$ there. This is the
linearized Herring condition. A diagonal subsequence over a countable
exhaustion in space and time gives the field on the whole model for
$0<t\leqslant1$.

Finally we take a subsequential limit of the points realizing distance
$\eps_j$ at $t=1$, interchanging the flows if necessary. Suppose
$v$ vanishes identically. If the limit point is interior to a curve or
is a fixed end--point, the graph differences are uniformly $o(\eps_j)$
on a smaller chart. Comparison at equal longitudinal coordinates gives
distance $o(\eps_j)$ at the chosen points. If they approach a $3$--point, $V_i/\eps_j\to0$ uniformly on the collars and the
reconstruction gives $\Delta Q/\eps_j\to0$. Hence $b_i$ and $D_i$
are $o(\eps_j)$ there. Matching equal $z$ on the two collars again
gives distance $o(\eps_j)$, even for points arbitrarily close to
the $3$--point. Both cases contradict the assumed distance.
\end{proof}

\subsubsection*{Uniqueness for one or several simultaneous crosses}

\begin{proposizione}[Geometric uniqueness of standard restarts]\label{v7:restart-unique}
Let $G_0$ be the trace of an incoming flow as in
Proposition~\ref{v6:restart}. In the class of flow outs of
Definition~\ref{v2:flow-out} satisfying hypothesis~\ref{hyp:HU} at positive elapsed
times, with connected tree expanders at all the cross points, the restart
is geometrically unique. More precisely, two such flow outs coincide as
networks on their common time interval (up to curve reparametrization).
The statement allows an arbitrary finite collection of disjoint
simultaneous interior collapses and requires no regularity of the
trace beyond the $C^2$ regularity established above.
\end{proposizione}
\begin{proof}
By Lemma~\ref{v15:transition} the two flow outs use the same local
expander at each cross and the same topology. Suppose they do not agree
on any sufficiently short positive interval. We write $d(h)$ for their
Hausdorff distance and extend $d(h)/\sqrt h$ continuously to zero at
$h=0$ by Lemma~\ref{v7:models}. For a sequence of positive numbers
$\delta_j\downarrow0$ we choose $h_j\in(0,\delta_j]$ attaining the maximum
of this continuous function on $[0,\delta_j]$; the maximum is positive
by the supposition. We put $\eps_j=d(h_j)/\sqrt{h_j}$. Then
$\eps_j\to0$ and $d(h_jt)\leqslant\eps_j\sqrt{h_jt}$ for
$0<t\leqslant1$. We choose a point realizing the directed maximum at $h_j$,
exchanging the two flows along a subsequence if necessary. With the
centers of Lemma~\ref{v7:models} the two parabolic rescalings converge to
the same model, and the chosen point remains in a fixed compact set.
Their Hausdorff distance satisfies inequality~\eqref{v7:comparison-bound}, with
maximum $\eps_j$ at $t=1$. Lemma~\ref{v7:diff} yields a nonzero
normal field $v$ on the model, $|v|\leqslant\sqrt t$.

On a static line the linearized equation is the heat equation, with
uniformly vanishing initial data as $t\downarrow0$. Bounded solutions
with this property are zero, by the heat maximum principle on the line
(or the bounded heat semigroup on $[\eta,t]$ followed by $\eta\downarrow0$).
On a halfline we use homogeneous Dirichlet data at the fixed end--point and
the same argument, equivalently odd reflection. On a static triod,
we write the three normal components as functions of outward arclength on
$[0,+\infty)$. The sum satisfies homogeneous Dirichlet data and each pairwise
difference homogeneous Neumann data by the linearized conditions. They
all solve the heat equation, are bounded on each time interval and tend
uniformly to zero at zero. The same scalar maximum principle, with odd
or even reflection, gives their vanishing. Hence all three components
are zero.

For the remaining model $F_t=\sqrt{2t} E$, we set $\sigma=\frac12\log t$ and
$f(x,\sigma)=(2t)^{-1/2}v(\sqrt{2t}\, x,t)$, in consistent curve orientations.
The parabolic rescaling changes the geometric normal equation into the
linearization at the stationary expander of the rescaled curvature
flow; by the calculation in formulas~\eqref{v7:linearE}--\eqref{v7:anglesE} it is
$f_\sigma=\mathcal L_Ef$ with those $3$--point conditions. The geometric
bound on $v$ implies $|f|\leqslant1$ for every $\sigma\leqslant0$. Lemma~\ref{v7:liouville}
therefore gives $f=0$. All possible models have led to a contradiction.

Thus the two flows coincide on a short positive interval. Geometric
uniqueness of the ordinary regular network flow
(\cite[Section~5]{mannovplusch}, \cite[Theorem~3.20]{GoMePl}) extends this equality
throughout their common regular interval. In the argument the rescaling
sees at most one trace vertex at a time; the uniform Hausdorff comparison
is global and so already includes any influence of the other cross
points. No generic separation of singular times is needed.
\end{proof}

\begin{oss}\label{v7:scope}
The comparison above uses a finite weight only on a bounded limiting
normal field on a complete model. No weighted estimates on differences
of the original flows are assumed. In view of Theorem~\ref{vnew:profile}
it now gives uniqueness among weak tree continuations with the narrow
pairing at every cross. It remains to decide when the trace itself
enforces this choice.
\end{oss}

\subsection{The obstruction to retaining the wide pairing}\label{vnew:obstruction}

We work near a single cross $y=0$ at which a weak tree continuation has the
wide pairing. In the coordinates of formula~\eqref{vnew:lambda} we write $a_i$ for
the unit vector of angle $i$ degrees and $n_i=Ja_i$. Let $R(h)$ carry
arms $300,60$ and $L(h)$ carry arms $240,120$. We orient the joining curve
from $L$ to $R$ with reference direction $e_1=(1,0)$. These designations
initially refer only to incidences.

\begin{lem}\label{vnew:angle}
In a fixed small ball there is a continuous real rotation angle $\theta$
from the reference tangents to the actual tangents, with
\[
 |\theta(z,h)|\leqslant C\sqrt{|z|^2+2h}\,.
\]
\end{lem}
\begin{proof}
We extend the reference directions to all remaining curves so that at every
$3$--point the three outgoing references sum to zero. This is possible by
recursion since the graph is a tree. Both the actual and reference
directions change sign under reversal. For a terminal time $H>0$ we define
\[
 \rchi(z,h)=e^{-|z|^2/(8(2H-h))}\,,\quad
 e=1-\langle a\,\vert\,\tau\rangle\,,\qquad
 E(h)=\sum_{\text{curves}}\int\rchi e\,\dd s\,,\qquad 0<h\leqslant H\,,
\]
using each curve's reference $a$. Differentiating weighted length and the
oriented integral $\int\rchi \langle a\,\vert\,\dd z\rangle$ gives
\[
 E'=\sum\int\big\{\rchi_h e-\rchi k^2+
 k[\langle\nabla\rchi\,\vert\,\nu\rangle e+\langle\nabla\rchi\,\vert\,\tau\rangle\langle a\,\vert\,\nu\rangle]\big\}\,\dd s\,.
\]
Indeed the end--point terms at a $3$--point cancel separately by the two
balances, and the end--points do not move. Since $e^2+\langle a\,\vert\,\nu\rangle^2=2e$
and $\rchi_h+|\nabla\rchi|^2/\rchi\leqslant0$, Young's inequality gives
$E'\leqslant-\frac12\int\rchi k^2\,\dd s$.
For fixed $H$ we can take the initial limit on any punctured collar by
Lemma~\ref{vnew:incidence}. A ball of radius $\eta$ costs at most
$2D\eta$ and the region outside the collar is exponentially small in
$1/H$. On the trace $1-\langle a_i\,\vert\,\tau\rangle=O(|z|^2)$, hence
\begin{equation}\label{vnew:weighted-angle}
 \sup_{0<h\leqslant H}E(h)+\int_0^H\!\!\int\rchi k^2\,\dd s\,\dd h
 \leqslant C H^{3/2}\,.
\end{equation}

We take $H_j\downarrow0$ and choose $h_j\in[H_j/2,H_j]$ with
$\int\rchi k^2\,\dd s\leqslant C\sqrt{H_j}$. On $B_{M_0\sqrt{h_j}}$ for
fixed $M_0>A+2$ the weight is bounded below. Between radii
$A\sqrt{h_j}$ and $(A+1)\sqrt{h_j}$ each arm has a point where
$|\tau-a_i|=O(\sqrt{h_j})$ by inequality~\eqref{vnew:weighted-angle} and
$|\tau-a_i|^2=2e$. The total turning on each local curve in this ball
is $O_{M_0}(\sqrt{h_j})$ by Cauchy--Schwarz and~\eqref{vnew:lengthratio}.
The arm portions are connected by radial transversality. The balance
condition gives the same closeness on the joining curve.
Consequently along these slices every point tending to zero has
rotation tending to zero modulo $2\pi$, using formula~\eqref{v7:intermediate}
for unbounded scaled distances. At nonzero limiting points the trace
rotations are recovered.

The cyclic order of the three outward directions agrees with that of
their references on these slices and hence throughout small positive
times by continuity. The rotations therefore coincide modulo $2\pi$
at each $3$--point. We choose the small determination at one outer cut and
lift along the local tree by integrating curvature. This lift varies
continuously in time and equals the small determination throughout the
ball at the selected times, by connectedness and the preceding estimates.
Its values at the other outer cuts stay bounded since each stays in a
fixed translate of a small angle interval.

The operator $\mathcal D=\partial_h-\partial_s^2-v\partial_s$ satisfies
$\mathcal D\theta=0$ and $\mathcal D|z|^2=-2$. The sum of the three
outgoing derivatives of either function vanishes. Thus
$W=\theta^2-C^2(|z|^2+2h)$ satisfies $\mathcal DW=-2k^2\leqslant0$
with the same flux condition. We choose $C$ to dominate the angles on the
outer cuts and the trace rotations, which are $O(|z|)$. We have
$\limsup_j\sup W(\cdot,h_j)\leqslant0$ by the two alternatives just
proved. At a $3$--point maximum all outgoing derivatives are nonpositive
and therefore zero, and each second derivative is nonpositive.
Subtracting a small positive multiple of time proves comparison on the
moving tree. We start at $h_j$ and let $j\to+\infty$ to conclude.
\end{proof}

\begin{Teorema}[First variation of a wide continuation]\label{vnew:wide}
Both $3$--points are at distance $O(h)$ from the cross and
\begin{align*}
 \langle R(h)\,\vert\,e_1\rangle&=(k_{300}-k_{60})h/\sqrt3+o(h)\,,\\
 \langle L(h)\,\vert\,e_1\rangle&=(k_{240}-k_{120})h/\sqrt3+o(h)\,,\\
 \ell_{\rm out}(h)&=v_{\rm in} h+o(h)\,.
\end{align*}
With $\ell_{\rm out}(0)=0$ the last expansion gives the right derivative
\[
 \ell_{\rm out}'(0+)=\lim_{h\downarrow0}\frac{\ell_{\rm out}(h)}h
 =v_{\rm in}=\lim_{t\uparrow T}\ell_{\rm in}'(t)\,.
\]
In particular $v_{\rm in}=0$ and $\ell_{\rm out}(h)=o(h)$.
The parabolic dilations converge locally in Hausdorff distance to the static cross.
\end{Teorema}
\begin{proof}
For arm $i$ use the frame $(a_i,n_i)$ and write its graph as
$f_i(x,h)$ on $[b_i(h),d]$ with $b_i=\langle P\,\vert\,a_i\rangle$,
$f_i(b_i,h)=d_i=\langle P\,\vert\,n_i\rangle$, where $P=R$ or $L$. This is possible
on a common small horizontal interval by Lemma~\ref{vnew:angle}.
Since $|P|\leqslant A\sqrt h$ and arclength from $P$ is at most
$2(x-b_i)$, we have
\begin{equation}\label{vnew:arm-graph}
 |f_{i,x}|\leqslant C(|x|+\sqrt h)\,,\qquad
 f_{i,h}=(\arctan f_{i,x})_x\,.
\end{equation}
For $0<h\leqslant r^2$ average $f_i(ru,h)$ against a nonnegative smooth
test of integral one supported in $(K,K+1)$ for $K>A+2$. The time
derivative of this average is bounded by $C$ by integration by parts
in formula~\eqref{vnew:arm-graph}. Its initial value is $O(r^2)$ by the trace,
and its difference from $d_i$ is $O(r^2)$ by the slope bound. Taking
$r=\sqrt h$ and using two independent normals gives $P=O(h)$. Thus
$|f_i|\leqslant C(x^2+h)$.

For $0\leqslant t\leqslant1$ we set
\[
 F_i(u,t)=r^{-2}f_i(ru,r^2t)\,,\quad B_i(t)=r^{-1}b_i(r^2t)\,,\quad
 D_i(t)=r^{-2}d_i(r^2t)\,.
\]
We extend by the constant $D_i$ to the left of $B_i$ when necessary.
On the original graphs
\[
 \begin{gathered}
 |B_i|\leqslant Crt\,,\quad |D_i|\leqslant Ct\,,\quad
 |F_i|\leqslant C(u^2+t)\,,\quad |F_{i,u}|\leqslant C(|u|+\sqrt t)\,,
 \\
 F_{i,t}=\partial_u H_i\,,\qquad
 H_i=r^{-1}\arctan(rF_{i,u})\,.
 \end{gathered}
\]
There are locally uniform subsequential limits $U_i$ on
$[0,+\infty)\times[0,1]$. Indeed, at positive $u$ an average on a
small interval of width $\eta$ differs from the value by $O(\eta)$ and
changes by $O(|t-t'|/\eta)$ by the flux bound, including from the
trace at zero time. Uniform spatial Lipschitz bounds on compact sets
extend compactness to $u=0$. Taylor's formula gives
$U_i(u,0)=k_i u^2/2$.

For an ordered pair $(i,j)=(300,60)$ or $(240,120)$ we take a compactly
supported smooth test $\psi$ on the halfline, constant near zero and
extended to the left by this constant. On the moving graph domains we put
\[
 M_r(t)=\int_{B_i}^{d/r}F_i\psi\,\dd u-
         \int_{B_j}^{d/r}F_j\psi\,\dd u+
         \tfrac12\psi(0)(B_iD_i-B_jD_j)\,.
\]
The two lower fluxes agree by the common small rotation at $P$.
Moreover $B_iD_i'-B_i'D_i=r^{-3}\det(P(r^2t),\partial_t P(r^2t))$
is independent of the frame. The differentiated correction thus cancels
the two lower--limit velocities exactly, giving
\begin{equation}\label{vnew:moment}
 M_r'=-\int_{B_i}^{d/r}H_i\psi'\,\dd u+
        \int_{B_j}^{d/r}H_j\psi'\,\dd u\,.
\end{equation}
This identity needs no bound on $P'$ as $h\downarrow0$. We integrate first
from positive time and pass to zero using the trace and height bounds.
Since $H_i-F_{i,u}=O(r^2)$ on compact sets, one more integration by
parts is allowed without a boundary term. The correction and the
integrals on the strips between the moving lower ends and zero are
$O(r)$. Thus $W=U_i-U_j$ satisfies
\[
 \int_0^{+\infty}(W(u,t)-W(u,0))\psi(u)\,\dd u
  =\int_0^t\!\!\int_0^{+\infty} W(u,s)\psi''(u)\,\dd u\,\dd s\,.
\]
Every test with $\psi'(0)=0$ is allowed by cutting $\psi-\psi(0)$
to zero on $[0,\eta]$ with transition on $[\eta,2\eta]$. Its modified
second derivatives are uniformly bounded there. The even extension
solves the heat equation on the line. In the quadratic growth class
the unique solution is
\[
 W(u,t)=(k_i-k_j)(u^2/2+t)\,.
\]
For uniqueness, we mollify the difference in space and compare both signs on
large intervals with $\eps e^{12t}(1+u^4)$, then let the intervals
exhaust the line and $\eps\downarrow0$.

At $(0,1)$ the extended heights differ from the end--point values by $O(r)$,
and $n_i-n_j=\sqrt3 e_1$ for both ordered pairs. This identifies the
first two limits independently of subsequences. The joining curve stays
in $B_{A\sqrt h}$, so its rotation is $O(\sqrt h)$. Hence
$\langle R-L\,\vert\,e_1\rangle=\ell_{\rm out}(1+O(h))$.
Subtracting the two expansions and using~\eqref{vnew:lambda} gives
$\ell_{\rm out}(h)/h\to v_{\rm in}$. Positivity of the outgoing length
gives $v_{\rm in}\geqslant0$, while~\eqref{vnew:lambda} gives
$v_{\rm in}\leqslant0$. This argument requires no limit of
$\ell_{\rm out}'(h)$ as $h\downarrow0$.
The height and position bounds give the stated parabolic limit.
\end{proof}

\begin{corollary}\label{vnew:compare}
Any two weak tree continuations taking the narrow pairing at each
tangential cross coincide geometrically on their common regular interval.
No choice is required at a transversal cross. It suffices instead that
at every tangential cross
\[
 \limsup_{h\downarrow0}\ell_{\rm out}(h)/h>0\,.
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{vnew:wide} a transversal cross must switch, and the
displayed test excludes a wide pairing at a tangential cross.
Theorem~\ref{vnew:profile} gives the full profiles at all the crosses,
so Proposition~\ref{v7:restart-unique} applies. Conversely the standard
restart satisfies the test by formula~\eqref{vnew:joining}.
\end{proof}

\begin{oss}\label{incoming:scope}
For the incoming traces of this section the comparison gives geometric
uniqueness in the fixed end--point construction for trees indicated
in~\cite[Remark~1.2(ii) and Theorem~1.1]{Ilnevsch}. See also
\cite[Theorem~11.9 and Remark~11.10]{mannovplusch} and the discussion
of trees after~\cite[Remark~12.1]{mannovplusch}.
Indeed, the connected tree insertions preserve acyclicity and the
varifold trace gives the length--measure trace. Paths to the fixed
end--points exclude escape across a fixed annulus disjoint from the
trace and give Hausdorff convergence as in Lemma~\ref{vnew:incidence}.
The affine maximum principle then confines the flow to the initial
convex hull. A wide pairing would give $\ell_{\rm out}(h)=O(h)$
by Theorem~\ref{vnew:wide}, contrary to the lower bound $c\sqrt h$
for the shortest curve in the construction. Thus all pairs switch,
and Corollary~\ref{vnew:compare} applies.

This settles the case of~\cite[Open Problem~11.33]{mannovplusch}
in which the initial network is a tree with fixed end--points arising
as the trace in Proposition~\ref{v15:sing} without boundary collapse.
The general initial networks of~\cite[Theorem~11.9]{mannovplusch}
need not arise from an incoming flow. Our comparison also requires
regular embedded trees at every positive elapsed time. For an
arbitrary Brakke flow~\cite[Definition~6.1]{mannovplusch} a stationary
cross could persist.
\end{oss}

\begin{proof}[Proof of Theorem~\ref{v15:thmC}]
Proposition~\ref{v15:sing} gives the incoming pairing and the $C^2$
trace. Proposition~\ref{v6:restart} constructs a continuation switching
all pairs. Theorem~\ref{vnew:wide} forces the switch at transversal
crosses and Corollary~\ref{vnew:compare} gives uniqueness under the
stated selection. Theorem~\ref{vnew:profile} recovers the profiles
and Lemma~\ref{v15:transition} identifies the standard transition.
\end{proof}

\begin{definizione}\label{v15:ext}
An \emph{extended flow} consists of networks $\SS_t$ for $0\leqslant t<T^*$,
where $0<T^*\leqslant+\infty$, and a strictly increasing sequence of times
in $[0,T^*)$ starting at $t_0=0$. The sequence is either finite, ending
at $t_N$ with $N\geqslant0$, or infinite with $t_k\uparrow T^*$.
In the finite case we set $t_{N+1}=T^*$ solely to denote the right
end of the \emph{last regular interval}. The regular intervals are
$(t_k,t_{k+1})$, including $(0,T^*)$ when $N=0$.
We impose the following conditions.
\begin{enumerate}[label=(\roman*)]
\item For each regular interval $(t_k,t_{k+1})$ and each finite
$b\in(t_k,t_{k+1}]$, the family on $[a,b)$ satisfies
hypothesis~\ref{hyp:HU} after time translation, with the same fixed
end--points throughout. Here $a=0$ for $k=0$, and we take every
$a\in(t_k,b)$ for $k\geqslant1$. When $t_{k+1}<T^*$ the curvature
is bounded on each such $[a,t_{k+1})$. The bound may depend on $a$.
\item At each $t_k$ with $0<t_k<T^*$ at least one curve collapses
from the left and no curve collapses at $\partial\Omega$.
The network $\SS_{t_k}$ is the labeled incoming trace of
Proposition~\ref{v15:sing}.
\item At each such $t_k$ the flow on $(t_k,t_{k+1})$ is, near $t_k$,
a weak tree continuation of $\SS_{t_k}$ in the sense of
Definition~\ref{vnew:weak} and switches the pairing at every tangential cross.
\end{enumerate}
No terminal condition is imposed at $T^*$. The \emph{singular times}
are the $t_k$ with $0<t_k<T^*$, and the \emph{events} are the points
$(y,t_k)$ with $y$ an irregular point of $\SS_{t_k}$ at such a time.
The singular times \emph{accumulate} if there are infinitely many
and $T^*<+\infty$.
\end{definizione}

By Theorem~\ref{v15:thmC}, condition~(iii) is equivalent, under the
other hypotheses, to requiring a flow out with the connected tree
expander at each cross. Indeed the standard transition has the narrow
pairing and the required weak trace. Conversely the rule in~(iii)
recovers the smooth profiles, including the matching of each labeled
arm. In particular these profiles can be used in all estimates below.

By Proposition~\ref{v15:sing} every event is the collapse of one curve
onto a standard cross, and each singular trace has finitely many
irregular points. Lemma~\ref{v15:transition} gives the preservation of the
number $M$ of $3$--points and of the fixed end--points across each transition.

\subsection{Tangential collapses and dependence on initial data}
\label{vnew:tangency}

At a tangential collapse the incoming pairing can persist, even for
smooth compatible data. We construct a regular continuation with a
quadratically opening curve and show how it occurs as a limit of
standard extended flows.

We set
\[
 c=\frac{1}{\sqrt{3}}\,,\qquad q=\frac{\pi}{2}\,,\qquad
 A(p)=\frac{1}{1+(c+p)^2}\,,\qquad \mu=A(0)q^2=\frac{3\pi^2}{16}\,.
\]
At the four fixed end--points $(\pm c,\pm1)$ take the circumscribed ball as $\Omega$.
For $0\leqslant y\leqslant1$, we write the upper right arm as $(X(y,s),y)$
with $X=cy+u(y,s)$ and reflect it in the two coordinate axes. The signed
height of the right $3$--point is $j(s)=u(0,s)$, measured along the
horizontal axis. The equation for the four arms is
\begin{equation}\label{vnew:signed-eq}
 u_s=A(u_y)u_{yy}\,,\qquad u_y(0,s)=0\,,\qquad u(1,s)=0\,.
\end{equation}
For the unit normal $(1,-X_y)/\sqrt{1+X_y^2}$, the normal velocity
is $X_s/\sqrt{1+X_y^2}$ and the signed curvature is
$X_{yy}/(1+X_y^2)^{3/2}$. The boundary slope $X_y(0,s)=c$ gives
the Herring condition with a horizontal connector, whose normal
velocity and curvature both vanish.

If $c/2<X_y<3c/2$ and $j(s)>0$, each arm stays in its own quadrant
and the connector from $(-j(s),0)$ to $(j(s),0)$ has length $2j(s)$.
The network is embedded in the rectangle, which meets the circumcircle
only at its four end--points. Taking a slice at a strictly positive scalar
time in a regular stretch gives smooth compatible initial data. We may
therefore solve equation~\eqref{vnew:signed-eq} even when the height is nonpositive
and recover the original regular network whenever the height is positive.

\begin{lem}\label{vnew:signed}
Let $\phi$ range over a compact smooth finite--parameter family of
smooth profiles on $[0,1]$ satisfying
$\phi'(0)=\phi(1)=\phi''(1)=0$. For $|\eps|\leqslant1$ the solution
of equation~\eqref{vnew:signed-eq} with $u(\cdot,0)=\eps\phi$ exists uniquely
for all $s\geqslant0$, is smooth for $s>0$, and satisfies
\[
 \sup_{s\geqslant0}
 \big(\|u_y(\cdot,s)\|_\infty+
       \|u_s(\cdot,s)\|_\infty+
       \|u_{yy}(\cdot,s)\|_\infty\big)\leqslant C|\eps|\,.
\]
The quotient $V=u/\eps$ extends smoothly in $\eps$ and the profile
parameters to $\eps=0$, into $C^k([0,1]\times[\tau,S])$ for each
$k\geqslant0$ and $0<\tau<S<+\infty$. At $\eps=0$ it is the mixed--boundary
heat evolution with diffusivity $A(0)$. Convergence to this evolution
also holds in $C^1$ in space, uniformly for $0\leqslant s\leqslant S$.
In particular, for a finite sum $\phi(y)=\sum_j a_j\cos((2j+1)qy)$ the
limiting height is
\begin{equation}\label{vnew:heat-modes}
 V(0,s)\big|_{\eps=0}=\sum_j a_j e^{-(2j+1)^2\mu s}\,.
\end{equation}
\end{lem}

\begin{proof}
We solve $V_s=B(V_y)V_{yy}$ with $B(p)=A(\eps p)$ and initial value $\phi$,
including at $\eps=0$. The stated compatibilities are the conditions at
the mixed corners for local existence in $C^{2+\alpha,1+\alpha/2}$,
$0<\alpha<1$, by the scalar quasilinear parabolic theorem
\cite{lasolura}. Positive--time boundary regularity gives smoothness.
For $p=V_y$ and $w=V_s$ the equations and boundary conditions are
\[
 \begin{aligned}
 p_s&=(B(p)p_y)_y\,, & p(0,s)&=0\,,& p_y(1,s)&=0\,,\\
 w_s&=B(p)w_{yy}+B'(p)V_{yy}w_y\,,
 & w_y(0,s)&=0\,,& w(1,s)&=0\,.
 \end{aligned}
\]
The maximum principle, from positive slices and then from zero by
continuity, bounds $\|p(s)\|_\infty$ by $\|\phi'\|_\infty$ and
$\|w(s)\|_\infty$ by $\|\phi''\|_\infty$, since $B\leqslant1$.
Thus $B$ has a uniform positive lower bound and $V_{yy}=w/B(p)$
is bounded. These bounds permit continuation at any finite time.
Indeed, one--sided spatial difference quotients with step
$r=|s-s'|^{1/2}\leqslant1/2$ give
\[
 |p(y,s)-p(y,s')|
 \leqslant r\|V_{yy}\|_\infty+2|s-s'|\|w\|_\infty/r\,.
\]
Together with the spatial Lipschitz bound, this controls the parabolic
H\"older norm of $B(p)$. Linear mixed--boundary Schauder estimates on a
slab separated from zero give a uniform $C^{2+\alpha,1+\alpha/2}$
bound up to any proposed finite maximal time. Local existence from
slices in that slab has a common positive lifetime.

For parameter dependence on a finite cylinder, we multiply the right
hand side by a constant $\sigma$ near one and subtract the
time--independent lift $\phi$. The linearization in the zero--initial
unknown is
\[
 \partial_s-\sigma B(p)\partial_y^2-\sigma B'(p)V_{yy}\partial_y\,.
\]
It is an isomorphism from the parabolic Schauder space with homogeneous
initial and mixed boundary data to the $C^{\alpha,\alpha/2}$ forcings
with $f(1,0)=0$. The residual takes values in that same space by
$\phi''(1)=0$. The implicit function theorem gives smooth dependence
there. By uniqueness, varying $\sigma$ replaces $V(y,s)$ by $V(y,\sigma s)$.
Its parameter derivatives control all time derivatives on $[\tau,S]$.
The equation then controls the higher spatial derivatives, also after
differentiation in the parameters. This gives the asserted convergence
and the heat equation at $\eps=0$. Its mixed eigenfunctions give
formula~\eqref{vnew:heat-modes}.
\end{proof}

\begin{Teorema}[A quadratic contact with two continuations]\label{vnew:bounce}
There are smooth compatible regular trees with end--points $(\pm c,\pm1)$
whose first singularity occurs at a finite time $T$ at the origin.
Only the central curve collapses. Its incoming length satisfies
$\ell(T+h)=Kh^2+O(|h|^3)$ as $h\uparrow0$, for some $K>0$, and
$\lim_{t\uparrow T}\ell'(t)=0$.

The trace admits at least two weak tree continuations in the sense of
Definition~\ref{vnew:weak}. One makes the standard transition.
The other retains the incoming pairing, has central length
$Kh^2+O(h^3)$ at elapsed time $h>0$, and is regular for every $h>0$.
Its parabolic limit is the multiplicity--one standard cross.
\end{Teorema}

\begin{proof}
We choose $z_0\in(0,1)$, put $b=-3z_0^2$, $a_0=2z_0^3$ and
$s_0=-\log(z_0)/(8\mu)$. We use
\[
 \phi_a(y)=a\cos(qy)+b\cos(3qy)+\cos(5qy)\,.
\]
We write $F(\eps,a,s)=V(0,s)$ for these data. With $z=e^{-8\mu s}$,
\[
 F(0,a,s)=e^{-\mu s}(a+bz+z^3)\,,\qquad
 a_0+bz+z^3=(z-z_0)^2(z+2z_0)\,.
\]
At $(0,a_0,s_0)$ the value and the first time derivative vanish,
$F_a=e^{-\mu s_0}>0$ and
$F_{ss}=6z_0e^{-\mu s_0}(8\mu z_0)^2>0$. Lemma~\ref{vnew:signed}
and the implicit function theorem applied to $(F,F_s)$ in $(a,s)$
give $a_*(\eps)$ and $s_*(\eps)$ with $F=F_s=0$ and $F_a,F_{ss}>0$
at this point.

Here is the sign control away from contact. We choose $S>s_0+1$ so
large that $3|b|e^{-8\mu S}+5e^{-24\mu S}<a_0/4$. We choose a small
closed interval $I\subseteq(0,S)$ around $s_0$ on which
$F_{ss}(0,a_0,\cdot)>0$. The time derivatives have opposite signs at
its two end--points and the height has a positive minimum on
$[0,S]\setminus\operatorname{int} I$. All these strict inequalities
persist near $(0,a_0)$, as does $F_a>0$ on $I$. At $s=S$ the
linear solution is bounded below by
$(a_0/2)e^{-\mu S}\cos(qy)$ for $a$ close to $a_0$. This follows
from $|\cos(nqy)|\leqslant n\cos(qy)$ for odd $n$, by writing the
cosines as signed sines at $q(1-y)$. Since $\cos(qy)\geqslant1-y$
and all solutions vanish at $y=1$, the $C^1$ convergence of
Lemma~\ref{vnew:signed} gives $V(y,S)>0$ for $0\leqslant y<1$.
The maximum principle preserves nonnegativity and the strong
maximum principle and the Neumann condition give $V(0,s)>0$ for
$s>S$. These sign estimates hold in one parameter neighborhood.

We fix small $\eps>0$, write $a_*=a_*(\eps)$ and $s_*=s_*(\eps)$,
and start the network at a scalar time $0<\tau<\min I$. The slope
bounds for the geometric reconstruction hold by Lemma~\ref{vnew:signed}
after decreasing $\eps$. At $a=a_*$ the height is positive except at
$s=s_*$. Its Taylor expansion gives, for $T=s_*-\tau$ and
$K=\eps F_{ss}(\eps,a_*,s_*)>0$,
\[
 2j(s_*+h)=Kh^2+O(|h|^3)\,.
\]
The four surviving curves have length at least one, and their $3$--points
coalesce at the origin with outgoing directions proportional to
$(\pm c,\pm1)$. The limiting support has a $4$--point.
Ordinary geometric uniqueness~\cite[Definition~3.1 and Theorem~3.25]{mannovplusch}
on every earlier regular interval
and the absence of a regular network with this limiting support
show that $T$ is the first singular time. There is no boundary
collapse.

Theorem~\ref{v15:thmC} gives the standard restart from this trace.
For the continuation with the old pairing, we use the same signed
solution after $s_*$. Its surviving arms converge smoothly to the
trace in the $y$--parametrizations. For each continuous test function
their length integrals converge by convergence of the parametrizations
and their speeds. The middle length tends to zero, so its contribution
vanishes. This gives the weak length trace, and the rectangle
confinement gives hypothesis~\ref{hyp:HU} on every positive--time
window. In fact the labeled convergence in
Definition~\ref{v2:flow-out}(i) also holds.

On the scale $y=\sqrt{2h}\,Y$ the rescaled abscissa on the right arm
is $cY+O(h^{3/2})+O(\sqrt{h}\,Y^2)$. This uses the Taylor expansion of
$j$, the Neumann condition and the uniform bound on $u_{yy}$. The
derivative error is $O(\sqrt h\,|Y|)$, and each higher derivative error
tends to zero on bounded $Y$--sets by positive scalar--time smoothness.
The rescaled connector has length $O(h^{3/2})$. The resulting
local Hausdorff and length--measure limits are the standard cross,
with smooth convergence on the open rays.
\end{proof}

Figure~\ref{vnew:choices} compares the scales of the two openings.
We next follow the switched solution for all positive times.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\begin{scope}[xshift=-5.15cm]
\foreach \s in {-1,1}{
 \foreach \t in {-1,1}{\draw[moInk,very thick] (0.54*\s,0) -- (1.21*\s,1.16*\t);}
 \fill[moInk] (.54*\s,0) circle (2.1pt);
}
\draw[moTeal,line width=2.3pt] (-.54,0)--(.54,0);
\node[font=\sffamily\bfseries,moInk] at (0,-1.56) {Incoming};
\node[font=\small,moGrey] at (0,-1.99) {$\ell\sim K(T-t)^2$};
\end{scope}
\begin{scope}[xshift=-1.85cm]
\foreach \s in {-1,1}{\draw[moInk,very thick] (-.67,-1.16*\s) -- (.67,1.16*\s);}
\fill[moInk] (0,0) circle (2.3pt);
\node[font=\sffamily\bfseries,moInk] at (0,-1.56) {Trace};
\node[font=\small,moGrey] at (0,-1.99) {$v_{\rm in}=0$};
\end{scope}
\begin{scope}[xshift=1.85cm]
\foreach \s in {-1,1}{
 \foreach \t in {-1,1}{\draw[moInk,very thick] (0,.39*\s) .. controls (.45*\t,.65*\s) and (.66*\t,.93*\s) .. (.82*\t,1.21*\s);}
 \fill[moInk] (0,.39*\s) circle (2.1pt);}
\draw[moTeal,line width=2.3pt] (0,-.39)--(0,.39);
\node[font=\sffamily\bfseries,moTeal] at (0,-1.56) {Switch};
\node[font=\small,moGrey] at (0,-1.99) {$\ell\asymp\sqrt h$};
\end{scope}
\begin{scope}[xshift=5.15cm]
\foreach \s in {-1,1}{
 \foreach \t in {-1,1}{\draw[moInk,very thick] (.23*\s,0) -- (.90*\s,1.16*\t);}
 \fill[moInk] (.23*\s,0) circle (2.1pt);}
\draw[moWarm,line width=2.3pt] (-.23,0)--(.23,0);
\node[font=\sffamily\bfseries,moWarm] at (0,-1.56) {Bounce};
\node[font=\small,moGrey] at (0,-1.99) {$\ell\sim Kh^2$};
\end{scope}
\draw[->,moGrey,thick] (-3.81,0)--(-2.87,0);
\node[font=\sffamily\large,moGrey] at (0,0) {$\longrightarrow$};
\node[font=\sffamily\small\bfseries,moGrey] at (3.52,0) {or};
\end{tikzpicture}
\caption{Two continuations of the same quadratic contact. The standard
transition changes the pairs of arms. In the other continuation the same
two $3$--points separate again in the incoming direction. The panels show
incidences at different scales.}
\label{vnew:choices}
\end{figure}

\begin{lem}\label{vnew:flipped-graphs}
We consider a contact trace in the reflection--symmetric family above.
We write its upper right arm as $y=G(x)$, $0\leqslant x\leqslant c$,
with $G(0)=0$ and $G(c)=1$. Suppose $c<G'\leqslant M_0$, where
$M_0\geqslant1/c$. Its standard restart is regular for all positive
elapsed times $h$ and has a positive vertical connector. Its upper
right arm is the graph of $Y(x,h)$ satisfying
\begin{equation}\label{vnew:flipped-eq}
 Y_h=(\arctan Y_x)_x\,,\qquad
 Y_x(0,h)=c\,,\qquad Y(c,h)=1\,,\qquad c\leqslant Y_x\leqslant M_0\,.
\end{equation}
For two such traces and evolutions,
\begin{equation}\label{vnew:flipped-stability}
 \|Y_1(\cdot,h)-Y_2(\cdot,h)\|_\infty
 \leqslant\|G_1-G_2\|_\infty\qquad (h>0)\,.
\end{equation}
If $G_n\to G$ uniformly with the same slope bound, the graphs also
converge smoothly on compact positive--time intervals.
\end{lem}

\begin{proof}
The standard restart inherits the two reflections by geometric
uniqueness in Proposition~\ref{v7:restart-unique}. The switch of
pairing joins both upper arms to the same $3$--point on the vertical
axis. Reflection in this axis fixes both end--points of the connector,
hence acts trivially on its arclength interval. The connector is
vertical. Its upper end--point is above the origin for small $h$ by
the expander profile. Embeddedness and the reflection symmetries
confine the interior of the upper right arm to the open first quadrant:
a crossing of either axis would meet a distinct reflected arm.

We verify that the upper right arm is a graph for small $h$ and that
all limiting tangent slopes as $h\downarrow0$ are in $[c,M_0]$.
For sequences of points staying away from the contact, we use labeled
$C^1$ trace convergence, including at the end--point. At points converging
to the contact and staying on a bounded parabolic scale, we use the
labeled expander limit. The expander slopes lie in $[c,1/c]$ by
the angle condition, the asymptotic ray and
Lemma~\ref{v15:transition}(c). For points $z$ with $z\to0$ and
$|z|/\sqrt h\to+\infty$, the initial rescalings about $z$ have only
line or empty limits, since the four trace rays are distinct.
Lemma~\ref{v6:line-restart} forces tangents approaching the trace
ray in that quadrant, of slope $1/c$. The three cases exhaust
sequences of points. Thus the horizontal projection has nowhere
vanishing derivative for small $h$. Its end--point abscissae are
$0,c$, so the arm is a graph. Its bounded slopes and the labeled
Hausdorff trace give uniform convergence to $G$.

The vertical connector and Herring condition give the slope
boundary value in equation~\eqref{vnew:flipped-eq}. For $P=Y_x$,
$P_h=((1+P^2)^{-1}P_x)_x$ with $P(0,h)=c$ and $P_x(c,h)=0$.
The maximum principle and the limiting slope bounds just proved give
$c\leqslant P\leqslant M_0$ on this initial graphical interval.
From any small positive time the scalar equation extends globally
by the continuation argument of Lemma~\ref{vnew:signed}. In fact the
mixed boundary values can be homogenized by subtracting
$1+c(x-c)$, and the same maximum principle bounds $Y_h$. The
slope bounds persist and give uniform ellipticity. Since $P(0,h)$
is the minimum of $P$, $Y_h(0,h)=P_x(0,h)/(1+c^2)\geqslant0$.
The upper $3$--point therefore stays above the origin. Its arm
increases to the fixed value $1$, so the reflected network stays
embedded in the rectangle with all curve lengths positive.
Scalar uniqueness on the overlap and geometric uniqueness on
regular stretches identify this global evolution with the standard
restart.

On a compact positive--time interval, the difference of two graphs
solves a linear uniformly parabolic equation with smooth coefficients,
zero Neumann data at zero and zero Dirichlet data at $c$.
The maximum principle bounds its sup norm at a later time by that
at the initial time of the interval. Sending the initial time to
zero gives inequality~\eqref{vnew:flipped-stability}. To upgrade convergence,
the uniform slope bounds give a common H\"older estimate for $P$ on
every positive--time slab by the scalar divergence--form parabolic
H\"older estimate. At $0$ we reflect $P-c$ oddly and at $c$ we reflect it evenly, with even reflection of the coefficient at both ends.
The zero value and zero flux conditions give the reflected equations
in the weak sense. Applying the interior estimate on a slightly
larger time slab proves the bound up to the two end--points.
The mixed--boundary Schauder estimate for $Y$ now gives common
$C^{2+\alpha,1+\alpha/2}$ bounds on smaller slabs. Time
differentiation and $Y_{xx}=(1+Y_x^2)Y_h$ give bounds of all
orders there. Compactness and the uniform limit identify every
smooth subsequential limit with the same graph.
\end{proof}

\begin{Teorema}[Discontinuity of the standard extended flow]\label{vnew:jump}
In the family from Theorem~\ref{vnew:bounce} keep the amplitude
$\eps>0$ and the starting slice $\tau$ fixed, and vary $a$ near
$a_*$. The initial trees vary smoothly and have the same fixed end--points.
For $a>a_*$ sufficiently close, their evolutions are regular for
all finite times and converge smoothly at every $t>T$ to the
continuation with the incoming pairing.

For $a<a_*$ sufficiently close, the standard extended flow makes
one transition at a transversal first contact $T_1(a)\to T$.
After matching the times of contact, the resulting flows converge
to the standard restart at the threshold, uniformly in Hausdorff
distance for all nonnegative elapsed times and smoothly in graph
coordinates on compact positive elapsed--time intervals. In particular
the same limit holds at every fixed $t>T$ without matching the times.
The map from the smooth initial tree to the support of its standard
extended flow at time $t$ is discontinuous at the threshold tree for
every fixed finite $t>T$.
\end{Teorema}

\begin{proof}
The equation $F_s=0$ determines the time of the unique minimum
in $I$ smoothly in $a$. The derivative of the minimum value is
$F_a>0$. For $a>a_*$ the height is positive everywhere by the sign
bounds in the proof of Theorem~\ref{vnew:bounce}. The smooth
dependence at the initial slice and on every positive--time slab
gives the claimed convergence, including on the connector.

For $a<a_*$ the minimum is negative. The strict convexity in $I$
gives two zeros of $F$ there and the first has strictly negative
time derivative. There were no earlier zeros. If
$D=F_a(\eps,a_*,s_*)$ and $B=F_{ss}(\eps,a_*,s_*)$, both positive,
the first zero obeys
\[
 \begin{split}
 T_1(a)&=T-\sqrt{2D/B}\,\sqrt{a_*-a}+O(a_*-a)\,,\\
 \ell'(T_1(a)-)&=-2\eps\sqrt{2DB}\,\sqrt{a_*-a}
                     +O(\eps(a_*-a))\,.
 \end{split}
\]
Indeed, putting $r=\sqrt{a_*-a}$ and $s=s_*+rv$,
$r^{-2}F(\eps,a_*-r^2,s_*+rv)$ extends smoothly to $r=0$ with
value $-D+Bv^2/2$. We apply the implicit function theorem at its
negative root and expand $F_s$ there. Thus the first contact is
transversal. Only the central curve collapses, and the trace has
the same four limiting rays as at the threshold.

At each contact, invert $y\mapsto X(y,s)$ on the upper right
arm to obtain $G(x)$ as in Lemma~\ref{vnew:flipped-graphs}.
Taking $\eps$ sufficiently small gives the common bounds
$c<G'\leqslant M_0$ by $X_y=c+O(\eps)$. The preceding smooth
dependence and $T_1(a)\to T$ imply uniform convergence of the
contact functions $X$ on $[0,1]$. The common strict lower bound
on $X_y$ gives uniform convergence of the inverse graphs.
Lemma~\ref{vnew:flipped-graphs} shows that the flipped networks
are immortal with no further transitions. Matching equal abscissae
on their arms and equal fractions of their connectors gives the
Hausdorff estimate uniformly in the elapsed time. The smooth
positive--time assertion follows from the same lemma. At a fixed
$t>T$ the elapsed times $t-T_1(a)$ tend to $t-T$, so the limits
are unchanged when the times are no longer matched.

The standard extended flow at $a_*$ uses the vertical connector.
The limit from $a>a_*$ has a positive horizontal connector at
each $t>T$. The two supports at that time are different because
an embedded regular tree determines the pairing of its fixed
end--points. The distinct compact supports have positive Hausdorff
distance, which proves discontinuity.
\end{proof}

\begin{proposizione}\label{vnew:odd}
Every integer $k\geqslant2$ occurs as the exact vanishing order
of the signed central length at a finite first contact in the same
critical rectangle. The signed solution gives a local continuation
with the incoming pairing for even $k$. For odd $k\geqslant3$
the standard restart is the unique weak tree continuation.
\end{proposizione}

\begin{proof}
We fix $s_0>0$ and let $\lambda_j=(2j+1)^2\mu$, $0\leqslant j\leqslant k$.
For the linearized equation we choose the coefficients
\[
 a_j=\frac{e^{\lambda_j s_0}}{\prod_{i\ne j}(\lambda_j-\lambda_i)}
\]
in formula~\eqref{vnew:heat-modes}. The resulting height is the leading
coefficient of the degree--$k$ interpolation polynomial for
$x\mapsto e^{-(s-s_0)x}$ at the $\lambda_j$. The divided--difference
mean value theorem gives the expression
$[-(s-s_0)]^k e^{-(s-s_0)\xi}/k!$ for some
$\xi\in[\lambda_0,\lambda_k]$. Thus the linear height is positive
for $s<s_0$, vanishes through order $k-1$ at $s_0$, and its
$k$--th derivative there is $(-1)^k$.

We hold $a_k$ fixed and vary the first $k$ coefficients of the
normalized height. At $\eps=0$ the Jacobian of the first $k$
time jets at $s_0$ is
$(( -\lambda_j)^r e^{-\lambda_j s_0})_{0\leqslant r,j<k}$,
which is invertible. Lemma~\ref{vnew:signed} and the implicit
function theorem give nearby coefficients for small $\eps>0$
making those jets vanish exactly. In a fixed neighborhood of
$s_0$ the $k$--th derivative keeps its sign and is bounded away from
zero for the normalized height. Taylor's integral formula gives
positivity to the left of the contact and the sign $(-1)^k$ to
the right. On the remaining compact part of $[0,s_0)$ the
positivity follows by convergence to the linear height. For small
amplitude the geometric slope bounds still hold. Starting at a
positive scalar time before $s_0$ gives smooth compatible data
whose first collapse is at scalar time $s_0$. For even $k$ the signed solution
reconstructs the claimed weak continuation, as in
Theorem~\ref{vnew:bounce}.

\emph{A necessary condition without reflection symmetry.}
To treat the odd orders we prove a necessary condition at an arbitrary
incoming cross under the hypotheses of this section.
For any integer $k\geqslant2$ put $d=2k$ and $m=d-1$.
Suppose the four trace graphs in the outward tangent frames of
Theorem~\ref{vnew:wide} satisfy, as $x\downarrow0$,
\[
 f_i(x,0)=c_i x^d+o(x^d)\,,\qquad f_{i,x}(x,0)=O(x^m)\,.
\]
We claim that any weak tree continuation retaining the wide pairing
at this cross satisfies
\[
 \ell_{\rm out}(h)=\frac{(2k)!}{\sqrt3\,k!}
 (c_{300}+c_{120}-c_{60}-c_{240})h^k+o(h^k)\,.
\]

For such a continuation we use the angle lift of Lemma~\ref{vnew:angle}.
The slope hypothesis gives trace rotations of order $O(|z|^m)$.
Let $Q=|z|^2+(4m-2)h$ and write
$\mathcal D=\partial_h-\partial_\ell^2-\lambda\partial_\ell$,
where $\ell$ is arclength and $\lambda$ the tangential speed.
Then $\mathcal DQ=4(m-1)$ and $|\partial_\ell Q|^2\leqslant4Q$,
so $\mathcal D(Q^m)\geqslant0$. The outward derivatives of $Q^m$
sum to zero at a $3$--point by the Herring condition.
The $3$--point maximum principle applied to $\theta^2-CQ^m$
gives $\theta^2\leqslant CQ^m$. To initialize it, the upper limit
of this difference as $h\downarrow0$ is at most zero uniformly
on the local ball. At the origin this follows from the original
angle estimate, and elsewhere from the trace rotation bound and
labeled tangent convergence. We increase $C$ to bound the values
at the outer cuts, where $Q$ is bounded below.

In the tangent coordinates of Theorem~\ref{vnew:wide}, the
arclength bound from the junction gives $|z|\leqslant C(|x|+\sqrt h)$
on arm $i$. Thus $|f_{i,x}|\leqslant C(|x|+\sqrt h)^m$. If its $3$--point is $P(h)$,
we write $b_i=\langle P\,\vert\,a_i\rangle$ and $d_i=\langle P\,\vert\,n_i\rangle$ for the $3$--point
coordinates in the outward reference frame $(a_i,n_i)$.
The original angle estimate and the $3$--point location bound from
the proof of Theorem~\ref{vnew:wide} ensure that
$[Kr,(K+1)r]$ is on every graph for $0<h\leqslant r^2$ and
a fixed large $K$. We average $f_i$ there against a smooth
unit--integral test in the variable $x/r$. Its initial value is $O(r^d)$
by the assumed trace expansion. The averaged time derivative is
$O(r^{m-1})$ by integration by parts in
$f_{i,h}=(\arctan f_{i,x})_x$. The slope bound makes the
difference between the average and $d_i$ of order $r^d$.
Taking $r=\sqrt h$ and using the two independent normals at
each $3$--point gives $|P(h)|\leqslant Ch^k$. Integration of the
slope bound gives $|f_i(x,h)|\leqslant C(|x|^d+h^k)$.

We rescale the four graphs by
\[
 F_i(v,t)=r^{-d}f_i(rv,r^2t)\,,\qquad
 B_i(t)=r^{-1}b_i(r^2t)\,,\qquad
 D_i(t)=r^{-d}d_i(r^2t)\,.
\]
They satisfy $F_{i,t}=\partial_v H_i$ with
$H_i=r^{-m}\arctan(r^mF_{i,v})$. The slopes and fluxes are
locally bounded, $B_i=O(r^m)$ and the end--point heights are
bounded for $0\leqslant t\leqslant1$. Extending by the constant
height $D_i$ to the left of $B_i$ gives local uniform
subsequential limits on $[0,+\infty)\times[0,1]$. Indeed,
averaging at a positive spatial coordinate with a smooth test
on scale $\delta$ changes the value by $O(\delta)$ and makes its
time modulus at most $C|t-t'|/\delta$, by the bounded flux.
The common spatial Lipschitz bound extends this compactness to
the origin. The trace expansion gives $F_i(v,0)\to c_i v^d$
locally uniformly for $v\geqslant0$.

For two arms $i,j$ incident to the same $3$--point, the limiting
difference of the extended graphs is the Neumann heat evolution
of their initial difference. To see the boundary condition,
we take a smooth compactly supported test $\psi$ on the halfline,
constant near zero and extended by that constant to the left.
We use the moving end--point identity~\eqref{vnew:moment} at the new
scale. We subtract the two integrals of $F_i\psi$ and $F_j\psi$ over their
actual graph domains and add the correction
$\tfrac12\psi(0)(B_iD_i-B_jD_j)$. The end--point fluxes are equal
by the common angle lift. The correction cancels the velocity
terms because, for $P_r(t)=P(r^2t)$, the quantity
$B_iD_i'-B_i'D_i=r^{-d-1}\det(P_r,P_r')$
is independent of the frame. The correction and the strips
between $B_i,B_j$ and zero vanish in the limit, and
$H_i-F_{i,v}=O(r^{2m})$ on bounded intervals. Integrating the flux
against $\psi'$ gives the weak Neumann heat equation. Tests with
$\psi'(0)=0$ follow by flattening on $[0,\delta]$, since the
second derivatives of the modified tests are uniformly bounded
there. Even reflection gives the heat equation on the line.
Its solution in the growth class $C(1+|v|^d)$ is unique by
mollification and comparison with
$\eta e^{(d+2)(d+1)t}(1+v^{d+2})$, followed by $\eta\downarrow0$.

For the ordered pairs $(i,j)=(300,60)$ and $(240,120)$ the initial
difference on the line is $(c_i-c_j)v^{2k}$. The heat evolution of
$v^{2k}$ is the polynomial $\sum_{p=0}^k t^p\partial_v^{2p}(v^{2k})/p!$,
with value $(2k)!/k!$ at $(0,1)$. Since $B_i,B_j\to0$, the uniform
slope bounds allow us to evaluate the limiting difference there
using $D_i(1)-D_j(1)$. In both cases $n_i-n_j=\sqrt3 e_1$, so
\[
 \lim_{r\downarrow0}\frac{\sqrt3\,\langle P(r^2)\,\vert\,e_1\rangle}{r^{2k}}
 =\frac{(2k)!}{k!}(c_i-c_j)\,,
\]
where $P=R$ for the first pair and $P=L$ for the second.
The limit is independent of the subsequence. Subtraction gives the
claimed expansion since
$\langle R-L\,\vert\,e_1\rangle=\ell_{\rm out}(h)(1+O(h))$
by Lemma~\ref{vnew:angle}. A negative coefficient excludes the wide
pairing. A nonnegative coefficient alone gives no existence or
uniqueness conclusion.

\emph{Application to the odd orders.}
Let $k$ be odd. We denote the nonlinear
signed height by $j(s)$. Successive time differentiation of
equation~\eqref{vnew:signed-eq} gives, for $p\geqslant1$,
\[
 \partial_s^p u=A(u_y)^p\partial_y^{2p}u+R_p\,,
\]
where $R_p$ is a smooth expression in the spatial derivatives
through order $2p-1$ and vanishes on affine functions. This follows
by substituting the equation for $u_s$ at each differentiation.
At $(0,s_0)$ we use $\partial_s^p u(0,s_0)=0$ for $p<k$
and $\partial_s^p u_y(0,s_0)=0$ for every $p$. Inductively the
time identity determines the even spatial jet, and its $y$ derivative
the following odd jet. All spatial derivatives of orders
$2,\ldots,2k-1$ vanish, and
$A(0)^k\partial_y^{2k}u(0,s_0)=j^{(k)}(s_0)$. Thus the
contact arm has expansion
\begin{equation}\label{vnew:odd-trace}
 X(y,s_0)=cy+\beta y^d+O(y^{d+1})\,,\qquad
 \beta=\frac{j^{(k)}(s_0)}{d!A(0)^k}<0\,.
\end{equation}

For the smooth trace in~\eqref{vnew:odd-trace}, the normal projections
of the horizontal perturbation on the lower and upper right arms
have leading terms $\sqrt3\,\beta y^d/2$ and $-\sqrt3\,\beta y^d/2$,
respectively. The ratio of the absolute ordinate to the outward tangent
coordinate tends to $\sqrt{A(0)}$. The smooth graphs therefore satisfy
both trace hypotheses with
\[
 c_{300}-c_{60}=\sqrt3\,\beta A(0)^k\,,\qquad
 c_{240}-c_{120}=-\sqrt3\,\beta A(0)^k
\]
by reflection of the trace. Retaining the wide pairing would give
\[
 \ell_{\rm out}(h)=\frac{2j^{(k)}(s_0)}{k!}h^k+o(h^k)<0
\]
for small $h>0$, a contradiction. Thus every weak continuation switches
pairing. Corollary~\ref{vnew:compare} identifies it geometrically
with the standard restart.
\end{proof}

\section{Estimates across restarts}\label{v2:marked}

Throughout Sections~\ref{v2:marked}--\ref{v5:finiteness}, let
$(\SS_t)_{0\leqslant t<T^*}$ be a given extended flow of
Definition~\ref{v15:ext} in a smooth bounded strictly convex domain.
We specify the inputs from the restart theorem. The transition times
are locally finite below $T^*$. At each transition we have the incoming
trace of Proposition~\ref{v15:sing} and the outgoing regular flow with
the same fixed end--points. By Theorem~\ref{v15:thmC}, the outgoing
trees converge to the trace in Hausdorff distance and as length measures,
with labeled $C^1$ convergence as in Definition~\ref{v2:flow-out}(i).
The two outgoing $3$--points approach the cross and the surviving arms
switch from the wide pairs to the narrow pairs. These are the restart
properties used in the proof of finiteness. We use the expander profile
also supplied by Theorem~\ref{v15:thmC} for the observation about the
length derivative and for the alternative proof of strict loss in
Lemma~\ref{v3:strictloss}.

\subsection{Monotonicity}

We first integrate the Gaussian identity over compact time windows. The
common length measures at the traces allow us to add the identities from
the regular stretches.

For $q\in\R^2$ and $t_0>0$ we put
\[
\Phi_{q,t_0}(t)=\int_{\SS_t}\rho_{q,t_0}(\cdot,t)\,\dd s\,.
\]

\begin{lem}\label{v15:mono}
Let $\SS_t$ satisfy the hypotheses of this section. Then the map $t\mapsto\mu_t=\HH^1\llcorner\SS_t$ is
weakly continuous on $[0,T^*)$. For $q\in\R^2$, $t_0>0$ and
$0\leqslant t_1<t_2<\min\{t_0,T^*\}$ we have
\[
\Phi_{q,t_0}(t_2)+\int_{t_1}^{t_2}\!\!\int_{\SS_t}\Big|\underline{k}+\frac{(x-q)^\perp}{2(t_0-t)}\Big|^2\rho_{q,t_0}\,\dd s\,\dd t
=\Phi_{q,t_0}(t_1)+\int_{t_1}^{t_2}\sum_rb_r(t)\,\dd t\,,
\]
Here $b_r$ is the fixed end--point term in \cite[Lemma~2.3]{BMN1}. The bound
\cite[inequality~(2.7)]{BMN1} holds for each end--point over the entire interval.
Consequently the uniform length--ratio bound of \cite[Proposition~2.4]{BMN1}
holds, including at the traces. At any interior point of a finite terminal
time, the rescaled limit set and its classification follow from the
time--window and single--slice arguments detailed below.
\end{lem}

\begin{proof}
\emph{Continuity.} As $t\uparrow t_k$, the measures $\mu_t$ converge to
$\HH^1\llcorner\SS_{t_k}$ by Proposition~\ref{v15:sing}. As $t\downarrow t_k$ they
converge to the same limit by the length trace in Definition~\ref{v2:flow-out}(i).
Since all the networks lie in the compact set $\overline \Omega$, also the total length
is continuous.

\emph{The identity.} We apply the regular identities on compact subintervals
of each regular stretch. An interval beginning at a regular time and ending
just before a restart is half--open as an interval of smooth flow. We take
limits at its ends using weak continuity for the tested length, monotone
convergence for the nonnegative dissipation, and integrability of the
end--point terms. On any compact preterminal time window there are finitely
many stretches to add. The Gaussian integrals at their common traces cancel.
The estimate on each $b_r$ is obtained by integrating its pointwise
bound once over the whole window. Thus the estimate counts each fixed
end--point once. The same passage applies to the localized first variation
of \cite[Lemma~2.2]{BMN1}. Taking its test function equal to one on the union of
the slices gives finite curvature energy by length dissipation, and the
length--ratio bound follows from the proof of \cite[Proposition~2.4]{BMN1}
and weak continuity. Differential identities are used on regular stretches.

When the matched expander profile is available, the outgoing length
derivative tends to $-\infty$ at the transition. Indeed, after an event
$(y,t_k)$ the outgoing arcs, dilated about $y$ by the factor $(2h)^{-1/2}$,
converge smoothly on compact sets to the unbounded curves of an expander, by
Definition~\ref{v2:flow-out}(ii), and these curves are not straight, by
Lemma~\ref{v15:transition}(c). Hence there is $c>0$ such that
$\int_{\SS_{t_k+h}}k^2\,\dd s\geqslant c/\sqrt h$ for $h>0$ small, while by
\cite[formula~(2.2)]{BMN1}, applied with a function $\varphi$ equal to one in a
neighborhood of $\overline \Omega$, this integral is minus the derivative of the
total length.

\emph{Rescaled limit sets.} At an interior base point the fixed end--points
escape under rescaling. The integrated Gaussian identity and the end--point
bound give finite integrated shrinker defect and convergence of the
Gaussian integral, as in \cite[Lemma~2.6]{BMN1}. The time--shift estimate
of \cite[Lemma~2.9]{BMN1} follows from the localized rescaled identity of
\cite[Lemma~2.5]{BMN1} integrated across the traces, Cauchy--Schwarz and the
uniform length--ratio bound. The latter bound also
controls the Gaussian tails in the density comparison. Weak measure
continuity gives connectedness of the rescaled limit set as in
\cite[Lemma~2.10]{BMN1}. By the time--shift estimate and integrability of the
defect, every limit can be reached along a sequence of regular times with
defect tending to zero, as in \cite[Lemma~2.11]{BMN1}. The rescaled limit set
therefore consists of slices of static backward tangents, by
\cite[Corollary~2.16]{BMN1}. The single--slice results in
Remark~\ref{v15:slices} and connectedness give the classification and the
common rotation orbit of \cite[Theorem~3.2 and Corollary~3.8]{BMN1}.
The density calculation at a point of a regular slice is the local
smooth calculation in the proof of \cite[Lemma~2.7]{BMN1}. The use of
\cite[Theorem~A]{BMN1} in Corollary~\ref{v3:thmH} will be on the final smooth
interval.
\end{proof}

\begin{oss}\label{v15:slices}
The same proofs show that \cite[Propositions~2.14 and~3.1]{BMN1},
\cite[Lemmas~2.15,~2.25 and~3.4]{BMN1}, \cite[Theorem~3.2]{BMN1}
and \cite[Corollary~3.5]{BMN1} hold for every sequence of embedded regular trees
$\SS^k$ with $M$ $3$--points with the following properties: their end--points leave every
compact set, their length ratios $r^{-1}\HH^1(\SS^k\cap B_r(x))$ are bounded
uniformly in $x$, $r$ and $k$, and
\[
\int_{\SS^k}\Big|\underline{k}+x^\perp\Big|^2\widetilde\rho\,\dd\sigma\to0\,,
\]
where $\underline{k}$ is the curvature vector of $\SS^k$. Indeed, their proofs use
the length bound, the vanishing defect, and the local tree topology in
disks. There are finitely many combinatorial types with the given labeled
end--points, so we pass to one type and relabel its interior vertices and
curves consistently. We call
such a sequence a \emph{good sequence of slices}. These proofs concern single
time slices, so they use no differential identity in time; the differential
identities are used only on the regular stretches, as in Lemma~\ref{v15:mono}.
\end{oss}

By Lemma~\ref{v15:mono} and \cite[inequality~(2.7)]{BMN1}, for $q\in \Omega$ and
finite $t_0\in(0,T^*]$ the limit
\[
\widehat\Theta(q,t_0)=\lim_{t\uparrow t_0}\Phi_{q,t_0}(t)\,,
\]
which we call the \emph{Gaussian density} of the flow at $(q,t_0)$, exists. It is
upper semicontinuous. Indeed, let $(q_j,s_j)\to(q,s)$ with $q\in \Omega$ and
$s_j,s\in(0,T^*]$ finite, and let
\[
\omega(r)=\frac{M+2}2\operatorname{erfc}\Big(\frac{\dist(q,\partial \Omega)}{4r}\Big)\,.
\]
For $0<r<\sqrt{s}$ and $j$ large, Lemma~\ref{v15:mono} and \cite[inequality~(2.7)]{BMN1} give
\[
\widehat\Theta(q_j,s_j)\leqslant\Phi_{q_j,s_j}(s_j-r^2)+\omega(r)\,.
\]
Letting first $j\to+\infty$, by weak continuity at the time
$s-r^2<T^*$ (which the times $s_j-r^2$ may approach from either side) and since
the networks lie in the bounded set $\overline \Omega$, and then $r\to0$, we get
$\limsup_j\widehat\Theta(q_j,s_j)\leqslant\widehat\Theta(q,s)$. At an event the density is $2$, by
Proposition~\ref{v15:sing}, while at a $3$--point it is $\frac32$ and at an interior
point of a curve it is $1$, as in the proof of \cite[Lemma~2.7]{BMN1}.

\subsection{Surviving arcs and $3$--points}
Near a point of the limit network which is neither an irregular point nor a
$3$--point, the flow remains smooth through a remote restart. We
prove this with the classical regularity theory for parabolic equations in one
space dimension.

\begin{lem}\label{v4:survivors}
At a standard transition, each outgoing surviving $3$--point converges to the corresponding regular
$3$--point of the trace, and the two new $3$--points at each irregular point converge to that point. In
particular every surviving labeled curve has convergent end--points.
\end{lem}
\begin{proof}
Proposition~\ref{v15:sing} gives the incoming convergence.
On the outgoing side, the trace in Definition~\ref{v2:flow-out}(i) gives
convergence at each surviving $3$--point, and the matched switch hypothesis
gives convergence of the two new $3$--points to their cross. We record also how the length trace controls collars of the
irregular end--points, which will be useful below.

We choose compact subarcs of all surviving trace curves, omitting only collars of
their end--points whose total length is less than $\varepsilon$. The corresponding
labeled outgoing subarcs converge in $C^1$. Since the total outgoing length
converges to the trace length by Definition~\ref{v2:flow-out}(i), the total
length of all omitted outgoing pieces is at most $\varepsilon+o(1)$.
Each omitted collar has an end--point at a retained subarc. Each new
curve has vanishing length by the same estimate, and its end--points
converge to the corresponding cross. Hence a collar cannot travel a
fixed positive distance from its trace end--point as
the outgoing time tends to the transition and then $\varepsilon\downarrow0$.
In particular no omitted collar can create additional intersections
with a fixed circle separated from all trace vertices.
\end{proof}

\begin{lem}\label{v20:across}
Let $\SS_t$ satisfy the hypotheses of this section, let $t_k$ be one of its transition times, and let
$x_1\in\SS_{t_k}\cap \Omega$ be a point which is neither an irregular point nor a
$3$--point of $\SS_{t_k}$. For a unit vector $e$ and $r>0$ we denote by
\[
Q_r(x_1,e)=\big\{x_1+\lambda e+z\,\mathrm Re\,\,\big\vert\,\,|\lambda|<r,\ |z|<r\big\}
\]
the open square centered at $x_1$ with sides parallel to $e$ and $\mathrm Re$. Then
there are a unit vector $e$ and two numbers $r>0$ and $\delta>0$ with the
following property. For $|t-t_k|\leqslant\delta$ the set $\SS_t\cap Q_r(x_1,e)$ is
the graph
\[
\big\{x_1+\lambda e+u(\lambda,t)\,\mathrm Re\,\,\big\vert\,\,|\lambda|<r\big\}
\]
of a function $u\in C^\infty([-r,r]\times[t_k-\delta,t_k+\delta])$, which solves
the equation
\begin{equation}\label{v20:graphcsf}
\partial_tu=\frac{\partial_\lambda^2u}{1+(\partial_\lambda u)^2}\,.
\end{equation}
In particular the curvature flow is smooth in a neighborhood of $(x_1,t_k)$.
\end{lem}

\begin{proof}
\emph{Step 1: the graph representation.} By Proposition~\ref{v15:sing} and by the
definition of a flow out, the point $x_1$ is an interior point of a curve of
$\SS_{t_k}$, which is the limit in $C^1$, as $t\uparrow t_k$, of a curve of $\SS_t$
and, away from the irregular points, the limit in $C^1$, as $t\downarrow t_k$, of
the corresponding surviving curve. Moreover, the networks $\SS_t$ converge to
$\SS_{t_k}$ in Hausdorff distance from both sides, and $\SS_{t_k}$ is embedded. We
call \emph{labeled curve} the curve of $\SS_t$ converging to the curve of $\SS_{t_k}$
through $x_1$, for $t$ on either side of $t_k$. Its end--points converge to the
end--points of the limit curve, by Proposition~\ref{v15:sing} for $t<t_k$, and by
Lemma~\ref{v4:survivors} for $t>t_k$; hence they stay at distance bounded below
from $x_1$.

We first exclude a second sheet of $\SS_t$ near $x_1$. Let $\varrho>0$ be such that
$\overline B_{2\varrho}(x_1)\subseteq \Omega$, the end--points of the labeled curve lie
outside $\overline B_{2\varrho}(x_1)$ for $t$ close to $t_k$, and
$\SS_{t_k}\cap\overline B_{2\varrho}(x_1)$ is an arc $\gamma$ of the curve through
$x_1$, which meets the circle $\partial B_{2\varrho}(x_1)$ in two points. We
claim that, for $t$ close to $t_k$, the set $\SS_t\cap B_\varrho(x_1)$ is contained
in the labeled curve. Otherwise there are times $t_i\to t_k$ and points
$x_i\in\SS_{t_i}\cap B_\varrho(x_1)$ not on the labeled curve. The path of the tree
$\SS_{t_i}$ from $x_i$ to an end--point ends on $\partial \Omega$, outside
$\overline B_{2\varrho}(x_1)$, and it can reach the labeled curve only through one
of its end--points, which also lie outside $\overline B_{2\varrho}(x_1)$. Hence its
initial part, up to its first point on $\partial B_{2\varrho}(x_1)$, is disjoint
from the labeled curve and crosses the annulus
$B_{2\varrho}(x_1)\sm B_\varrho(x_1)$, so that its length is at least $\varrho$.
Therefore
\[
\mu_{t_i}\big(\overline B_{2\varrho}(x_1)\big)\geqslant
\HH^1\big(\text{labeled curve of $\SS_{t_i}$}\cap B_{2\varrho}(x_1)\big)+\varrho\,.
\]
As $i\to+\infty$, the lower limit of the first term on the right is at least
$\HH^1(\gamma\cap B_{2\varrho}(x_1))=\mu_{t_k}(\overline B_{2\varrho}(x_1))$, by
$C^1$ convergence on compact subarcs of the surviving curve. The weak convergence of the
length measures, given by Lemma~\ref{v15:mono}, gives
$\limsup_i\mu_{t_i}(\overline B_{2\varrho}(x_1))\leqslant
\mu_{t_k}(\overline B_{2\varrho}(x_1))$. This contradiction proves the claim.

The collar argument in the proof of Lemma~\ref{v4:survivors} also excludes
returns to this ball by an omitted end--point collar of the labeled curve itself:
such a return would require a fixed positive length outside the retained
subarc. Thus all portions of that curve in a smaller ball are governed by its
local $C^1$ convergence.
Let $e$ be a unit vector tangent to the curve of $\SS_{t_k}$ through $x_1$. By the
claim and this $C^1$ convergence, there is a
cylinder on $(-2r,2r)\times(t_k-2\delta,t_k+2\delta)$ on which the only local
arc is the graph of $u$, with $|\partial_\lambda u|\leqslant1$. We choose
the square and time window small enough that the graph stays away from its
horizontal sides. On compact spatial subintervals $u(\cdot,t)$ converges
in $C^1$ to $u(\cdot,t_k)$ from both sides. For $t\neq t_k$ the graph is smooth
and solves equation~\eqref{v20:graphcsf}.

\emph{Step 2. Regularity across the trace.} Put $v=\partial_\lambda u$ and
$A(v)=(1+v^2)^{-1}$. On each side of $t_k$ the smooth slope satisfies
$v_t=\partial_\lambda(A(v)v_\lambda)$. We have $|v|\leqslant1$, and the
$C^1$ convergence gives a common continuous trace of $v$ at $t_k$. Also
$|v_\lambda|\leqslant 2^{3/2}|k|$ on the graph. The length identity on the
two regular stretches and length continuity at $t_k$ therefore give
$v_\lambda\in L^2_{\mathrm{loc}}$ on the full cylinder. Integrating by
parts on each side against a smooth compactly supported test $\phi$ gives
opposite time boundary contributions at $t_k$ with the same trace. Thus
\[
 \iint\bigl(-v\phi_t+A(v)v_\lambda\phi_\lambda\bigr)\,\dd\lambda\,\dd t=0
\]
on the full cylinder. This is a bounded weak solution of a uniformly
parabolic divergence form equation with $\frac12\leqslant A(v)\leqslant1$.
Interior H\"older regularity gives H\"older continuity of $v$, and hence of
$A(v)$. Interior divergence form Schauder estimates then give a H\"older
continuous spatial derivative $v_\lambda$ \cite[Chapters~III and~IV]{lasolura}.
The identity $u_t=A(v)v_\lambda$ holds distributionally across the trace
by the same time integration, now using continuity of $u$. Hence
$u_{\lambda\lambda}$ and $u_t$ are H\"older continuous locally, and
interior Schauder estimates and differentiation of
\eqref{v20:graphcsf} give smoothness. Restricting to a smaller closed
cylinder gives the assertion.
\end{proof}

\begin{oss}\label{v21:INS}
At an interior point of a surviving curve away from the
irregular points of $\SS_{t_k}$, the
outgoing convergence is as smooth as the initial curve in the constructions
of~\cite{Ilnevsch,LiMazPlSa}. For the first construction see \cite[Theorem~11.9]{mannovplusch}.
The limit of the incoming tree flow with bounded curvature is smooth on
such parts of the curves \cite[Theorem~10.26]{mannovplusch}. The argument given above
proves the local evolution through the restart using the properties in the
definition of a flow out.
\end{oss}

\subsection{Convex hulls and reflection at a fixed end--point}\label{v4:leafprelim}

The next two lemmas apply to every finite number of $3$--points and enter the
general finiteness theorem. They do not require a uniform lower bound on
boundary--curve lengths.

\begin{lem}\label{v17:hull}
Let $(\SS_t)_{0\leqslant t<T^*}$ satisfy the hypotheses of this section
with any finite number $M$ of $3$--points. We put
$K=\operatorname{conv}\SS_0$. The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item We have $\SS_t\subseteq K$ for every $t\in[0,T^*)$, and $K\cap\partial \Omega$ is the
set of the end--points.
\item For every end--point $P$, the closed convex cone $S_P$ generated by $K-P$
contains no line, that is, $S_P\cap(-S_P)=\{0\}$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} Let $h$ be an affine function with $h\geqslant0$ on $\SS_0$.
On a regular stretch, a minimum point of $h$ on $\SS_t$ is not a $3$--point, unless
$h$ is constant. Indeed, at a $3$--point the three derivatives
$\langle\nabla h\,\vert\,\tau^e\rangle$ along the curves would be nonnegative, and they
sum to zero by formula~\eqref{eq:herring}, so $\nabla h$ would be orthogonal to
three unit vectors at angles $2\pi/3$. At an end--point we have $h\geqslant0$, and
at an interior point of a curve the function $h$ solves
$\partial_th=\partial_s^2h+\lambda\,\partial_sh$, where $s$ is the arclength and
$\lambda$ the tangential velocity. So the maximum principle gives
\[
\min_{\SS_t}h\geqslant\min\Big\{\min_{\SS_{t'}}h,0\Big\}
\]
for $t'<t$ in the same stretch. At a singular time $t_k$ the networks converge
in Hausdorff distance to $\SS_{t_k}$ from both sides, by Proposition~\ref{v15:sing} and
by the definition of a flow out, which supplies convergence at the original scale. Hence $h\geqslant0$ on every $\SS_t$, and
intersecting over all such functions $h$ we get $\SS_t\subseteq K$. Finally, a
point of $\partial \Omega$ which is a convex combination of points of $\overline \Omega$
coincides with all of them, by the strict convexity of $\Omega$. Since $\SS_0$ meets
$\partial \Omega$ only at the end--points, the same holds for $K$.

\emph{Proof of (b).} Let $\nu$ be the inner unit normal to $\partial \Omega$ at $P$, so
that $\overline \Omega\sm\{P\}\subseteq\{\langle x-P\,\vert\,\nu\rangle>0\}$. Let $e$ be the curve
of $\SS_0$ ending at $P$, let $\tau_P$ be its unit tangent at $P$, and let $\Sigma$
be the closure of the set of directions $(x-P)/|x-P|$ with
$x\in\SS_0\sm\{P\}$. For $r>0$ small we have $\SS_0\cap B_r(P)\subseteq e$. The
directions of the points of the compact set $\SS_0\sm B_r(P)\subseteq\overline \Omega\sm\{P\}$
satisfy $\langle u\,\vert\,\nu\rangle\geqslant c_r$ for a constant $c_r>0$, while the
directions of the points of $e\cap B_r(P)\sm\{P\}$ tend to $\tau_P$ as $r\to0$.
Hence $\Sigma$ is a closed subset of the closed semicircle
$\{\langle u\,\vert\,\nu\rangle\geqslant0\}$ containing at most one of its end--points
$\pm\mathrm R\nu$, so it lies in a closed arc of length smaller than $\pi$. The
closed convex cone generated by $\Sigma$ contains $K-P$, hence $S_P$, and it
contains no line.
\end{proof}

Next, we double the flow by the reflection in an end--point, which turns the end--point into
an interior point of a smooth curve. A Jordan domain for the doubled flow is
provided by~\cite[Lemma~6.1]{BMN1}.

\begin{lem}\label{v17:refl}
Let the flow have $M$ $3$--points, let $P$ be an end--point, let $R_P(x)=2P-x$, let $t_0>0$ be a
regular time before the first transition (or any positive regular time if there is no transition), and let
$\mathcal G_t=\SS_t\cup R_P\SS_t$ for $t\in[t_0,T^*)$. On every
$[a,b)$ with $a$ regular and $b$ at or before the right end of its regular
stretch, $\mathcal G_t$ satisfies hypothesis~\textup{(H$_{\Omega'}$)}, with
$2M$ $3$--points and $2M+2$ fixed end--points. Here
$\Omega'=\Omega\cup R_P\Omega\cup B_\varepsilon(P)$ is the fixed Jordan
domain of \cite[Lemma~6.1]{BMN1}, with $P\in\Omega'$. The events are the
original events and their reflections, with distinct centers in the two
halves. The integrated identity of Lemma~\ref{v15:mono} and the good--slice
classification of Remark~\ref{v15:slices} apply to the double, in particular
at $(P,T^*)$ for finite $T^*$.
\end{lem}

\begin{proof}
The reflection construction of \cite[Lemma~6.1]{BMN1} joins the two
incident curves smoothly at $P$ on each regular stretch. Its domain
construction uses only $\Omega$ and $P$, so the same domain works on
every stretch. At a restart the two halves still meet only at $P$, and
each event lies in one half away from $P$. The joined length measure is
$\mu_t^{\mathcal G}=\mu_t^{\SS}+(R_P)_\#\mu_t^{\SS}$ at every time. This
gives weak continuity and a length--ratio bound $2C_L$ on all finite
windows. Hausdorff continuity and the incoming speed bounds pass directly
to the double. The localized first variation integrates by weak continuity.
For the Gaussian identity we add those of the two halves. At $P$ the
incident tangents are opposite, so the two boundary terms cancel for
every spatial and temporal pole. The other end--point terms have the
same bounds as before and those end--points stay a positive distance
from $P$. Thus the finite shrinker defect, the time--shift estimate and
the connectedness and good--time arguments of Lemma~\ref{v15:mono} apply
at $(P,T^*)$. The remaining classification is on individual regular
slices with all end--points escaping. Near $(P,t_k)$ the common $C^1$
trace up to the fixed end--point and the smooth joined graph on the
regular stretches also give the weak gluing of Lemma~\ref{v20:across}.
\end{proof}

\section{Local estimates and calibration}\label{v3:extended}

Throughout this section the flow satisfies the hypotheses at the start of
Section~\ref{v2:marked} and has $M$ $3$--points. We first verify that the displacement and clearance
estimates in~\cite{BMN1} apply to these flows. We use them to exclude
multiple lines. We then bound the number of approaching $3$--points and
exclude events in bounded parabolic regions of a cluster by calibrated
cuts.

\subsection{Trajectories of $3$--points and energy}

We call $(x_*,T^*)$ an \emph{interior accumulation center} if $T^*<+\infty$,
$x_*\in\Omega$ and there are events $(x_j,t_j)\to(x_*,T^*)$ with
$t_j\uparrow T^*$. We make no multiplicity assumption at such a center.

On a compact interval $[a,b]\subseteq[0,T^*)$ a \emph{$3$--point trajectory}
is a continuous map $J$ following a $3$--point at each regular time and a
$3$--point or a $4$--point at each singular time. By
Proposition~\ref{v15:sing} and Lemma~\ref{v4:survivors} we can follow
$3$--points in either direction. A surviving $3$--point keeps its incidences.
At a cross either incoming $3$--point can be matched with either outgoing
$3$--point. Simultaneous events involve disjoint pairs, and only finitely
many matchings are needed on $[a,b]$.

We put $\mu_t=\HH^1\llcorner\SS_t$ and
\[
 E(B;[a,b])=\int_a^b\int_{\SS_t\cap B} k^2\,\dd s\,\dd t \,,
\]
where the time integral is over regular times. We use the same notation after a fixed parabolic
similarity. Under spatial dilation by $\lambda$, $E$ and distances are both multiplied by $\lambda$.

\begin{corollary}\label{v3:thm:cost}
Let $C_L$ be the uniform length--ratio bound and $A>0$.
There are $R<+\infty$ and $c>0$ depending only on $M,C_L,A$ such that
the following holds on every compact preterminal interval $[a,b]$.
Suppose a $3$--point trajectory satisfies
\[
 d=|J(b)-J(a)|>0\,,\qquad b-a\leqslant A d^2 \,.
\]
For $z=J(a)$ or $z=J(b)$, if $B_{Rd}(z)$ contains no fixed end--point, then
\[
 E(B_{Rd}(z);[a,b])\geqslant c d \,.
\]
\end{corollary}
\begin{proof}
We check the hypotheses of~\cite[Subsection~4.2]{BMN1}.
There are finitely many singular times on the interval. The fixed end--points
are unchanged. Proposition~\ref{v15:sing} and Definition~\ref{v2:flow-out}
give Hausdorff and weak length continuity at each transition.
Lemma~\ref{v15:mono} supplies the uniform length--ratio bound, also at
singular times. On a regular piece two normal velocity equations at
angles $2\pi/3$ give $|J'|\leqslant 2\sup |k|$. Thus the speed is locally
bounded there and bounded from the left at every event by the incoming
curvature bound of Definition~\ref{v15:ext}(i). On the outgoing side only
positional continuity at the transition is required.
The conclusion follows from~\cite[Theorem~4.2]{BMN1}.
\end{proof}
\subsection{Clearance and sheets at an interior terminal point}\label{v3:sec:clear}

We fix $x_*\in \Omega$, $T=T^*<+\infty$. We write $\mathfrak t=-\frac12\log(T-t)$ and
$\widetilde{\SS}_{\mathfrak t}=e^{\mathfrak t}(\SS_t-x_*)/\sqrt2$. For $r_j\downarrow0$ we use the frozen networks
\[
             \Gamma^j_u=r_j^{-1}(\SS_{T+r_j^2u}-x_*)\,,
             \qquad -T/r_j^2\leqslant u<0 \,.
\]
Every fixed compact interval in $(-\infty,0)$ lies in this time domain for all sufficiently large $j$.
We may also rotate a whole frozen window by a fixed angle depending on $j$.

At this interior point Lemma~\ref{v15:mono} gives the time--shift estimate,
the connected rescaled limit set, and access to each limit along regular
good slices. By \cite[Corollary~2.16]{BMN1} the limits are slices of static
tangent flows. The slice classification in \cite[Theorem~3.2]{BMN1} and the
rotation--orbit conclusion of \cite[Corollary~3.8]{BMN1} give one line
multiplicity or one cluster cone, up to rotation.

We write $\widetilde\mu_s$ for the length measure of
$\widetilde{\SS}_s$. With $s_j=-\log r_j$, we pass to a subsequence so that
$\widetilde\mu_{s_j}$ converges weakly on compact sets to a cone measure
$\mu_C$, possibly zero. For any compact interval $I\subseteq(-\infty,0)$
and any $u_j\in I$, we write $c_j=\sqrt{-2u_j}$ and $D_c(x)=cx$. The length
measure of $\Gamma^j_{u_j}$ is
\[
 c_j(D_{c_j})_\#\widetilde\mu_{s_j-\frac12\log(-u_j)}\,.
\]
The shifts are bounded. By \cite[Lemma~2.9]{BMN1} in the integrated form
of Lemma~\ref{v15:mono}, the shifted measures have the same limit.
Every subsequence of $c_j$ has a further subsequence tending to some $c>0$,
and $c(D_c)_\#\mu_C=\mu_C$. This proves convergence for every choice of
$u_j$, uniformly on $I$ for each compactly supported continuous test.
For rotated windows we first extract a convergent sequence of rotations.

The preceding verification on regular pieces and across restarts applies
on all compact rescaled time intervals. All fixed end--points escape to infinity.
By \cite[Lemma~4.6(a)]{BMN1} the supports on compact sets lie uniformly
in shrinking neighborhoods of $\operatorname{spt}\mu_C$ and for every finite $K$
\begin{equation}
                     E^j(B_K;I)\to0 \,.
 \label{v3:eq:frozenenergy}
\end{equation}

\begin{lem}\label{v3:lem:clear}
Let $\Gamma^j$ be a frozen subsequence with static limit $\mu_C$, let $K\subseteq\R^2$ and
$I\subseteq(-\infty,0)$ be compact, and suppose that every point of $K\cap\operatorname{spt}\mu_C$
has a neighborhood in which $\operatorname{spt}\mu_C$ is a segment of a straight line through that
point. Then there is $j_0$ such that for $j\geqslant j_0$ and every $u\in I$ the network
$\Gamma^j_u$ has no $3$--point and no irregular point in $K$. The multiplicity of the straight
portions is arbitrary, and $M$ is any finite number.
\end{lem}
\begin{proof}
Each $3$--point and each irregular point at a transition admits an incoming
trajectory. We apply \cite[Lemma~4.6(b)]{BMN1} on a slightly larger compact
negative--time interval, using the convergence just proved.
\end{proof}

\begin{lem}\label{v3:lem:zeros}
Let $\Sigma$ be a fixed segment in physical or frozen coordinates. Let $[a,b]$ be a compact
preterminal slab with regular end--points, with $a$ strictly later than the initial time of the
flow in the chosen coordinates. Suppose the ends of $\Sigma$ stay off the network and a
neighborhood of $\Sigma$ in the spatial domain stays free of end--points, $3$--points and irregular
points, including at the traces. Then the intersection count is finite and nonincreasing on
$[a,b]$, with strict decrease across any tangency at a time in $(a,b)$.
\end{lem}

\begin{proof}
This is proved on one smooth stretch in~\cite[Lemma~2.18]{BMN1}. At a restart, Lemma~\ref{v20:across}
gives a two--sided smooth spacetime graph at each trace point in our neighborhood, since every
such point is an interior point of a surviving arc. We explain the comparison at the trace,
including finiteness before isolating individual zeros.

We choose $d>0$ so the $3d$--collar of the segment avoids vertices at the trace and the $3d$--balls
about its ends miss the trace. Every trace point on the supporting line in the $2d$--collar
belongs to the segment. On each curve, a component in the open $2d$--collar reaching
the segment uses at least $4d$ arclength between its two exits, because the collar
contains no vertices. Finite total length therefore bounds the number of such
components. We trim each to the smallest closed parameter interval containing its part
at distance at most $d$. Its ends are off the line. Slightly extend each trimmed arc and use a thin normal tube over the smooth trace
arc. Finitely many charts of Lemma~\ref{v20:across} cover it. In each, projection to the trace arc
is locally invertible for nearby times. On overlaps the single local continuations agree, so on
the trimmed interval they give one smooth parametrization $\gamma(x,t)$ as a normal graph over the
trace, with $|\gamma_p|$ bounded below. Hausdorff continuity and these single--graph charts
exclude other intersections for times sufficiently close to the event.

The signed height $f$ over the supporting line satisfies $f_t=|\gamma_p|^{-2}f_{pp}+B f_p$ with
$B$ smooth because the normal part of the parametrized velocity is the curvature vector. Its end--point
values remain nonzero. The scalar zero--number theorem quoted in \cite[Lemma~2.18]{BMN1} applies
across the event and gives finite count there. One can now isolate the finitely many zeros in
disjoint smaller intervals, all ends off the line, on which the zeros count precisely
intersections with the segment. The same scalar theorem gives local nonincrease and strict loss
across a multiple zero. Summing and joining the comparisons across the finitely many intervening
restarts proves the lemma. The tube sizes can depend on the event and on the segment.
\end{proof}

\begin{proposizione}\label{v3:prop:line}
For any finite $M$, no tangent flow at an interior finite terminal point
of a flow as above is an $N$--fold line with $N\geqslant2$.
\end{proposizione}

\begin{proof}
Suppose the orbit is that of an $N$--fold line, $N\geqslant2$. We choose approximating angles modulo
$\pi$ by \cite[Lemma~2.12]{BMN1}, transferred by Lemma~\ref{v15:mono}. Their oscillation modulo
$\pi$ on every bounded late time interval tends to zero. Otherwise we choose two sequences of times a
bounded distance apart, take subsequential limits of the directions, and apply
\cite[Lemma~2.9]{BMN1}, likewise transferred. The two limit measures must be equal, and a nonzero
line measure determines its unoriented direction. We lift the integer--time angles by shortest
increments, interpolate linearly and convolve with a smooth compactly supported unit--mass kernel.
This gives a smooth real angle $\theta(\mathfrak t)$ with $\theta'(\mathfrak t)\to0$ and angular
approximation error tending to zero. It need not have a limiting value.

For any sequence $\sigma_j\to+\infty$, we freeze with $r_j=e^{-\sigma_j}$ and rotation through
$-\theta(\sigma_j)$. At $u=-1$ these coordinates are the rotating similarity coordinates dilated
by the factor $\sqrt2$. On $I=[-2,-1/2]$ the limiting measure is the horizontal $N$--fold line:
each tangent subsequence has this slice at $-1$ and is static. Lemma~\ref{v3:lem:clear} removes
all vertices on fixed balls throughout the flanking and intervening times below. We work on $B_{30}$,
where the support is in a strip of half--width $o(1)$.

By formula~\eqref{v3:eq:frozenenergy} we choose regular flanking times in $[-3/2,-11/8]$ and
$[-3/4,-2/3]$ with spatial energy $o(1)$ on $B_{30}$. At either slice, each component in
$(-16,16)\times(-1,1)$ reaching $|x|\leqslant12$ is an arc ending on vertical sides. There are no
vertices, end--points or cycles there and the horizontal sides are empty. Such an arc has length at
least four. Its total turning is $o(1)$ by Cauchy--Schwarz, the spatial energy and the length
bound. From each point it extends for unit arclength in at least one direction. Integrating the
tangent on that unit arc, whose vertical displacement is $o(1)$, shows that the initial tangent
has vertical component $o(1)$, uniformly. Hence the arc crosses opposite sides and is a graph. The
mass in $[-12,12]\times[-1,1]$ tends to $24N$, since the boundary has zero limiting mass, and each
graph contributes $24(1+o(1))$. There are exactly $N$ graphs. Several of these may be portions of
one global curve.

For every $|x|\leqslant8$ the fixed vertical segment of heights $[-1,1]$ has $N$ transverse
intersections at each flank. Its ends are outside the strip throughout and its neighborhood is
vertex--free. Lemma~\ref{v3:lem:zeros} gives $N$ intersections and transversality at every
intermediate time. They give ordered graphs. To bound slopes on $|x|\leqslant7$, we fix $\beta>0$. At
a hypothetical intermediate point making angle at least $\beta$ with the horizontal, use the fixed
segment of half--length one in its tangent direction. Its ends stay on opposite sides of the thin
strip. At each flank it meets every graph once transversely, since the flank slopes tend uniformly
to zero. Its intermediate tangency contradicts Lemma~\ref{v3:lem:zeros}. The flanks lie strictly
on either side of $[-5/4,-1]$, so the slopes tend uniformly to zero there.

At $u=-1$, varying the central time gives $N$ strictly ordered sheets in the frame
$\theta(\mathfrak t)$ for all sufficiently late $\mathfrak t$. Indeed, failure would give a
violating sequence of central times in the preceding construction. Transversality, ordering and
the two--sided smooth graphs of Lemma~\ref{v20:across} at every remote restart identify each sheet
smoothly in space and time. The frozen graphs solve graphical curve shortening on
$[-7,7]\times[-5/4,-1]$ with slope bounded by one. The interior graphical curvature estimate of
Ecker and Huisken, in the form used in the proof of \cite[Lemma~5.3]{BMN1}, applies on fixed
backward cylinders there. It bounds the second spatial derivatives uniformly on $[-6,6]$ at time
$-1$. This invocation is on each established smooth graphical cylinder.

We take consecutive rotating sheets $u>v$ on $[-4,4]$; at the frozen time $-1$ they are obtained from
frozen graphs over $[-4\sqrt2,4\sqrt2]\subseteq[-6,6]$ by the dilation by the factor $1/\sqrt2$.
Their heights and slopes tend uniformly to zero. Then, \cite[Lemma~5.4]{BMN1} gives the local smooth
sheet equation and the coefficient
\[
 b=-\frac{v_{yy}(u_y+v_y)}{(1+u_y^2)(1+v_y^2)}
\]
in its difference equation. The second derivative bound gives $b\to0$. Thus for all $\mathfrak
t\geqslant\mathfrak t_1$ sufficiently late,
\[
 |b|+|\theta' u|\leqslant\tfrac14\,,\qquad |\theta'v_y|\leqslant\tfrac1{100}\,.
\]
The result in~\cite[Theorem~5.5]{BMN1} is a PDE comparison for two ordered smooth sheets on an entire strip of
half--width $Y\geqslant4$. We have verified its equation across every time on this strip, its
coefficient bounds and its strict ordering, with $Y=4$. At the origin it gives
\[
 (u-v)(0,\mathfrak t)\geqslant
 \min_{[-4,4]}(u-v)(\cdot,\mathfrak t_1)\,e^{(\mathfrak t-\mathfrak t_1)/2}\,.
\]
The minimum is positive by compactness, whereas the heights tend to zero. This proves the proposition.
\end{proof}

\subsection{A Gaussian count of approaching $3$--points}

We write $\widehat\Theta(q,T^*)=\lim_{t\uparrow T^*}\Phi_{q,T^*}(t)$ for the Gaussian density,
with the normalization of Lemma~\ref{v15:mono}.

\begin{lem}\label{v3:lem:count}
Let $x_*\in \Omega$ and $T^*<+\infty$. Suppose that there are regular times $t_j\uparrow T^*$ and
radii $d_j\downarrow0$ such that $B_{d_j}(x_*)$ contains at least $k\geqslant1$ $3$--points of
$\SS_{t_j}$. Then $\widehat\Theta(x_*,T^*)\geqslant\frac{k+2}2$.
\end{lem}

\begin{proof}
Let $d_0>0$ be any radius smaller than the distance from $x_*$ to every fixed end--point, and take $j$
so large that $d_j<d_0$. The proof uses only the ball without end--points, the length--ratio bound and the
integrated monotonicity formula; in particular it applies unchanged to the reflected tree of
Lemma~\ref{v17:refl} at $x_*=P$. By Sard's theorem, for almost every $r\in(d_j,d_0)$ the circle
$\partial B_r(x_*)$ contains no $3$--point and meets $\SS_{t_j}$ transversally, in finitely many
points. For such $r$ the set $\SS_{t_j}\cap\overline B_r(x_*)$ is a finite acyclic graph whose
interior vertices are trivalent, hence a finite forest. Its vertices of order three are the
$3$--points in $B_r(x_*)$, and there are $n_3\geqslant k$ of them. Its vertices of order one are
its $n_1$ points on the circle, because the end--points of the tree lie on $\partial \Omega$, outside
the closed ball. It has no other vertices. If it has $c\geqslant1$ components, counting curves in
two ways gives $\frac12(n_1+3n_3)=n_1+n_3-c$, that is, $n_1=n_3+2c$. This holds also when a curve
crosses the circle several times, since an arc without $3$--points is a component with two vertices
of order one. Hence
\begin{equation}
 \#\bigl(\SS_{t_j}\cap\partial B_r(x_*)\bigr)\geqslant k+2\qquad\text{for almost every }r\in(d_j,d_0)\,.
 \label{v3:eq:crossings}
\end{equation}
We fix $R\geqslant1$ and $\sigma\in(0,\sqrt{T^*})$, and put $t_{0,j}=t_j+R^2d_j^2$. The function
$x\mapsto|x-x_*|$ is $1$--Lipschitz, so the coarea formula on $\SS_{t_j}$ and
inequality~\eqref{v3:eq:crossings} give
\[
 \Phi_{x_*,t_{0,j}}(t_j)\geqslant\int_{d_j}^{d_0}\frac{(k+2)\,e^{-r^2/(4R^2d_j^2)}}{(4\pi R^2d_j^2)^{1/2}}\,\dd r
 =\frac{k+2}2\Bigl(\operatorname{erfc}\Bigl(\frac1{2R}\Bigr)-\operatorname{erfc}\Bigl(\frac{d_0}{2Rd_j}\Bigr)\Bigr)\,.
\]
This uses one regular slice and no information on the curvature. For large $j$ we have
$T^*-\sigma^2<t_j<\min\{t_{0,j},T^*\}$. Lemma~\ref{v15:mono} allows a pole time larger than $T^*$,
and with the end--point error of \cite[Lemma~2.3]{BMN1}, which is one term for each end--point whatever the
number of restarts, it gives
\[
 \Phi_{x_*,t_{0,j}}(t_j)\leqslant\Phi_{x_*,t_{0,j}}(T^*-\sigma^2)+\frac{M+2}2\operatorname{erfc}\Bigl(\frac{d_0}{2\sqrt{\sigma^2+R^2d_j^2}}\Bigr)\,.
\]
Let $j\to+\infty$. The slice $\SS_{T^*-\sigma^2}$ is fixed and $t_{0,j}\to T^*$, so the Gaussian
integrals on the right converge, and
\[
 \frac{k+2}2\operatorname{erfc}\Bigl(\frac1{2R}\Bigr)\leqslant\Phi_{x_*,T^*}(T^*-\sigma^2)+\frac{M+2}2\operatorname{erfc}\Bigl(\frac{d_0}{2\sigma}\Bigr)\,.
\]
Now let $R\to+\infty$ and then $\sigma\downarrow0$.
\end{proof}

If at least one $3$--point approaches the point, the lemma bounds the number that can approach
simultaneously by $2\Theta-2$, at any rate: there is no assumption relating $d_j$ to
$\sqrt{T^*-t_j}$. For a cluster cone of density $\Theta=\frac{n+2}2$, at most $n$ $3$--points can
approach its center at a common sequence of times. Excluding an additional $3$--point therefore
requires simultaneous presence of the $n$ cluster $3$--points. Their persistence at every
sufficiently late time is established in Proposition~\ref{v3:thm:interior}, using clearance as
well as this count. The combinatorial counts for the standard cross ($\Theta=2$, two $3$--points)
and the candidate cone $\mathcal C_3$ of~\cite[Example~3.6]{BMN1}
($\Theta=\frac52$, three $3$--points) saturate this
inequality; the latter is not asserted to occur as a tangent flow. For an $N$--fold line it allows
$2N-2$ $3$--points, so the count alone does not exclude a multiple line.

\subsection{Hexagonal anisotropic length and calibrated cuts}\label{v3:hexlength}

We record the hexagonal anisotropic length argument in a form that also
applies to a truncated subtree with moving ends. We choose a six--direction frame
$v_j=(\cos(\theta_0+j\pi/3),\sin(\theta_0+j\pi/3))$, $j=0,\ldots,5$, and fix $0<h<\pi/6$. Let
$\eps=\pi/6-h$ and choose an even smooth probability density $\eta$ supported on
$[-\eps,\eps]$, positive on its interior. With $\mathrm R_\alpha$ denoting planar rotation, we set
\[
 F(x)=\int_{-\eps}^{\eps}\max_{0\leqslant j<6}\langle x\,\vert\,\mathrm R_\alpha v_j\rangle\,\eta(\alpha)\,\dd\alpha\,.
\]
This is an even convex positively homogeneous norm, smooth away from the origin and invariant
under rotation by $\pi/3$. On the closed sector of directions within angle $h$ of $v_j$, its
supporting gradient is the constant vector $a_j=c_hv_j$, where
$c_h=\int\cos\alpha\,\eta(\alpha)\,\dd\alpha$. Indeed the same index maximizes the integrand
throughout the interior of this sector, for almost every $\alpha$. If
$f(\theta)=F((\cos\theta,\sin\theta))$, the stiffness $w=f+f''$ vanishes precisely on the union of
these six sectors and is strictly positive in the open intervening gaps. This follows by angular
convolution: for the original maximum of six linear forms, $f_0+f_0''$ is a positive sum of atoms
at the six intervening bisectors (the jumps in $f_0'$); convolution with $\eta$ gives the asserted
zero and positivity sets. Convexity yields $F(x)\geqslant\langle a_j\,\vert\,x\rangle$ for all $x$.

Let $G_t$ be a portion of the tree on a compact preterminal time interval,
with ends given by distinct cut paths $z_i(t)$ or by fixed end--points. Each
moving cut follows a vertex--free arc, is transverse to the chosen cut
section, is smooth on each regular stretch, and is continuous and transverse
through both traces at a restart. The same side of each cut is retained
throughout. Each event is separated from the cuts and is either in the
interior of the retained portion or outside it. Near a cut, the labeled
trace and Lemma~\ref{v20:across} identify the same single smooth arc and the
retained branch across a restart. The surviving labels and their
incidences away from the events then identify the truncated labeled tree
through every remote restart. In particular a cut may not be reassigned to
another transverse point on the same curve. We orient the end tangents
$\tau_i$ outward. For the length
$L_F(G_t)=\int_{G_t}F(\tau)\,\dd s$, the first variation on a regular stretch is
\begin{equation}\label{v3:anisovar}
 \frac{\dd}{\dd t}L_F(G_t)=-\int_{G_t}w(\theta)k^2\,\dd s+\sum_i\langle DF(\tau_i)\,\vert\,\dot z_i\rangle\,.
\end{equation}
To see this, we differentiate $\int F(\partial_x\gamma)\,\dd x$ on each parametrized curve, integrate
by parts and use $\partial_s DF(\tau)=w(\theta)\underline{k}$. At a $3$--point the three vectors
$DF(\tau)$ directed outward sum to zero, since they are rotations through $2\pi/3$ of one vector.
Thus the velocity of the $3$--point gives no contribution. Tangential velocities along the interiors
also give no contribution, by orthogonality to $\underline{k}$.

For cuts whose outward tangents remain in prescribed sectors with gradients $a_i$, we put
$Q=L_F(G_t)-\sum_i\langle a_i\,\vert\,z_i\rangle$. Equation~\eqref{v3:anisovar} gives $Q'=-\int w
k^2\,\dd s$. The same identity holds if some ends are fixed, irrespective of their later
tangents. The quantity $Q$ is continuous at the restart times. Away from the
vertices, the retained labeled arcs converge in $C^1$, including the
pieces ending at each persistent cut. We excise balls of radius $\delta$
about the finitely many trace vertices. By the length--ratio bound their
total anisotropic length is $O(\|F\|_{S^1}C_L\delta)$ on each side. The cut
correction is continuous by continuity of the cut paths. Letting
$\delta\downarrow0$ proves the assertion and gives monotonicity on the full
time interval.

If all curves of a connected regular tree portion lie in the sectors of this frame, then $Q=0$ at
that time, provided the $a_i$ correspond to its outgoing end directions. Indeed on every oriented
curve $F(\tau)=\langle a_e\,\vert\,\tau\rangle$ with one constant covector $a_e$; opposite orientations
give opposite covectors. The outgoing assigned covectors at every $3$--point sum to zero by the Herring
condition and $h<\pi/6$. Summing the end--point differences proves the assertion, without identifying the
topology. Such a frame exists whenever the total absolute curvature of the tree portion is less
than $\pi/3$: the tangent angle modulo $\pi/3$ is continuous on the abstract tree, admits a real
lift, and its oscillation is bounded by the total absolute curvature, by integration along the
unique path between its extrema. We center the frame at the midpoint of the range of this lift and
choose $h<\pi/6$ larger than half its oscillation.

\begin{lem}\label{v3:strictloss}
For a fixed norm $F$ and a portion with the persistent ends and sector
assignments above, suppose an interior event has the matched expander profile
of Definition~\ref{v2:flow-out}(ii). Then $Q$ strictly decreases across a
sufficiently short outgoing interval, for every orientation of the incoming
cross.
\end{lem}
\begin{proof}
By Lemma~\ref{v15:transition}, the two unbounded curves of the connected expander leaving either
$3$--point have asymptotic outgoing directions separated by $\pi/3$, whereas their tangents at the
$3$--point are separated by $2\pi/3$. The curvature of each such curve is nowhere zero. If $w k^2$
were zero on both curves, the continuous tangents on each would remain in a single closed sector.
Their asymptotic directions would then lie in two sectors whose centers differ by exactly $\pi/3$:
the centers are multiples of $\pi/3$ apart, and their angular separation differs from $\pi/3$ by
at most $2h<\pi/3$. But their $3$--point tangents would be separated by at most $\pi/3+2h<2\pi/3$, a
contradiction. Thus there is a compact subarc of the expander on which the integral of $w k^2$ is
strictly positive. By Definition~\ref{v2:flow-out}(ii), at elapsed time $\varepsilon$ the rescaled
outgoing network converges smoothly to the expander. In original coordinates this compact subarc
accounts for dissipation at least $c\varepsilon^{-1/2}$ for sufficiently small $\varepsilon>0$,
with $c>0$ allowed to depend on this restart. It lies inside the chosen tree portion. Integrating
formula~\eqref{v3:anisovar} with the cut correction proves the strict loss. No uniform lower bound
across different restarts is claimed.
\end{proof}

\begin{lem}\label{v4:strictloss}
Suppose a connected tree portion with the persistent ends above is
calibrated at a regular time in a frame of half--width $h<\pi/6$. Assume
the outward tangents at its moving cuts remain in their assigned sectors up to and just after the
first subsequent transition in its interior. All ends can also be fixed.
For any $h'\in(h,\pi/6)$, let $\widehat F$ be the norm of the same frame
with sectors of half--width $h'$ and use its corresponding covectors at the
ends. The deficit $\widehat Q$ vanishes initially and is nonincreasing
as long as the cuts persist with tangents in the assigned sectors.
It is strictly negative at all sufficiently close regular times after
the first transition. The strict loss uses the labeled outer--arm trace
and the standard switch.
\end{lem}
\begin{proof}
The initial curve assignments are balanced and define constant supporting covectors on the curves of
the initial labeled topology. On every realization of this topology, integrating the supporting
inequalities on its oriented curves gives $\widehat Q\geqslant0$. The first variation gives
$\widehat Q'\leqslant0$ on regular stretches, and continuity at the persistent
cuts extends monotonicity across remote restarts. Until the
first interior transition, the topology of the truncated tree is unchanged, so $\widehat Q=0$. The
same argument for the original norm $F$ of half--width $h$ gives zero deficit and hence every
surviving tangent lies in its assigned closed sector, also on the incoming trace. At a collapsing
curve the two virtual outgoing tangents are opposite, by the incoming curvature bound. The four
trace arms are obtained from these tangents by rotations through $\pm2\pi/3$. The trace tangents
of a newly paired narrow pair have angle $\pi/3$. Since they lie in their assigned
sectors of half--width $h$, the angle between the two centers is a multiple of
$\pi/3$ within $2h<\pi/3$ of $\pi/3$, so it equals $\pi/3$. On each of these two trace arms we choose a fixed regular
point within the retained portion and away from the cuts. Labeled $C^1$
convergence places the corresponding outgoing tangents inside the enlarged
sectors for all sufficiently small positive elapsed times, with both arc
segments from those points to the new junction in the retained portion. The outgoing tangents at the new
common $3$--point are separated by $2\pi/3$, whereas the angle between vectors in the two assigned
sectors is at most $\pi/3+2h'<2\pi/3$. Consequently at least one of the two arcs traverses a
nonempty angular interval inside a gap of the enlarged norm. On a closed subinterval
$[\alpha,\beta]$ of this gap, and a subarc of length $\ell$ traversing it, Cauchy--Schwarz gives
\[
 \int \widehat w k^2\,\dd s\geqslant
 \frac{\min_{[\alpha,\beta]}\widehat w}{\ell}(\beta-\alpha)^2>0\,.
\]
This holds for all sufficiently small positive elapsed times, with the subarc allowed to depend on
time. Integration of the first variation gives strict loss. If several transitions occur
simultaneously, we apply the argument at any one of them; the other contributions are nonpositive.
This proves the claim without any uniform estimate of the size of the loss.
\end{proof}

\begin{lem}\label{v4:cutpersistence}
We consider a sequence of frozen flow windows $[a_j,b_j]$ with regular end--points, with $a_j$
strictly later than the initial time of the flow in the chosen coordinates, and a fixed rectangle
$I\times[-\delta,\delta]$, in orthonormal coordinates. Suppose that a neighborhood of this
rectangle is free of $3$--points, irregular points and end--points on the windows; that the portions of
the networks in the rectangle lie in $|z|\leqslant\eta_j$ with $\eta_j\to0$; and that at each
flank the network in the rectangle consists of $m\geqslant1$ disjoint graphs on $I$, with heights
and slopes tending uniformly to zero. Then for every closed interval
$I'\Subset\operatorname{int}I$ and $0<h<\pi/6$, for all sufficiently large $j$ the network on
$I'\times[-\delta,\delta]$ consists throughout the window of $m$ ordered transverse graphs whose
slopes have modulus less than $\tan h$. For a fixed vertical segment at a longitudinal coordinate in $I'$,
its intersections with the graphs are tracked by height rank. These
distinct cut paths are continuous through remote restarts and smooth on
regular stretches. In
particular, if the cut is on a side of a truncated tree with outward normal along the longitudinal
coordinate, its outward tangents stay in the sector of half--width $h$ about that normal.
\end{lem}
\begin{proof}
For each $x\in I$ the vertical segment has $m$ transverse intersections at both flanks, and its
end--points stay off the network. The zero--number lemma (Lemma~\ref{v3:lem:zeros}) makes its
count constant throughout the window and excludes intermediate tangencies. Thus the intersections,
ordered by height, give $m$ disjoint graphs. We fix $0<\delta'<\delta$ so small that $2\delta'/\tan
h<\operatorname{dist}(I',\partial I)$. If, at a point $(x_0,z_0)$ above $I'$ and at an
intermediate time, the slope $p$ satisfies $|p|\geqslant\tan h$, the segment of its tangent line parametrized by
\[
 x=x_0+(z-z_0)/p\,,\qquad |z|\leqslant\delta'\,,
\]
lies strictly inside the longitudinal interval $I$ for large $j$. Its two end--points stay off the
network since $\eta_j<\delta'$. At each flank, for each graph $z=w(x)$, the function
$z-w(x_0+(z-z_0)/p)$ changes sign between the end--points and has derivative $1-w'/p>0$. Hence
this fixed segment intersects each flank graph exactly once and transversally.
Lemma~\ref{v3:lem:zeros} forbids an intermediate tangency, a contradiction. The flank slopes
satisfy the same bound for large $j$. Smooth local graphical evolution
and Lemma~\ref{v20:across} give continuous local continuations of the cut
points, which remain distinct by embeddedness and the single--graph property.
The local continuations preserve height order and therefore agree with the
paths defined by rank. The argument applies even when the distances between
neighboring graphs tend to zero along the sequence of windows.
\end{proof}

\begin{proposizione}\label{v3:prop:cuts}
Let $x_*\in \Omega$ and $T^*<+\infty$, and suppose that every tangent flow at $(x_*,T^*)$ is a
rotation of the cone $C$ of a cluster of $n\geqslant1$ $3$--points. Then for every $\Lambda<+\infty$
only finitely many events $(x,t)$ satisfy $|x-x_*|\leqslant\Lambda\sqrt{T^*-t}$.
\end{proposizione}

\begin{proof}
Suppose that events $(x_j,t_j)$ with $t_j\uparrow T^*$ satisfy $|x_j-x_*|\leqslant\Lambda r_j$,
where $r_j=\sqrt{T^*-t_j}$. We freeze as at the beginning of Subsection~\ref{v3:sec:clear},
$\Gamma^j_u=r_j^{-1}(\SS_{T^*+r_j^2u}-x_*)$, and pass to a tangent subsequence. Its limit is
static and equal to a fixed rotation of $C$, which we still call $C$. On compact subsets of
$(-\infty,0)$ the length measures converge to $\mu_C$ uniformly in time, the supports converge,
and the curvature energy on compact sets tends to zero, by formula~\eqref{v3:eq:frozenenergy}.
Each $\Gamma^j$ has an event at time $-1$ in $\overline B_\Lambda$. Let $\mathcal V$ be the set of
the distinct unit directions of $C$ and $m_v\geqslant1$ the multiplicity of $v\in\mathcal V$, so
that $\sum_vm_v=n+2$. All these directions lie in one six--direction frame, which $C$ determines.

\emph{Good slices.} We choose regular $a_j\in[-3,-2]$ and $b_j\in[-\frac34,-\frac12]$ with shrinker
defect tending to zero along both sequences (by integrability of the similarity--time defect and
the fixed positive lengths of the corresponding similarity--time intervals), and pass to
subsequences of fixed labeled type separately at the two flanks. At either flank the transferred
\cite[Theorem~3.2]{BMN1}, \cite[Lemma~2.15]{BMN1} and \cite[Proposition~2.14(c)--(h)]{BMN1} give
the following, with all errors tending to zero as $j\to+\infty$. Exactly $n$ $3$--points are in
$B_{1/2}$ and the others are outside $B_{40}$. The unit tangent of each curve joining two of the
$n$ $3$--points is uniformly close on the whole curve to a direction of the frame. The $n+2$ curves
that leave the cluster are $C^1$ close on their initial arcs of length $30$ to the rays of $C$,
with $m_v$ of them along $v$. No other part of $\Gamma^j$ meets $B_{25}$.

\emph{Clearance and cuts.} Every point of $C$ other than the vertex has a neighborhood in which
the support is straight. By Lemma~\ref{v3:lem:clear}, for large $j$ no $3$--point and no collapse
point lies in $\{1\leqslant|x|\leqslant\max(30,2\Lambda)\}$ at any time of $[-3,-\frac12]$.
The trajectories of the $3$--points are continuous through restarts. Hence, at every regular time of
$[a_j,b_j]$, exactly $n$ $3$--points lie in $B_1$, every collapse point of two of them lies in
$B_1$, and the event at time $-1$ lies in $B_1$. Let $P=\bigcap_{v\in\mathcal
V}\{x\,\,\vert\,\,\langle x\,\vert\,v\rangle\leqslant10\}\subseteq\overline B_{20}$. The gaps between consecutive
directions of $C$ are at most $2\pi/3$ by \cite[Lemma~2.22(a),(d)]{BMN1}, so $C$ meets
$\partial P$ only at the points $10v$. We fix $0<h<\frac\pi6$. For each $v$, we choose a fixed thin
rectangle with longitudinal coordinate $\langle x\,\vert\,v\rangle$ in a neighborhood of $10$ and transverse
coordinate in $[-\delta,\delta]$, with $\delta>0$ small enough to avoid the other rays and the
polygon vertices. Uniform support inclusion makes the horizontal sides empty throughout the slab.
The neighborhood is free of vertices by Lemma~\ref{v3:lem:clear}, and the flank graphs satisfy the
hypotheses of Lemma~\ref{v4:cutpersistence}. Applying it in each rectangle, with the longitudinal
interval shrunk around $10$, gives exactly $m_v$ transverse cuts in the side, and the outward
tangents stay in their assigned sectors of half--width $h$. No other intersection of the boundary
of $P$ is possible by support inclusion. They are the cuts $z_i(u)$, $1\leqslant i\leqslant n+2$.
Each cut is transverse to its side at all times, is smooth in $u$ on regular stretches, and is
continuous through restarts with its label determined by height rank as in
Lemma~\ref{v4:cutpersistence}. The outward tangents stay within angle $h$ of
the direction $v(i)$ of their side. The retained side is always the inside
of $P$, and the clearance annulus separates every event from the cuts.
These are the persistent cut hypotheses of Lemma~\ref{v4:strictloss}. At a
regular time $\Gamma^j_u\cap P$ is a forest with $n$ vertices of order three and $n+2$ of order
one. The count in the proof of Lemma~\ref{v3:lem:count} shows that it is connected.

\emph{Calibration and strict loss.} Choose $h<h'<\pi/6$. For the norm
$\widehat F$ of the same frame with sectors of half--width $h'$, and its
corresponding covectors $\widehat a_v$, put
\[
 \widehat Q(u)=\int_{\Gamma^j_u\cap P}\widehat F(\tau)\,\dd s
  -\sum_{i=1}^{n+2}\langle\widehat a_{v(i)}\,\vert\,z_i(u)\rangle.
\]
At each of the two regular slices bracketing the chosen event, every curve
of the clipped tree lies in an assigned sector of half--width $h$.
The supporting covectors of $\widehat F$ balance at each $3$--point by
the Herring condition and agree with the assigned covectors of the cuts. The cancellation
following \eqref{v3:anisovar} gives $\widehat Q(a_j)=\widehat Q(b_j)=0$.
There is an event in $B_1$ at time $-1$. Lemma~\ref{v4:strictloss}, applied
at the first event inside $P$ after $a_j$, gives $\widehat Q<0$ shortly
thereafter. Monotonicity then implies $\widehat Q(b_j)<0$, a contradiction.
The matched expander profile also yields strict loss by
Lemma~\ref{v3:strictloss}.
\end{proof}

\section{Finiteness of standard transitions}\label{v5:finiteness}

Throughout this section, $\SS_t$, $0\leqslant t<T^*$, satisfies the trace
and switch hypotheses at the start of Section~\ref{v2:marked}. In particular
this includes extended flows of Definition~\ref{v15:ext} in a smooth,
bounded, strictly convex domain $\Omega$.
The $3$--point count and calibrated cuts give a proof of interior
nonaccumulation. Reflection then controls possible accumulation at the fixed
end--points. A final global calibration argument treats the infinite time horizon.
All statements in this section hold for every fixed finite $M$.

\subsection{Interior nonaccumulation}

\begin{proposizione}\label{v3:thm:interior}
For every finite $M$, a flow satisfying the hypotheses at the start of
Section~\ref{v2:marked} has no interior accumulation center.
\end{proposizione}

\begin{proof}
Suppose events $(x_j,t_j)$ tend to $(x_*,T^*)$ with $x_*\in\Omega$ and
$t_j\uparrow T^*<+\infty$. Immediately before each event choose a regular time
$s_j<t_j$ so close to $t_j$ that both incoming $3$--points are within $1/j$ of
$x_j$ and $t_j-s_j<1/j$. Passing to a subsequence, $s_j\uparrow T^*$ and both
$3$--points lie in balls about $x_*$ with radii decreasing to zero. Lemma~\ref{v3:lem:count}
with $k=2$ gives $\widehat\Theta(x_*,T^*)\geqslant2$.

By Lemma~\ref{v15:mono} and \cite[Theorem~3.2 and Corollary~3.8]{BMN1}, the tangent
flows lie in one rotation orbit. The density rules out the zero flow and
a simple line. Proposition~\ref{v3:prop:line} rules out every multiple line.
Thus the orbit is that of a cluster with
$n=2\widehat\Theta(x_*,T^*)-2\geqslant2$ $3$--points.
Proposition~\ref{v3:prop:cuts} applies to this cluster, including the case
$n=2$.

By Lemma~\ref{v3:lem:count} with $k=n+1$, there exist $\rho>0$ and a late time
$\overline t<T^*$ such that at every regular $t>\overline t$ at most $n$ $3$--points
lie in $B_\rho(x_*)$. Indeed a sequence violating this assertion on shrinking
balls would give $\widehat\Theta\geqslant(n+3)/2$.

We put $r(t)=\sqrt{T^*-t}$. At all sufficiently late times the annulus
\[
 \tfrac12 r(t)\leqslant |x-x_*|\leqslant r(t)
\]
contains neither a $3$--point nor an irregular point. Otherwise we freeze at a
violating sequence with scales $r(t)$ and apply Lemma~\ref{v3:lem:clear} at $u=-1$
on the closed unit annulus with inner radius $1/2$. Every point of the
limiting support there is locally straight, including on repeated rays.
At arbitrarily late regular good times the $n$ cluster $3$--points are inside
$B_{r(t)/2}(x_*)$ and all other $3$--points are outside $B_{r(t)}(x_*)$.

No trajectory can cross the moving sphere of radius $r(t)$. Each standard
transition replaces two $3$--points by two at the same point, also for several
simultaneous events. On any compact preterminal time interval there are
only finitely many transitions. The count inside this sphere is consequently
constant at late regular times, hence equals $n$. Once $r(t)<\rho/2$, these are
all the $3$--points in $B_\rho(x_*)$.

If a late event occurs at $x\in B_{\rho/2}(x_*)$, both its incoming
$3$--points lie in $B_\rho(x_*)$ just before that event. Passing to the event time
gives $|x-x_*|\leqslant r(t)$. Proposition~\ref{v3:prop:cuts} with $\Lambda=1$
permits only finitely many such events, a contradiction.
\end{proof}

\subsection{No accumulation of interior events at the end--points}

\begin{lem}\label{v3:lem:leaf}
Let $T^*<+\infty$ and let $P$ be an end--point. There are $\varrho_P>0$ and $\overline t<T^*$ such that
$B_{\varrho_P}(P)$ contains at most one $3$--point of $\SS_t$ at every regular time $t\in(\overline
t,T^*)$, and contains no center of an event at any time of $(\overline t,T^*)$.
\end{lem}

\begin{proof}
We choose a positive regular time $t_0$ before the first transition (or any positive regular time if
there is no transition). Let $\mathcal G_t=\SS_t\cup R_P\SS_t$, with $R_P(x)=2P-x$. By
Lemma~\ref{v17:refl} this is a doubled tree flow with $2M$ $3$--points and $2M+2$ fixed end--points, for
$t\geqslant t_0$, and $P$ is an interior point of its joined curve. Let $d_P>0$ be smaller than the
distance from $P$ to any of its fixed end--points. Lemma~\ref{v17:hull} gives a pointed closed cone
$S_P$ of opening less than $\pi$, containing $\SS_t-P$, and the reflected half lies in $-S_P$. The
doubled monotonicity and classification apply at $(P,T^*)$ by Lemma~\ref{v17:refl} and
Remark~\ref{v15:slices}; all the end--points escape on backward rescalings.

\emph{The density at $P$ is one or two.} Let $\mu$ be the limit of the rescalings of $\mathcal
G_t$ about $(P,T^*)$ along a good sequence. The rescalings of $\SS_t$ lie in $S_P$ and those of
$R_P\SS_t$ in $-S_P$. The limit is nonzero. For each fixed $R>0$, both
rescaled halves have a path from the joining point to an end--point outside
$\overline B_R$. Their first exits from the ball give two arcs disjoint
away from the joining point, each of length at least $R$. Weak
convergence on the closed ball gives $\mu(\overline B_R)\geqslant 2R$.
If $\mu$ is an $N$--fold line, no $3$--point stays bounded by
\cite[Theorem~3.2(1)]{BMN1}. Then \cite[Proposition~2.14(g),(h)]{BMN1} gives
$N$ disjoint arcs approximating a line segment across the joining point.
Each arc has points in both sectors away from the origin and hence
passes through the joining point, the only common point of the halves.
Consequently $N=1$. Otherwise $\mu$ is the cone of one cluster, symmetric
under $x\mapsto-x$. A
$3$--point stays bounded in the rescaling exactly when its mirror image does. The cluster spans a
connected subtree (\cite[Lemma~2.25(b)]{BMN1}), which contains a $3$--point together with its mirror
image and therefore the curve through $P$. The $3$--points in its original half determine a connected
directed subtree $K_P$ with $m\geqslant1$ $3$--points. Summing the balance law over the $3$--points of
$K_P$ (\cite[Lemma~2.22(b)]{BMN1}), the $m+2$ outgoing unit vectors of $K_P$ sum to zero. One of
them, $u$, belongs to the curve through $P$. The other $m+1$ are directions $w_i$ of rays of $\mu$,
and they lie in $S_P$. All $w_i$ belong to one six--direction frame. In a sector of opening
smaller than $\pi$ the directions of the frame fill an arc of at most $2\pi/3$, so the unit
bisector $b$ of that arc satisfies $\langle b\,\vert\,w_i\rangle\geqslant\frac12$ for every $i$, and
\[
 \frac{m+1}2\leqslant \Big\langle b\,\Big\vert\,\sum_iw_i\Big\rangle=-\,\langle b\,\vert\,u\rangle\leqslant1 \,.
\]
Thus $m=1$, the cluster of $\mathcal G_t$ has two $3$--points, and $\mu$ is a standard cross. In
both cases $\widehat\Theta^{\mathcal G}(P,T^*)\leqslant2$.

If two original $3$--points approached $P$ on the same
sequence of regular slices, they and their two reflected partners would give
four distinct approaching $3$--points. We apply the proof of Lemma~\ref{v3:lem:count} to the
double with $d_0=d_P$ and $0<\sigma^2<T^*-t_0$, since its other end--points
stay away from $P$ and integrated monotonicity holds. It would give density
at least $(4+2)/2=3$. Thus a fixed neighborhood of $P$ contains at most one
original $3$--point at late regular times. An event there would put both
incoming $3$--points in that neighborhood immediately beforehand.
\end{proof}

The lemma excludes the simultaneous approach of two $3$--points and the accumulation of interior
events at an end--point. It does not give a positive lower bound for the distance from the nearest
$3$--point to that end--point: a single $3$--point may still reach it. This distinction is the reason
boundary--curve collapse remains a separate continuation problem.

\subsection{Finiteness on finite and infinite horizons}

\begin{maintheorem}[Finite number of standard transitions]\label{v3:thmI}
For every finite $M$, an extended flow of Definition~\ref{v15:ext} in
a smooth bounded strictly convex domain has only finitely many singular
times on $[0,T^*)$, whether $T^*$ is finite or infinite.
No uniform positive lower bound on boundary--curve lengths is assumed.
There are finitely many spacetime events, since each singular time has
at most $\lfloor M/2\rfloor$ collapse points. The assertion concerns
standard interior transitions and leaves open the question of
continuation through a boundary collision.
\end{maintheorem}

\begin{proof}
First suppose $T^*<+\infty$ and that there are infinitely many singular times. They are locally
finite in $[0,T^*)$, so they tend to $T^*$. We choose one event at each. We put
$K=\operatorname{conv}\SS_0$. The events lie in the compact set $K$, so a subsequence converges to
$(x_*,T^*)$ with $x_*\in K$. By Lemma~\ref{v17:hull}(a), $K$ meets $\partial \Omega$ only at the
end--points. So $x_*$ is an interior accumulation center, contrary to
Proposition~\ref{v3:thm:interior}, or an end--point, contrary to Lemma~\ref{v3:lem:leaf}.

Now let $T^*=+\infty$. The transition times are locally finite. The length is
continuous at the restarts, and the first variation of the length~\cite[Proposition~4.1]{mannovplusch} gives $L(b)+\int_0^b\!\int_{\SS_t}
k^2\,\dd s\,\dd t=L(0)$ for every finite $b$. Thus the total curvature energy is at most $L(0)$.
At regular times, $\int_{\SS_t}|k|\,\dd s\leqslant (L(0)\int_{\SS_t}k^2\,\dd s)^{1/2}$, so
there are arbitrarily late regular slices with total absolute curvature less than $\pi/3$. On such
a slice the tangent angle modulo $\frac\pi3$ is continuous across the $3$--points and has
oscillation smaller than $\frac\pi3$, so every curve lies in a sector of half--width $h<\frac\pi6$
of one six--direction frame, by the lifting argument in Subsection~\ref{v3:hexlength}. For the
whole tree the ends are fixed, and we choose any $h<h'<\pi/6$. Lemma~\ref{v4:strictloss}
gives $\widehat Q=0$ at the calibrated slice and $\widehat Q<0$ after
the next transition, with the enlarged norm $\widehat F$ and its enlarged
sector covectors. On every realization of the same labeled topology,
transport those constant curve covectors by the graph isomorphism fixing
the end--point labels. They still balance at every $3$--point. The supporting
inequalities for $\widehat F$, integrated along the oriented curves, give
$\widehat Q\geqslant0$ on that realization. Thus the labeled topology of
the calibrated slice cannot occur after the next transition. If infinitely
many transition times exist, choose successive calibrated slices with
a transition between each pair. The preceding argument makes their
labeled topologies distinct, contradicting finiteness of the tree
topologies with $M$ $3$--points and the prescribed labeled end--points.

\end{proof}

\begin{maincorollary}[Multiplicity one for extended flows]\label{v3:thmH}
Let $(\SS_t)_{0\leqslant t<T^*}$ be an extended flow as in
Theorem~\ref{v3:thmI}, with $T^*<+\infty$. For each $q\in\Omega$,
every nonzero backward tangent flow at $(q,T^*)$ is a static line,
a standard triod or a standard cross, in each case with multiplicity one.
\end{maincorollary}
\begin{proof}
By Theorem~\ref{v3:thmI} there are finitely many transitions. We start the flow at a regular time strictly after the last
transition, or at any positive regular time if there is none. Definition~\ref{v15:ext}
gives the single smooth flow hypothesis on the remaining interval. Every
backward tangent flow at the terminal time is unchanged by this restriction.
The asserted interior classification is given by~\cite[Theorem~A]{BMN1}.
\end{proof}

\section{Length excess and convergence of smooth flows}\label{v19:longtime}

The Maxwell comparison and the length--excess bound
$L-H\leqslant L^2K/(2\pi^2)$ were proved in \cite[Theorem~10.3]{BMNprior}.
Here Theorem~\ref{v32:excess} refines that estimate using the spectral gap of
the arclength metric tree and an angular bound. It applies to every regular
tree in the plane, including a single arc.

Theorem~\ref{v32:conv} proves convergence for a flow in a bounded Jordan domain.
It determines the decay rates from the spectral gap of the limiting metric tree
after contracting the zero--length curves. For a global extended flow with
finitely many transitions, the theorem applies on any smooth tail of its last
regular interval. In Subsection~\ref{v5:embedding-sec} we use strict convexity to
prove embeddedness and multiplicity one of the contracted limit.

\subsection{Reference directions and the excess of the length}\label{v32:refsub}

Let $\Gamma$ be a regular tree with $M\geqslant1$ $3$--points and with end--points
$P^1,\dots,P^{M+2}$. For every curve $e$ of $\Gamma$ we fix an orientation, we
denote by $e^-$ and $e^+$ its initial and its final vertex, and by $\tau^e$ its
unit tangent in the direction of the orientation. For a vertex $v$ of $e$ we put
$\sigma_{v,e}=1$ if $v=e^-$ and $\sigma_{v,e}=-1$ if $v=e^+$. Thus, at a $3$--point
$Q$, the vectors $\sigma_{Q,e}\tau^e(Q)$ are the unit tangents of the three curves
at $Q$ pointing into the curves, which satisfy Herring
condition~\eqref{eq:herring}.

\begin{definizione}\label{v32:ref}
A family of unit vectors $u_e$, one for each curve $e$ of $\Gamma$, is a
\emph{system of reference directions} for $\Gamma$ if for every $3$--point $Q$ there
is an angle $\phi_Q$ such that $\tau^e(Q)=\mathrm R_{\phi_Q}u_e$ for the three
curves $e$ at $Q$. For the end--point $P^r$, which is a vertex of exactly one curve $e$,
we put $n_r=-\sigma_{P^r,e}u_e$, so that $n_r$ is the vector $u_e$ or $-u_e$ which
corresponds to the orientation of $e$ toward the end--point. Identifying $\R^2$ with
$\mathbb C$, we define
\begin{equation}\label{v32:H}
H(\Gamma)=\Big|\sum_{r=1}^{M+2}\overline{n_r}\,P^r\Big|\,.
\end{equation}
\end{definizione}

By Lemma~\ref{v32:refprop}(a) and~(b) below, the number $H(\Gamma)$ is well
defined, and it depends only on the end--points, on the graph of $\Gamma$ and on the
cyclic order of the curves at the $3$--points.

\begin{lem}\label{v32:refprop}
The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item A system of reference directions exists, and it is unique up to a common
rotation of the vectors $u_e$. The number $H(\Gamma)$ depends neither on the
system nor on the orientations of the curves.
\item A family of unit vectors $u_e$ is a system of reference directions for
$\Gamma$ if and only if, at every $3$--point $Q$, the three vectors
$\sigma_{Q,e}u_e$ have zero sum and follow each other counterclockwise in the
same cyclic order as the three vectors $\sigma_{Q,e}\tau^e(Q)$. Consequently, along
a curvature flow $\SS_t$ of a regular tree with fixed end--points, a system of
reference directions for one of the networks is a system of reference directions
for all of them, and $H(\SS_t)$ does not depend on $t$.
\item Let $x_v\in\R^2$ be points, one for each vertex $v$ of $\Gamma$, with
$x_v=P^r$ if $v$ is the end--point $P^r$. Then, for every angle $\theta$,
\begin{equation}\label{v32:maxwell}
\sum_e\langle\mathrm R_\theta u_e\,\vert\,x_{e^+}-x_{e^-}\rangle
=\sum_{r=1}^{M+2}\langle\mathrm R_\theta n_r\,\vert\,P^r\rangle\leqslant H(\Gamma)\,,
\end{equation}
and the equality holds for a suitable angle $\theta=\theta_\Gamma$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} We number the $3$--points $Q_1,\dots,Q_M$ in such a way that
every $Q_i$ with $i\geqslant2$ is joined by an interior curve $e_i$ to a $3$--point
$Q_{j(i)}$ with $j(i)<i$; this is possible because the $3$--points and the interior
curves form a tree. The curves $e_2,\dots,e_M$ are then all the $M-1$ interior
curves. We put $\phi_{Q_1}=0$ and, by induction on $i$, we choose $\phi_{Q_i}$ such
that
\[
\mathrm R_{-\phi_{Q_i}}\tau^{e_i}(Q_i)=\mathrm R_{-\phi_{Q_{j(i)}}}\tau^{e_i}(Q_{j(i)})\,.
\]
Then the vectors $u_e=\mathrm R_{-\phi_Q}\tau^e(Q)$, where $Q$ is a $3$--point of
$e$, are well defined, and they form a system of reference directions.

Let $u_e$ and $u'_e$ be two systems, with angles $\phi_Q$ and $\phi'_Q$. Then
$u'_e=\mathrm R_{\phi_Q-\phi'_Q}u_e$ for the three curves at $Q$. For an interior
curve $e$ joining $Q$ and $Q'$ this gives
$\mathrm R_{\phi_Q-\phi'_Q}u_e=\mathrm R_{\phi_{Q'}-\phi'_{Q'}}u_e$, so that the two
rotations coincide. Since the tree formed by the $3$--points and by the interior
curves is connected, the rotation $\mathrm R_{\phi_Q-\phi'_Q}$ does not depend on
$Q$. A common rotation of the vectors $u_e$ multiplies the sum in
formula~\eqref{v32:H} by a complex number of modulus one. Finally, if we reverse
the orientation of a curve $e$ and we replace $u_e$ by $-u_e$, we obtain a system
of reference directions for the new orientations, with the same vectors $n_r$.

\emph{Proof of (b).} Three unit vectors with zero sum make angles
$2\pi/3$ with each other, so in their counterclockwise order each of them
is obtained from the previous one by the rotation $\mathrm R_{2\pi/3}$. Hence two
triples of unit vectors with zero sum, indexed by the three curves at $Q$ and
with the same counterclockwise cyclic order, are obtained from each other by a
rotation, and conversely a rotation preserves these two properties. The vectors
$\sigma_{Q,e}\tau^e(Q)$ have zero sum, by formula~\eqref{eq:herring}, and the first
assertion follows. Along a curvature flow the three unit tangents at a $3$--point
are continuous in time and pairwise distinct, so that their cyclic order does
not change. By the first assertion and by~(a), this gives the second one.

\emph{Proof of (c).} Collecting the terms which contain each point $x_v$, we get
\[
\sum_e\langle\mathrm R_\theta u_e\,\vert\,x_{e^+}-x_{e^-}\rangle
=-\sum_v\Big\langle\mathrm R_\theta\sum_{e\ni v}\sigma_{v,e}u_e\,\Big\vert\,x_v\Big\rangle\,,
\]
where the inner sum runs over the curves having $v$ as a vertex. By~(b) the inner
sum vanishes at the $3$--points, while at the end--point $P^r$ it is equal to $-n_r$.
This gives the equality in formula~\eqref{v32:maxwell}. In complex notation the
number $\langle\mathrm R_\theta n_r\,\vert\,P^r\rangle$ is the real part of
$e^{-i\theta}\,\overline{n_r}\,P^r$, so the sum over the end--points is the real part of
$e^{-i\theta}\sum_r\overline{n_r}\,P^r$, which is at most $H(\Gamma)$, with equality
for a suitable angle $\theta$.
\end{proof}

A \emph{placement} of the $3$--points of $\Gamma$ is a family $x=(x_Q)$ of points of
$\R^2$, one for each $3$--point $Q$; we always complete it by putting $x_v=P^r$ if
$v$ is the end--point $P^r$. We define
\[
F_\Gamma(x)=\sum_e|x_{e^+}-x_{e^-}|\,,\qquad m(\Gamma)=\min_xF_\Gamma(x)\,.
\]
The number $F_\Gamma(x)$ is the length of the tree with straight segments, possibly
of zero length and not necessarily embedded, which has the graph of $\Gamma$, the
same end--points and the $3$--points at the points $x_Q$. The function $F_\Gamma$ is
convex and continuous, and it tends to infinity as $|x|\to+\infty$, because every
$3$--point is joined to an end--point by a path of the tree; hence it has a minimizer.

For a finite metric tree $G$ of positive total length $L$, let $H^1(G)$ consist
of the continuous functions which are $H^1$ on each edge. We write
\begin{equation}\label{vnew:gap}
\lambda_1(G)=\inf_{\substack{f\in H^1(G),\ \int_G f\,\dd s=0\\
                                  \int_G f^2\,\dd s=1}}
                       \int_G |f'|^2\,\dd s\,.
\end{equation}
Integrals are sums of arclength integrals on the edges. This infimum is
attained. Along a path of length $d$, the oscillation of $f$ is at most
$\sqrt{d}\,\|f'\|_{L^2(G)}$. A normalized minimizing sequence vanishes somewhere
and is therefore uniformly bounded and equicontinuous. Uniform convergence
and weak convergence of the edge derivatives give a minimizer. Its energy
is positive, since a function of zero energy is constant. The weak eigenvalue
equation, tested against all of $H^1(G)$ since constants drop out, gives
$-f''=\lambda_1(G)f$ on each edge. Integration by parts with arbitrary vertex
values gives zero sum of the outgoing derivatives at every vertex, including
the Neumann condition at each end--point. We call $\lambda_1(G)$ the first positive
Kirchhoff--Neumann eigenvalue.

\begin{proposizione}[Spectral gap of a metric tree]\label{vnew:tree-gap}
One has $\lambda_1(G)\geqslant\pi^2/L^2$, with equality precisely when $G$ is
isometric to an interval. More explicitly, suppose a vertex has degree three,
and let $a,b,c>0$ be the lengths of its three branches. We put $q=\pi/L$,
$p(s)=(\cos(qs),\sin(qs))$, and let $D_0$ have rows $p(2a)-p(0)$ and
$p(2a+2b)-p(0)$. If $\mu$ is the smaller eigenvalue of $D_0^{\mathsf T}D_0$, then
$\mu>0$ and
\begin{equation}\label{vnew:tree-gap-quant}
\lambda_1(G)\geqslant\frac{\pi^2}{L^2}
\bigg(1+\frac{1}{6/\mu+1/3}\bigg)\,.
\end{equation}
\end{proposizione}

\begin{proof}
We take a closed unit--speed walk $c_G$ along the tree, traversing each edge once
in each direction. We construct it recursively by inserting the round trip of
each branch, as illustrated in Figure~\ref{mofig:tour}. The pullback
$h=f\circ c_G$ of an admissible test function on $G$ is a mean--zero function
on the circle of length $T=2L$, with twice the squared norm and twice the energy
of $f$. Wirtinger's inequality gives the
lower bound, which the first cosine realizes on the interval. If there is a
branching vertex, we start the walk there and return to it after each successive
branch. Three distinct visits give the same value of $h$. A first Fourier
mode cannot take the same value at three distinct points of the circle
unless it is zero, so equality cannot hold for an eigenfunction.

At a degree--three vertex we take the branches in order $a,b,c$. The points
$p(0),p(2a),p(2a+2b)$ are distinct and noncollinear, so $\mu>0$. We write
$h=\langle v\,\vert\,p\rangle+r$ with $r$ containing only Fourier modes $|n|\geqslant2$, and set
$J=\int_0^T(|h'|^2-q^2 h^2)\,\dd s$. Parseval and Cauchy--Schwarz give
\[
 \int_0^T r^2\,\dd s\leqslant\frac{J}{3q^2}\,,\qquad
 \|r\|_\infty^2\leqslant\frac{J}{Tq^2}\sum_{|n|\geqslant2}\frac1{n^2-1}
 =\frac{3J}{2Tq^2}\,.
\]
The sum follows by partial fractions, and the same estimate gives absolute
convergence for point evaluation. The equal values at the three visits give
$\mu|v|^2\leqslant |D_0v|^2\leqslant8\|r\|_\infty^2$. Thus
$\int_0^T h^2\,\dd s\leqslant(6/\mu+1/3)J/q^2$, giving
inequality~\eqref{vnew:tree-gap-quant} by the Rayleigh quotient.
\end{proof}

The bound $\pi^2/L^2$ and the equality case are classical for metric graphs
\cite[Section~6]{BKKM-Surgery}. We use the quantitative refinement
inequality~\eqref{vnew:tree-gap-quant} in Appendix~\ref{v2:finite}.

\begin{Teorema}[Length excess]\label{v32:excess}
Let $\Gamma$ be a regular tree with total length $L$ and curvature energy
$K=\int_\Gamma k^2\,\dd s$. Let $G$ be its abstract arclength metric tree and
put $E=L-H(\Gamma)$. The same notation applies to a single arc, taking $H$ to
be its end--point distance. Then
\begin{equation}\label{v32:chain}
H(\Gamma)\leqslant m(\Gamma)\leqslant L
\end{equation}
and
\begin{equation}\label{vnew:angular}
 K\geqslant\lambda_1(G)L\arccos^2\!\big(H(\Gamma)/L\big)
 \geqslant 2\lambda_1(G)E+\frac{\lambda_1(G)}{3L}E^2\,.
\end{equation}
In particular,
\begin{equation}\label{v32:excess-eq}
L-H(\Gamma)\leqslant\frac{K}{2\lambda_1(G)}\leqslant\frac{L^2}{2\pi^2}\,K\,.
\end{equation}
\end{Teorema}

\begin{proof}
Let $u_e$ be a system of reference directions. By formula~\eqref{v32:maxwell}
with $\theta=\theta_\Gamma$, for every placement $x$ we have
\[
H(\Gamma)=\sum_e\langle\mathrm R_{\theta_\Gamma}u_e\,\vert\,x_{e^+}-x_{e^-}\rangle\leqslant F_\Gamma(x)\,,
\]
so that $H(\Gamma)\leqslant m(\Gamma)$. If $x$ is the placement given by the
$3$--points of $\Gamma$, the length of every curve is at least the distance of its
end--points, hence $m(\Gamma)\leqslant F_\Gamma(x)\leqslant L$. This proves
inequalities~\eqref{v32:chain}.

On every curve $e$, parametrized by arclength, there is a function $\varphi_e$ of
class $C^1$ such that $\tau^e=\mathrm R_{\varphi_e}u_e$, and it is unique up to an
integer multiple of $2\pi$. Differentiating, we get $|\partial_s\varphi_e|=|k|$.
By Definition~\ref{v32:ref}, at a $3$--point $Q$ the values of the functions
$\varphi_e$ of the three curves at $Q$ are congruent to $\phi_Q$ modulo $2\pi$.
Since $\Gamma$ is a tree, by induction along the tree we can add to each function
$\varphi_e$ an integer multiple of $2\pi$, in such a way that these three values
coincide at every $3$--point. We obtain a continuous function
$\varphi:\Gamma\to\R$, whose restriction to every curve is of class $C^1$, such
that
\[
\tau^e=\mathrm R_\varphi u_e\quad\text{on every curve $e$,}\qquad
\int_\Gamma|\partial_s\varphi|^2\,\dd s=K\,.
\]
Let $\overline\varphi=L^{-1}\int_\Gamma\varphi\,\dd s$. The variational
definition of the gap gives
\begin{equation}\label{v32:poincare}
 \int_\Gamma|\varphi-\overline\varphi|^2\,\dd s
 \leqslant\frac{K}{\lambda_1(G)}\leqslant\frac{L^2}{\pi^2}K\,.
\end{equation}
We apply formula~\eqref{v32:maxwell} with $\theta=\overline\varphi$. As
$x_{e^+}-x_{e^-}=\int_e\tau^e\,\dd s$, this gives
$E\leqslant\int_G(1-\cos(\varphi-\overline\varphi))\,\dd s$. For an arc the
same assertion follows by projecting its chord in the direction of its mean
angle, and formula~\eqref{v32:chain} is just the chord bound.

The function $g(x)=1-\cos\sqrt{x}$ for $0\leqslant x\leqslant\pi^2$, extended
by $2$ for $x\geqslant\pi^2$, is concave and nondecreasing. On the first
interval its derivative is $\sin r/(2r)$, where $r=\sqrt{x}$, and it decreases
from $1/2$ to $0$ because $(r\cos r-\sin r)'=-r\sin r\leqslant0$. Moreover
$1-\cos z\leqslant g(z^2)$ for every real $z$. Jensen's inequality for normalized
arclength and inequality~\eqref{v32:poincare} give
$E/L\leqslant g(K/(\lambda_1(G)L))$. Inverting on $[0,\pi^2]$ gives the first
inequality in formula~\eqref{vnew:angular}, which is automatic if
$K/(\lambda_1(G)L)>\pi^2$. For $0\leqslant z\leqslant1$, integrating
$(1-u^2)^{-1/2}\geqslant1+u^2/2$ gives
\[
 \arccos(1-z)=2\arcsin\sqrt{z/2}\geqslant\sqrt{2z}(1+z/12)\,.
\]
Squaring and taking $z=E/L$ gives the second inequality.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[mo base]
\begin{scope}[xshift=-4.80cm]
\draw[mo emph] (0,0) .. controls (0,.67) and (.57,1.21) .. (.70,1.64);
\draw[mo arm] (0,0) .. controls (-.65,-.375) and (-1.23,-.52) .. (-1.65,-1.05);
\draw[mo second] (0,0) .. controls (.72,-.416) and (1.10,-.62) .. (1.59,-.60);
\node[mo point] at (0,0) {};
\node[mo note,anchor=east] at (-.09,.12) {$Q$};
\node[mo note,anchor=south] at (.70,1.67) {$P_1$};
\node[mo note,anchor=north] at (-1.65,-1.06) {$P_2$};
\node[mo note,anchor=north] at (1.59,-.62) {$P_3$};
\node[mo note] at (0,-1.85) {One possible traversal of a triod};
\end{scope}
\begin{scope}[xshift=-1.85cm]
\draw[mo arrow] (0,-.85)--(8.13,-.85) node[anchor=north,mo note] {$s$};
\draw[mo arrow] (0,-.85)--(0,1.73) node[above,mo note] {$\varphi(c(s))$};
\draw[mo thin,densely dotted] (0,.18)--(7.80,.18);
\draw[mo emph] (0,.18) .. controls (.38,.27) and (.8,1.12) .. (1.30,1.26)
 .. controls (1.80,1.12) and (2.22,.27) .. (2.6,.18);
\draw[mo arm] (2.6,.18) .. controls (3.04,.04) and (3.42,-.50) .. (3.9,-.51)
 .. controls (4.38,-.50) and (4.76,.04) .. (5.2,.18);
\draw[mo second] (5.2,.18) .. controls (5.78,.71) and (6.11,.79) .. (6.5,.85)
 .. controls (6.89,.79) and (7.22,.71) .. (7.8,.18);
\foreach \x/\lab in {0/Q,1.3/P_1,2.6/Q,3.9/P_2,5.2/Q,6.5/P_3,7.8/Q}{
 \draw[mo thin] (\x,-.80)--(\x,-.90);
 \node[mo note,anchor=north] at (\x,-.94) {$\lab$};
}
\node[mo note] at (3.9,-1.85) {Each curve contributes its length twice. The period is $2L$.};
\end{scope}
\end{tikzpicture}
\caption{The tangent angle relative to the reference directions lifts to a
continuous function $\varphi$ on the tree. The closed walk $c$ has period $2L$,
and the pullback repeats each curve's values in reverse on the return. The
plot uses schematic values and equal leg lengths. Wirtinger's inequality on
the circle gives $\lambda_1(G)\geqslant\pi^2/L^2$ in
Proposition~\ref{vnew:tree-gap}.}
\label{mofig:tour}
\end{figure}

\begin{oss}\label{v32:loja}
If the curves of $\Gamma$ are straight, inequality~\eqref{v32:excess-eq} gives
$H(\Gamma)=L$, and formula~\eqref{v32:H} is the classical formula of Maxwell
for the length of a tree with straight segments and angles $2\pi/3$ at the
$3$--points, see~\cite{GP}. Inequality~\eqref{v32:excess-eq} is an inequality of
{\L}ojasiewicz--Simon type
for the length, with the optimal exponent $\frac12$ and with an explicit
constant. Near a regular network with straight segments, an inequality of this
type is \cite[Theorem~13.10]{mannovplusch}, proved in~\cite{PlPo22A}.
Inequality~\eqref{v32:excess-eq} requires neither that the tree is close to a
critical point of the length, nor a bound from below on the lengths of the
curves, and for this reason it controls the flow also near a degenerate limit.

The proof applies without changes to an arc with fixed end--points, for which $H$
is the distance of the end--points. In this case the constant $\frac1{2\pi^2}$ is
optimal, as we see by considering the arcs $\sigma_\eps$ of length $L$ whose
tangent makes the angle $\eps\cos(\pi s/L)$ with a fixed direction, and letting
$\eps\to0$. The constant is optimal also among the regular trees. Indeed, we
attach to an end--point $O$ of $\sigma_\eps$ two segments of length $a$, in such a
way that the three unit tangents at $O$, pointing into the three curves, satisfy
Herring condition~\eqref{eq:herring}. For $\eps$ and $a$ small, we obtain a
regular tree $\Gamma_{\eps,a}$ with one $3$--point, of length $L+2a$ and with the
same integral of the squared curvature as $\sigma_\eps$. The vectors $n_r$ of
its three end--points have zero sum, so that formula~\eqref{v32:H} does not change if
we translate $O$ to the origin; then two of the end--points have modulus $a$, and
$H(\Gamma_{\eps,a})$ differs from the distance of the end--points of $\sigma_\eps$
by at most $2a$. Letting first $a\to0$ and then $\eps\to0$, we see that the
constant in inequality~\eqref{v32:excess-eq} cannot be improved for the trees
with one $3$--point. The same construction, with a small regular tree with straight segments in place of the two segments, gives the same conclusion for
every number of $3$--points.
\end{oss}

\Needspace{7\baselineskip}
\begin{proposizione}\label{vnew:example-gaps}
A star with $m\geqslant2$ equal arms of length $a$ has gap $\pi^2/(4a^2)$.
A tree with two branching vertices, four pendant edges of length $a$ and connector of
length $b$ has gap $k^2$, where $k$ is the unique root of
\[
 2\tan(ka)\tan(kb/2)=1\,,\qquad 0<k<\min\{\pi/(2a),\pi/b\}\,.
\]
For $b=a$ the gap is $a^{-2}\arccos^2(2/3)$.
\end{proposizione}

\begin{proof}
Below $k=\pi/(2a)$ a pendant edge of length $a$, with coordinate $s$ from its
branching vertex and value $v$ there, has profile $v\cos(k(a-s))/\cos(ka)$. Its
outgoing derivative is $kv\tan(ka)$. On a star the Kirchhoff condition rules
out such a nonzero frequency. At the cutoff, the profiles $c_i\sin(ks)$ with
$\sum_i c_i=0$ give the claimed eigenfunctions. For the tree with two branching vertices,
we use the reflection exchanging them to decompose any eigenfunction into
even and odd parts. Below both cutoffs a zero value at the branching vertices would give zero pendant
edges and zero Cauchy data for the connector. If this value
is $v\neq0$, the connector contributes $kv\tan(kb/2)$ in the even case and
$-kv\cot(kb/2)$ in the odd case, because the midpoint is Neumann or Dirichlet,
respectively. Only the odd case can balance the contributions of the pendant edges. The
left side of the displayed equation increases strictly from zero to infinity,
and the profiles for its root extend by odd reflection to an eigenfunction.
For $b=a$, we use $\tan x\tan(x/2)=(1-\cos x)/\cos x$.
\end{proof}

For an equilateral triod the gap is $9/4$ times $\pi^2/L^2$. For five equal
edges in the tree with two branching vertices it is $25\arccos^2(2/3)/\pi^2$ times that bound.

\begin{lem}[Spectral gap under contraction]\label{vnew:gap-contraction}
We fix a finite combinatorial tree. For a nonnegative vector $\ell^*$ of positive
sum, let $G_*$ be the metric tree obtained by contracting the zero--length
edges, and use the same construction to define $G_\ell$ at $\ell$. If
$\eta=\max_e|\ell_e-\ell^*_e|$ is sufficiently small, then
\begin{equation}\label{vnew:gap-lipschitz}
 |\lambda_1(G_\ell)-\lambda_1(G_*)|\leqslant C\eta\,.
\end{equation}
The threshold and the constant depend only on the number of edges, an upper
bound on the two total lengths and a positive lower bound on the positive
entries of $\ell^*$.
\end{lem}

\begin{proof}
We write $n$ for the number of edges, $B$ for the upper bound on the total
lengths and $a>0$ for the lower bound on the positive entries of $\ell^*$.
We take $\eta<a/2$. Both trees have an edge of length at least $a/2$, and one
full sine wave on that edge, zero elsewhere, gives $\lambda_1\leqslant(4\pi/a)^2$.
A mean--zero normalized first eigenfunction $f$ satisfies
$\|f\|_\infty\leqslant\sqrt{B\lambda_1}$ by path integration and
$\|f'\|_\infty\leqslant\lambda_1\sqrt B$. For the derivative bound, cut an edge
at the point where the derivative is to be estimated and integrate
$-f''=\lambda_1f$ over one of the two components. The Kirchhoff and Neumann
conditions cancel all fluxes except at the cut. The absolute derivative there
is at most $\lambda_1\int_G|f|\,\dd s\leqslant\lambda_1\sqrt B$. Thus the
oscillation of $f$ along a path is at most a fixed constant times its length.

We transfer a normalized first eigenfunction from $G_*$ to $G_\ell$ by affine
rescaling on edges for which $\ell_e^*>0$. We extend it by the corresponding
vertex value over each component contracted in $G_*$. The squared norm and
energy factors on the rescaled edges differ from $1$ by $O(\eta)$. The added
edges have total length at most $n\eta$ and contribute zero energy.
The mean integral is $O(\eta)$, the squared norm is $1+O(\eta)$ and the energy
is at most $\lambda_1(G_*)+O(\eta)$. Subtracting the average changes the squared
norm by $O(\eta^2)$ because total length is bounded below. This gives the
upper estimate for $\lambda_1(G_\ell)$.

Conversely, in each component contracted in $G_*$ we pick a representative
vertex. For a normalized first eigenfunction on $G_\ell$, every vertex value
in that component differs from the representative value by at most
$n\eta\|f'\|_\infty$, since the joining path uses only edges with $\ell_e^*=0$.
An edge already contracted in $G_\ell$ adds zero to the path length. We transfer
the function to the surviving edges by affine rescaling, with an affine
correction on each edge to match the representative values at its end--points. These corrections and their derivatives are $O(\eta)$ in
supremum norm. The discarded mass and mean are $O(\eta)$ by the supremum
bound on $f$. Rescaling and correcting the functions changes their squared
norm by $O(\eta)$ and increases their energy by at most $O(\eta)$, using
Cauchy--Schwarz and the uniform energy bound. After subtracting the average,
the resulting continuous trial function has squared norm $1+O(\eta)$ and
energy at most $\lambda_1(G_\ell)+O(\eta)$. Taking its Rayleigh quotient gives
the reverse estimate.
\end{proof}

Contraction here is on the labeled abstract tree. A marked fixed vertex can
become a vertex of degree greater than one. Coincidence in the plane alone
has no effect on the abstract metric graph. For more general spectral
convergence results under contraction, see \cite{BLS-Shrinking}.

\subsection{Convergence of all-time smooth flows}

For fixed end--points, \cite[Proposition~13.6]{mannovplusch} gives decay of the
curvature energy to zero and subsequential convergence to a possibly
degenerate straight network. Whole--flow exponential convergence in
$W^{2,2}$ and $C^{1,1/2}$, fixed--topology uniqueness of the minimizing placement,
and the placement estimate were established in \cite[Theorem~10.5]{BMNprior},
including when some curves vanish. The following theorem obtains the decay
exponents from the spectral gap of the contracted limiting metric tree.

\begin{Teorema}[Convergence at the limiting spectral rate]\label{v32:conv}
Let $\SS_t$, $t\in[t_0,+\infty)$, be a family of networks which on every interval
$[t_0,T)$ with $T<+\infty$ is a curvature flow satisfying hypothesis~\ref{hyp:HU} in a
fixed bounded Jordan domain $\Omega$. Let $L(t)$
be the length of $\SS_t$ and $K(t)=\int_{\SS_t}k^2\,\dd s$ its curvature
energy. Let $H=H(\SS_t)$ and $F=F_{\SS_t}$, which do not depend on $t$, and
set $E(t)=L(t)-H$. Let $G_t$ be the arclength metric tree at time $t$ and
$\lambda(t)=\lambda_1(G_t)$. Then the following properties hold.
\begin{enumerate}[label=(\alph*)]
\item For every $t\geqslant t_0$ we have
\begin{equation}\label{v32:decay}
0\leqslant E(t)\leqslant E(s)\exp\!\bigg(-2\int_s^t\lambda(r)\,\dd r\bigg)
\leqslant E(s)e^{-2\pi^2(t-s)/L(t_0)^2}\qquad(t_0\leqslant s\leqslant t)\,.
\end{equation}
In particular $L(t)\to H$ as $t\to+\infty$, and $H=m(\SS_t)$.
\item The function $F$ has a unique minimizer $x^*$, and there is a constant $C$
such that the placement $x(t)$ given by the $3$--points of $\SS_t$ satisfies
$|x(t)-x^*|^2\leqslant C\,(L(t)-H)$ for every $t\geqslant t_0$.
\item For every curve $e$, let $\gamma^e(\cdot,t):[0,1]\to\R^2$ be the
parametrization of $e$ in $\SS_t$ with constant speed, from $e^-$ to $e^+$, and
let $\gamma^e_*(x)=x^*_{e^-}+x\,(x^*_{e^+}-x^*_{e^-})$. Let $G_*$ be the
abstract metric tree with lengths $\ell^*_e=|x^*_{e^+}-x^*_{e^-}|$,
contracting each curve with $\ell_e^*=0$,
and put $\lambda_*=\lambda_1(G_*)$. Then there is a constant $C$, depending on
the flow, such that for every $t\geqslant t_0$ and every curve $e$,
\begin{equation}\label{v32:rate}
E(t)+K(t)\leqslant C e^{-2\lambda_*(t-t_0)}\,,\qquad
|x(t)-x^*|+\|\gamma^e(\cdot,t)-\gamma^e_*\|_{W^{2,2}(0,1)}
\leqslant C e^{-\lambda_*(t-t_0)}\,.
\end{equation}
The curve estimate holds also in $C^{1,1/2}([0,1])$, and the curves
with $x^*_{e^+}=x^*_{e^-}$ converge to a constant map.
\end{enumerate}
\end{Teorema}

\begin{proof}
We fix a system of reference directions $u_e$ for the networks $\SS_t$, which
exists by Lemma~\ref{v32:refprop}(b).

\emph{Step 1: the decay of the length.} By \cite[formula~(2.2)]{BMN1}, with a
function $\varphi$ equal to one in a neighborhood of $\overline \Omega$, we have
$L'(t)=-K(t)$ for $t>t_0$. In particular the length is nonincreasing. Inequality~\eqref{v32:excess-eq} gives
$-E'\geqslant2\lambda(t)E$. The gap is continuous on regular slices by
Lemma~\ref{vnew:gap-contraction}. Integrating with the integrating factor
and using Proposition~\ref{vnew:tree-gap} and $L(t)\leqslant L(t_0)$ gives
inequality~\eqref{v32:decay}. Moreover $H\leqslant m(\SS_t)\leqslant L(t)$, and
$m(\SS_t)$ does not depend on $t$, so that $H=m(\SS_t)$.

\emph{Step 2: the minimizer.} For a placement $x$ and a curve $e$ we write
$d_e(x)=x_{e^+}-x_{e^-}$, and we put $w_e=\mathrm R_\theta u_e$, where $\theta$ is
the angle for which the equality holds in formula~\eqref{v32:maxwell}. Then, for
every placement $x$,
\begin{equation}\label{v32:terms}
F(x)-H=\sum_e\big(|d_e(x)|-\langle w_e\,\vert\,d_e(x)\rangle\big)\,,
\end{equation}
and all the terms of the sum are nonnegative. Let $x^*$ be a minimizer of $F$. By
Step~1 we have $F(x^*)=H$, so that every vector $d_e(x^*)$ is a nonnegative
multiple of $w_e$.

Let $A$ be the linear map which associates with a family $q=(q_Q)$ of vectors of
$\R^2$, one for each $3$--point, completed by $q_v=0$ at the end--points, the family
of the vectors
\[
(Aq)_e=(q_{e^+}-q_{e^-})-\langle w_e\,\vert\,q_{e^+}-q_{e^-}\rangle\,w_e\,,
\]
that is, of the components of the vectors $q_{e^+}-q_{e^-}$ orthogonal to $w_e$.
The map $A$ is injective. Indeed, let $Aq=0$, and let $S$ be the set of the
$3$--points $Q$ with $q_Q\neq0$. If $S$ is not empty, the curves of the tree joining
two $3$--points of $S$ form a graph without cycles, so there is a $3$--point
$Q\in S$ which is joined to at most one other $3$--point of $S$. Then at least two
of the three curves at $Q$, which we call $e$ and $e'$, join $Q$ to vertices $v$
with $q_v=0$, and the equalities $(Aq)_e=(Aq)_{e'}=0$ mean that $q_Q$ is parallel
both to $w_e$ and to $w_{e'}$. These two vectors are not parallel, because
$\sigma_{Q,e}w_e$ and $\sigma_{Q,e'}w_{e'}$ make the angle $2\pi/3$. Hence
$q_Q=0$, which is a contradiction. Therefore there is a constant $C_A$ such that
$|q|^2\leqslant C_A|Aq|^2$ for every $q$.

Let now $x$ be a placement with $|d_e(x)|\leqslant B$ for every curve $e$. Since
$d_e(x^*)$ is parallel to $w_e$, we have
\[
|(A(x-x^*))_e|^2=|d_e(x)|^2-\langle w_e\,\vert\,d_e(x)\rangle^2
\leqslant2B\,\big(|d_e(x)|-\langle w_e\,\vert\,d_e(x)\rangle\big)\,,
\]
and summing over the curves, by formula~\eqref{v32:terms} we obtain
\begin{equation}\label{v32:stab}
|x-x^*|^2\leqslant2BC_A\,\big(F(x)-H\big)\,.
\end{equation}
If $x$ is another minimizer, then $|d_e(x)|\leqslant F(x)=H$, and
inequality~\eqref{v32:stab} gives $x=x^*$; so the minimizer is unique. If $x=x(t)$
is the placement given by the $3$--points of $\SS_t$, then
$|d_e(x(t))|\leqslant L(t)\leqslant L(t_0)$ and $F(x(t))\leqslant L(t)$, and
inequality~\eqref{v32:stab} gives~(b), with $C=2L(t_0)C_A$.

\emph{Step 3: the decay of the curvature energy.} We adapt to the fixed end--points
the estimates of~\cite[Lemmas~10.22 and~10.23]{mannovplusch}. We put
$B(t)=\|k\|_{L^\infty(\SS_t)}$ and $D(t)=\int_{\SS_t}|\partial_sk|^2\,\dd s$, and
we recall that $k=0$ at the end--points, since they are fixed. At a $3$--point
$Q$ we orient the three curves away from $Q$, we denote by $\tau_i$ their unit
tangents at $Q$, by $\nu_i=\mathrm R\tau_i$ their unit normals and by $k_i$ their
curvatures at $Q$, and we let $V_Q$ be the velocity of $Q$. Then
$k_i=\langle V_Q\,\vert\,\nu_i\rangle$, and $\sum_ik_i=0$ since $\sum_i\nu_i=0$.

First, we bound $B$. We start from a point where $|k|=B$ and we follow its curve
in one of the two directions. Whenever we reach a $3$--point $Q$ along a curve
with curvature $k_1$ at $Q$, we continue along one of the other two curves, chosen
in such a way that its curvature $k_i$ at $Q$ satisfies
$|k_i|\geqslant\frac12|k_1|$; this is possible because $k_2+k_3=-k_1$. Since the
graph is a tree, the path obtained in this way meets at most $M$ $3$--points and
ends at an end--point, where $k=0$. On every arc $I$ into which the $3$--points divide
the path the function $k^2$ changes by at most $2\int_I|k\,\partial_sk|\,\dd s$,
and at every $3$--point of the path $k^2$ decreases at most by the factor $4$.
Going back from the end--point to the starting point, we obtain
\[
B^2\leqslant2\cdot4^M\int_{\SS_t}|k\,\partial_sk|\,\dd s
\leqslant2\cdot4^M\,K^{1/2}D^{1/2}\,.
\]

Next, we compute the derivative of $K$. We write
$\zeta_i=\langle V_Q\,\vert\,\tau_i\rangle$ for the tangential velocities at a $3$--point
$Q$. On each of the three curves we have
$\partial_t\tau_i=(\partial_sk_i+\zeta_ik_i)\nu_i$ at $Q$, and differentiating
in time condition~\eqref{eq:herring} we get
$\sum_i(\partial_sk_i+\zeta_ik_i)\nu_i=0$; since the only linear relation among
the vectors $\nu_i$ is $\sum_i\nu_i=0$, the quantity
$\partial_sk_i+\zeta_ik_i$ has the same value on the three curves at $Q$. On
every curve, the evolution equations of $k$ and of the
arclength~\cite[Proposition~4.1 and Lemma~4.3]{mannovplusch} and an integration by parts give the interior terms
$-2D+\int_{\SS_t}k^4\,\dd s$ and the boundary terms. The boundary terms at the
end--points vanish, and those at a $3$--point $Q$ are
\[
-\sum_i\big(2k_i\,\partial_sk_i+\zeta_ik_i^2\big)=\sum_i\zeta_ik_i^2\,,
\]
where the equality follows from the previous property and from $\sum_ik_i=0$.
By the velocity estimate in the proof of~\cite[Proposition~7.1]{BMN1} we have $|V_Q|\leqslant2B$,
hence $|\zeta_i|\leqslant2B$. Therefore, by the bound on $B^2$ obtained above
and by Young's inequality,
\[
K'\leqslant-2D+KB^2+6MB^3
\leqslant-2D+C_MK^{3/2}D^{1/2}+C_MK^{3/4}D^{3/4}\leqslant C_MK^3\,.
\]
The constant $C_M$ depends only on the number of $3$--points, so this inequality
applies even as some curve lengths tend to zero.

Finally, let $t\geqslant t_0+1$. Since $L'=-K$, there is
$\sigma\in[t-1,t]$ such that
\[
K(\sigma)\leqslant\int_{t-1}^tK(r)\,\dd r=L(t-1)-L(t)\leqslant L(t-1)-H\,,
\]
and the right--hand side tends to zero as $t\to+\infty$, by
inequality~\eqref{v32:decay}. Comparing $K$ on $[\sigma,t]$, an interval of
length at most one, with the solution of the equation $z'=C_Mz^3$ with
$z(\sigma)=K(\sigma)$, we get, for $t$ large,
\[
K(t)\leqslant\frac{K(\sigma)}{\sqrt{1-2C_MK(\sigma)^2}}
\leqslant2\,\big(L(t-1)-H\big)\,.
\]
By inequality~\eqref{v32:decay}, and since $K$ is bounded on the compact
intervals of time, it follows that there is a constant $C$ such that
$K(t)\leqslant C\,e^{-2\alpha(t-t_0)}$ for every $t\geqslant t_0$, where
$\alpha=\pi^2/L(t_0)^2$.

\emph{Step 4: the convergence of the curves.} Let $\ell_e(t)$ be the length of the
curve $e$ in $\SS_t$. Since $|\partial_x\gamma^e|=\ell_e$, we have
$\partial_x^2\gamma^e=\ell_e^2\,\underline{k}$, and
\[
\int_0^1|\partial_x^2\gamma^e|^2\,\dd x=\ell_e^3\int_ek^2\,\dd s\leqslant L(t_0)^3K(t)\,.
\]
Let $a_e(x,t)=x_{e^-}(t)+x\,(x_{e^+}(t)-x_{e^-}(t))$. The function
$g=\gamma^e(\cdot,t)-a_e(\cdot,t)$ vanishes at $x=0$ and at $x=1$, and
$\partial_x^2g=\partial_x^2\gamma^e$, so that
$\|g\|_{W^{2,2}(0,1)}\leqslant C\|\partial_x^2\gamma^e\|_{L^2(0,1)}$, by the
Poincar\'e inequality for $g$, which vanishes at the end--points, and for
$\partial_xg$, which has zero mean value. Moreover the function
$a_e(\cdot,t)-\gamma^e_*$ is affine, and its norm in $W^{2,2}(0,1)$ is at most
$C|x(t)-x^*|$. It follows that
\[
 \|\gamma^e(\cdot,t)-\gamma^e_*\|_{W^{2,2}(0,1)}
 \leqslant C\big(L(t_0)^{3/2} K(t)^{1/2}+E(t)^{1/2}\big)
 \leqslant Ce^{-\alpha(t-t_0)}\,.
\]
Since the parametrizations have constant speeds, integrating the difference
of the speeds shows that every curve length error is $O(e^{-\alpha(t-t_0)})$.
At least one limiting curve has positive length, since a path joins two
fixed distinct end--points. Lemma~\ref{vnew:gap-contraction} now gives
$\int_{t_0}^{+\infty}|\lambda(t)-\lambda_*|\,\dd t<+\infty$. Consequently
$\int_{t_0}^t\lambda(r)\,\dd r\geqslant\lambda_*(t-t_0)-C$ for a constant
independent of $t$. Substituting this bound into inequality~\eqref{v32:decay}
yields $E(t)\leqslant C e^{-2\lambda_*(t-t_0)}$.
The bound $K(t)\leqslant 2E(t-1)$ for large $t$ from Step~3 and the preceding
curve and placement estimates yield inequalities~\eqref{v32:rate}. The last assertion
follows from the embedding of $W^{2,2}(0,1)$ in $C^{1,1/2}([0,1])$.
\end{proof}

\begin{oss}\label{v32:degenerate}
Theorem~\ref{v32:conv} answers, for the trees with fixed end--points, the first
question of \cite[Open Problem~13.12]{mannovplusch}. An example in which the limit has a
curve of zero length is described in \cite[Remark~13.7]{mannovplusch}, see~\cite{PlPo22A}: the
end--points are the vertices of a rectangle with sides $2$ and $2\sqrt3$, whose
diagonals make the angle $\frac\pi3$, and the limit is the union of the two
diagonals. This is the critical configuration of
Subsection~\ref{v2:diagonals}. If no curve of the limit has zero length and
the limit is embedded, it is a regular straight network, and convergence is
smooth \cite[Theorem~13.11]{mannovplusch}. In a strictly convex domain embeddedness
follows from Proposition~\ref{v5:embedding} below; in an arbitrary Jordan
domain it is an additional hypothesis for this smooth upgrade. For the trees
with two $3$--points which are symmetric with respect to two perpendicular axes,
the convergence as $t\to+\infty$, to a regular tree with straight segments or to a
standard cross, was obtained in~\cite{NoSc23}.
\end{oss}

\subsection{The Jacobi operator and sharpness}\label{vnew:jacobi-sec}

For an embedded nondegenerate straight tree, Theorem~\ref{vnew:jacobi} gives
the slowest linearized decay rate and shows sharpness of the instantaneous
length--excess bound. Proposition~\ref{vnew:sharp-arc} gives a nonlinear flow
of a single arc that attains the decay exponent.

\begin{Teorema}[Jacobi spectrum and linearized sharpness]\label{vnew:jacobi}
Let $\Gamma_*$ be an embedded regular straight tree with all curve lengths
positive and all end--points fixed. The normal Jacobi operator has no kernel.
Its spectrum is the positive Kirchhoff--Neumann spectrum of the arclength
metric tree $G_*$, with multiplicities. The slowest linearized normal decay
rate is $\lambda_1(G_*)$, and the corresponding length--excess exponent is
$2\lambda_1(G_*)$. There are embedded regular trees $\Gamma_\eps$
with the same fixed end--points, converging on each curve in $C^\infty$ to $\Gamma_*$,
whose metric trees $G_\eps$ satisfy
\[
 \lim_{\eps\to0}\frac{2\lambda_1(G_\eps)(L(\Gamma_\eps)-H(\Gamma_*))}
 {\int_{\Gamma_\eps} k^2\,\dd s}=1\,.
\]
\end{Teorema}

\begin{proof}
We orient each curve by arclength and write $\tau_e$ and $\nu_e$ for its unit
orientation and counterclockwise normal. The normal displacement $u_e(v)$
at a $3$--point has the form $\langle V_v\,\vert\,\nu_e\rangle$ for some common vector $V_v$. Since
the normals span the plane and their single relation is
$\sum_e\sigma_{v,e}\nu_e=0$, this is equivalent to
$\sum_e\sigma_{v,e}u_e(v)=0$. At the end--points $u=0$. The variation of the unit
tangent of a straight segment by $h_e\tau_e+u_e\nu_e$ is $u'_e\nu_e$.
Differentiating Herring condition gives equality of the three $u'_e(v)$
in the chosen curve orientations. The linearized normal flow is $u_t=u''$.

The Jacobi operator is $-u''$ with these trace and derivative conditions.
Its quadratic form is $\sum_e\int_e |u'_e|^2\,\dd s$ on the space of functions which are $H^1$ on each curve, satisfying the value conditions, in agreement with
\cite[Corollary~3.9]{PlPo22A}. Indeed, integration by parts against arbitrary
traces of signed sum zero gives the stated derivative conditions. The form
is closed and its domain embeds compactly in $L^2$. A zero mode is constant
on each curve. Summing the signed value conditions on one side of any cut
curve, with zero traces at the end--points, cancels all contributions except the
constant on the cut curve, which must vanish.

For $\mu>0$, the map $f\mapsto u=f'$ sends a Kirchhoff--Neumann eigenfunction
at $\mu$ to a Jacobi eigenfunction. Kirchhoff and Neumann give the value
conditions, and $u'=-\mu f$ gives the derivative conditions. The inverse is
$u\mapsto f=-u'/\mu$, since $f'=u$ gives the flux conditions. This is the
Kirchhoff and anti--Kirchhoff derivative correspondence on the graph
\cite{FKW-Index,KR-Bipartite}. In the linearized flow, $u'$ is continuous and
has zero integral by the signed value conditions and the end--point conditions.
Thus the quadratic excess $E_{\rm lin}=\frac12\int_G |u'|^2\,\dd s$ satisfies
$E_{\rm lin}'=-\int_G |u''|^2\,\dd s\leqslant-2\lambda_1(G_*)E_{\rm lin}$.
The boundary terms vanish by the value conditions for $u_t$ and the derivative
conditions for $u$. A first Jacobi mode evolves by $e^{-\lambda_1(G_*)t}$,
so its excess realizes the exponent.

To realize the constant on regular trees, we take such a nonzero first mode
$u$ and the corresponding vertex displacements $V_v$, with $V_v=0$ at the
end--points. We choose a polynomial $h_e$ with end--point values $\langle V_v\,\vert\,\tau_e\rangle$ and
first two derivatives zero at each end--point. We set
\[
 \gamma^e_\eps(s)=\gamma^e_*(s)+\eps(h_e(s)\tau_e+u_e(s)\nu_e)\,.
\]
All end--point displacements agree at every vertex, and the $3$--point tangent
directions rotate through the common angle $\arctan(\eps u'_e(v))$. Thus the
$3$--points are exactly regular. For small $|\eps|$, projection along each
original curve is strictly increasing, incident curves near their common
vertex lie in disjoint cones about their original directions, and
nonincident curves remain disjoint by uniform convergence and compactness.
This gives embeddedness and the asserted convergence. The calibration stays
at $H(\Gamma_*)=L(\Gamma_*)$ by Lemma~\ref{v32:refprop}, or by the fixed chord
in the single--arc case. In the expansion of
the speeds the first order terms sum to zero by Herring condition and
the fixed end--points. Expanding the speeds and the curvature energy density
$\det((\gamma^e_\eps)',(\gamma^e_\eps)'')^2/| (\gamma^e_\eps)'|^5$ yields
\[
 L(\Gamma_\eps)-H(\Gamma_*)=\frac{\eps^2}{2}\int_{G_*}|u'|^2\,\dd s+O(|\eps|^3)\,,
 \qquad \int_{\Gamma_\eps}k^2\,\dd s=
     \eps^2\int_{G_*}|u''|^2\,\dd s+O(|\eps|^3)\,.
\]
The error estimates are uniform on the finitely many compact curves since
the speeds stay bounded away from zero. Using $u''=-\lambda_1(G_*)u$, the
quadratic form identity and Lemma~\ref{vnew:gap-contraction} gives the limit.
\end{proof}

\begin{proposizione}[Sharp nonlinear decay for a single arc]\label{vnew:sharp-arc}
For each $d>0$ there is a nonstationary smooth fixed--end--point graphical
curvature flow of arcs over $[0,d]$ such that, for $q=\pi/d$,
\[
 \lim_{t\to+\infty} e^{2q^2t}(L(t)-d)>0\,,
 \qquad \lim_{t\to+\infty}\frac{L(t)-d}{L(t)^2K(t)}=\frac1{2\pi^2}\,.
\]
\end{proposizione}

\begin{proof}
We fix $0<a_0\leqslant1$, set $a=a_0e^{-q^2t}$ and take the graph of
$u(x,t)=q^{-1}\operatorname{arsinh}(a\sin(qx))$. We put $S=\sin(qx)$, $C=\cos(qx)$,
and $B=1+a^2 S^2$. Then
\[
 u_x=\frac{a C}{\sqrt B}\,,\quad 1+u_x^2=\frac{1+a^2}{B}\,,\quad
 u_{xx}=-\frac{qa S(1+a^2)}{B^{3/2}}\,,\quad
 u_t=-\frac{qa S}{\sqrt B}=\frac{u_{xx}}{1+u_x^2}\,.
\]
The end--points are fixed and the interior lies in the ball having the chord
as diameter, since $0<u(x,t)<\min(x,d-x)\leqslant\sqrt{x(d-x)}$ for $0<x<d$.
Taylor expansion uniform in $x$ gives
$\sqrt{1+u_x^2}=1+a^2C^2/2+O(a^4)$ and
$u_{xx}^2(1+u_x^2)^{-5/2}=q^2a^2S^2+O(q^2a^4)$. Integration gives
$L-d=da^2/4+O(da^4)$ and $K=q^2da^2/2+O(q^2da^4)$, proving both limits.
\end{proof}

\subsection{Embeddedness of the limiting network}\label{v5:embedding-sec}

The conclusion below concerns the network obtained by contracting the curves
of zero length. No nondegeneracy assumption is required. Its proof uses the
weighted form of Tutte's embedding theorem: for a plane graph with a simple
outer cycle, internal three--connectivity and a strictly convex placement of
the outer vertices imply that any placement satisfying positive barycentric
equations at the inner vertices is a straight--line embedding. Here internal
three--connectivity means that adjoining a vertex in the outer face and joining
it to every vertex of the outer cycle produces a three--connected graph.
We use the formulation in \cite[Lemma~5 and Section~4]{KKLSSS};
see also \cite{Tutte} for the classical embedding theorem.

\begin{proposizione}\label{v5:embedding}
Let $\Omega\subseteq\R^2$ be a bounded strictly convex domain, and let
$P^1,\ldots,P^n\in\partial \Omega$ be distinct, with $n\geqslant3$.
Let $T$ be a finite tree whose end--points are these labeled vertices and whose
other vertices have degree three. Assume that $T$ admits a topological
embedding in $\overline \Omega$ with the prescribed end--points and with every other
point of $T$ in $\Omega$. For placements $x$ of its vertices with $x_{P^r}=P^r$, we set
\[
 F_T(x)=\sum_{vw\in E(T)}|x_v-x_w|\,.
\]
Let $x^*$ minimize $F_T$ over all placements in $\R^2$, and let $\widehat T$
be obtained by contracting each connected component of the edges for which
$x_v^*=x_w^*$. Then the induced straight--line realization of $\widehat T$
is an embedding in $\overline \Omega$. It meets $\partial \Omega$ only at the prescribed
points, and its length measure has multiplicity one on every edge.
\end{proposizione}

\begin{proof}
The minimum exists: $F_T$ is continuous, and the path from any vertex to a
fixed end--point gives $|x_v-P^1|\leqslant F_T(x)$, so its sublevel sets are bounded.
A contracted component contains at most one fixed end--point, since the prescribed
points are distinct. We call a vertex of $\widehat T$ fixed if its component
contains an end--point, and free otherwise. A free component containing $k$ original
vertices has $k-1$ internal edges and therefore $3k-2(k-1)=k+2\geqslant3$
outgoing edges. Thus every free vertex of the quotient tree has degree at
least three. All edges of $\widehat T$ have positive length.

We translate simultaneously the original vertices belonging to one free
component. The zero--length edges of that component remain zero, and
first variation of the other edges gives, at its quotient vertex $v$,
\begin{equation}\label{v5:barycentric}
 \sum_{w\sim v}\frac{x_w^*-x_v^*}{|x_w^*-x_v^*|}=0\,,
 \qquad
 x_v^*=\frac{\sum_{w\sim v}\lambda_{vw}x_w^*}
                  {\sum_{w\sim v}\lambda_{vw}}\,,
 \qquad
 \lambda_{vw}=|x_w^*-x_v^*|^{-1}>0\,.
\end{equation}

We augment the original topological embedding by the boundary cycle through
$P^1,\ldots,P^n$ in their cyclic order, and perform the same edge contractions.
They identify no two boundary vertices. The resulting plane graph has this
cycle as its outer boundary and contains $\widehat T$. If a quotient--tree
edge duplicates an edge of the boundary cycle, we retain only the latter; this
only deletes a duplicate adjacency between fixed vertices. We denote the simple
plane graph so obtained by $G$, and by $G^+$ the graph obtained from $G$ by adjoining
an exterior vertex $z$ joined to all its fixed vertices.

After deleting at most two vertices from $\widehat T$, every remaining
component contains a fixed vertex. Otherwise a component with $k\geqslant1$
free vertices has at least
\[
 3k-2(k-1)=k+2\geqslant3
\]
edges leading to the deleted vertices. Each deleted vertex can be adjacent
to at most one vertex of the component, since $\widehat T$ is a tree. This
contradicts the edge count. If $z$ remains, it joins the components through
their fixed vertices. If $z$ is removed, at most one vertex of $G$ is
removed, and the surviving part of the boundary cycle joins the components.
Thus $G^+$ is three--connected. In particular, deleting $z$ together with
any vertex $v$ of $G$ shows that $G-v$ is connected, so $G$ itself is
two--connected as required by the weighted embedding theorem.

The points $P^r$ form a strictly convex polygon. Equations~\eqref{v5:barycentric}
are positive barycentric equations for all inner vertices of $G$; adding the
boundary cycle and deleting its duplicate edges do not change these
equations. The weighted embedding theorem therefore shows that the given
placement of $G$ is an embedding. Its restriction to $\widehat T$ has the
same property, with any deleted boundary duplicate represented by the
retained edge. The drawing lies in the convex hull of the $P^r$, whose intersection
with $\partial \Omega$ consists exactly of these points by strict convexity.
Consequently the quotient realization meets $\partial \Omega$ only there. Its edge interiors are
pairwise disjoint, so summing the
ordinary length measures of its edges gives precisely the Hausdorff length
measure of their union, with multiplicity one.
\end{proof}

\begin{corollary}[Multiplicity one at infinite time]\label{v5:limit-embedded}
Under the assumptions of Theorem~\ref{v32:conv}, suppose in addition that $\Omega$
is strictly convex. Let $\SS_\infty$ be the straight network defined by the
limiting placement, after contracting its zero--length curves. Then
$\SS_\infty$ is embedded and
\begin{equation}\label{v5:measure-limit}
 \HH^1\llcorner\SS_t
 \ \to\
 \HH^1\llcorner\SS_\infty
 \qquad\text{as Radon measures, as }t\to+\infty\,.
\end{equation}
In particular the limiting length measure has multiplicity one, whether or
not some curves collapse. The same conclusion holds on the last regular
interval of any global extended flow with finitely many transitions. This
answers the embeddedness question in \cite[Open Problem~13.8, second
question]{mannovplusch} for trees with fixed end--points in strictly convex domains.
\end{corollary}

\begin{proof}
A regular slice supplies the required topological embedding of the final
labeled tree. Theorem~\ref{v32:conv} identifies its limiting placement as a
minimizer of $F_T$, so Proposition~\ref{v5:embedding} applies.
For any continuous test function $\psi$ on $\overline \Omega$, constant--speed
parametrization gives
\[
 \int_{\SS_t}\psi\,\dd s
 =\sum_e\int_0^1\psi(\gamma^e(x,t))\,
                         |\partial_x\gamma^e(x,t)|\,\dd x\,.
\]
The $C^1$ convergence in Theorem~\ref{v32:conv} permits passage to the limit
in each term. A collapsed curve contributes zero, and the other terms are the
length integrals over the distinct quotient edges. Embeddedness identifies
their sum with $\int_{\SS_\infty}\psi\,\dd s$, proving
formula~\eqref{v5:measure-limit}.
\end{proof}

\begin{oss}\label{v5:embedding-scope}
The planar cyclic--order compatibility in
Proposition~\ref{v5:embedding} is an assumption on the labeled
combinatorial tree and is supplied automatically by any embedded regular
slice of the flow. The proposition is a consequence of the classical
weighted embedding theorem; it does not assert minimization among different
tree topologies. The quotient may have vertices of degree greater than three,
and fixed vertices need not remain end--points if incident curves collapse. The
conclusion is an embedding of this quotient network, not an injective
realization of the uncontracted graph. When no curve collapses, the limiting
network is a regular embedded tree and the convergence is smooth by
\cite[Theorem~13.11]{mannovplusch}. With collapsed curves the parametrized convergence
asserted by Theorem~\ref{v32:conv} remains the appropriate conclusion.
\end{oss}

\begin{corollary}[Degeneracies of the limiting tree]\label{v5:limit-degeneracies}
Under the assumptions of Corollary~\ref{v5:limit-embedded}, the zero--length
curves of the limiting labeled tree are pairwise nonincident. Contracting
one such interior curve produces a standard cross, while contracting an
boundary curve produces a vertex of order two at its fixed end--point, with
angle $2\pi/3$. Every other interior multi--point is a regular $3$--point,
and every other fixed end--point has order one. In particular no connected
cluster of two or more curves collapses as $t\to+\infty$.
\end{corollary}

\begin{proof}
Theorem~\ref{v32:conv} gives $m=H$ along the given smooth flow. We write
$w_e$ for the reference directions rotated by the maximizing angle in
formula~\eqref{v32:maxwell}. Equality of $m$ and $H$ makes every summand of
formula~\eqref{v32:terms} vanish at the minimizing placement, giving
\[
 x^*_{e^+}-x^*_{e^-}=\ell_e^* w_e\,,\qquad \ell_e^*\geqslant0\,.
\]
Thus each positive--length curve has its reference direction, while the same
reference vectors give virtual opposite tangents on a collapsed curve and
satisfy Herring condition at every original $3$--point. They all belong to
one rotated hexagonal frame. Moreover, Step~3 of that proof gives
\begin{equation}\label{v5:total-turn-decay}
 \int_{\SS_t}|k|\,\dd s
 \leqslant L(t)^{1/2}
              \Bigl(\int_{\SS_t}k^2\,\dd s\Bigr)^{1/2}
 \to0\,.
\end{equation}

We consider first a contracted component at an interior vertex $q$ of the
embedded quotient, and let $n$ be its number of original $3$--points. We choose
a small fixed closed ball about $q$, contained in $\Omega$, containing no other
quotient vertex and meeting no nonincident quotient edge, with radius
smaller than the length of every incident positive--length segment. Such a
ball exists because the quotient is an embedded finite graph. On each
incident curve, parametrized $C^1$ convergence makes its intersection with
the boundary circle unique and transverse for all large $t$: on a fixed
parameter neighborhood of the limiting crossing, the radial derivative
is bounded below, and the remaining portions are separated from the circle.
Uniform convergence places the curves of the contracted component inside
the ball and excludes both nonincident curves and the parts of incident
curves beyond a fixed parameter neighborhood of the limiting crossing.
The unique transverse crossing on each incident curve therefore cuts out
a tree with these $n$ $3$--points and $n+2$ truncated arms. Its limiting outward directions are distinct, since two
incident positive segments with the same direction would overlap,
contrary to embeddedness.

The turning argument in \cite[Lemma~3.4]{BMN1} applies to this truncated tree.
Indeed, the boundary crossings become radial and all smooth turning errors
tend to zero by formula~\eqref{v5:total-turn-decay}. The cyclic order of the labeled arms is fixed for all sufficiently large
$t$. If $m_a$ is the number of $3$--points on the boundary path between its
$a$--th and $(a+1)$--st consecutive arms, then
\[
 \Delta\theta_a=(3-m_a)\frac\pi3>0\,,
 \qquad \sum_a m_a=3n\,.
\]
Hence every $m_a\leqslant2$. When $n\geqslant2$, the two end--points of the
$3$--point subtree give at least two values $m_a=1$, exactly as in
\cite[Corollary~3.5]{BMN1}, and consequently
$3n\leqslant2(n+2)-2$, so $n\leqslant2$. For $n=1$ the vertex is an uncontracted regular $3$--point. A
nontrivial collapsed component has $n=2$ and consists of one curve; the gap
sequence is then
$2\pi/3,\pi/3,2\pi/3,\pi/3$, giving a standard cross.

Now we consider a contracted component containing a fixed end--point $P$ and
$k\geqslant1$ original $3$--points. It has $k+1$ positive--length outgoing
curves. Their directions $v_1,\ldots,v_{k+1}$ lie in the pointed tangent
sector of the convex polygon spanned by the prescribed end--points at $P$.
This sector has opening strictly less than $\pi$. Since the directions
belong to one hexagonal frame, their angular span is at most $2\pi/3$.
For the unit bisector $b$ of the smallest sector containing these directions,
we therefore have
$\langle b\,\vert\,v_i\rangle\geqslant1/2$ for every $i$. We sum the virtual Herring
conditions over the $k$ $3$--points. The internal directions cancel and give
\[
 u+\sum_{i=1}^{k+1}v_i=0\,,
 \qquad |u|=1\,,
 \qquad
 \frac{k+1}{2}\leqslant-\langle b\,\vert\,u\rangle\leqslant1\,,
\]
where $u$ is the virtual direction on the collapsed curve incident to $P$,
pointing toward $P$. Hence $k=1$. The component consists of that boundary
curve alone, and the two surviving directions make angle $2\pi/3$ by the
same Herring identity. Components of zero curves are therefore all single
curves; distinct such components are disjoint, proving the assertion.
\end{proof}

\begin{oss}
Corollaries~\ref{v5:limit-embedded} and~\ref{v5:limit-degeneracies} answer the
second and third questions of \cite[Open Problem~13.8]{mannovplusch} for trees
with fixed end--points in a strictly convex domain. The degeneracy
classification concerns the infinite--time limit on the last regular
interval, where $H=m$ gives the virtual unit directions on collapsed curves.
\end{oss}

\section{Existence, uniqueness and the boundary obstruction}\label{v5:continuation}

Theorem~\ref{v15:thmC} supplies the unique standard restart, and
Theorem~\ref{v3:thmI} gives a last regular interval. The length--excess
estimate then describes the limit if that interval is infinite.

\begin{proof}[Proof of Theorem~\ref{v3:corJ}]
We run the ordinary regular flow from $\SS_0$ to its maximal time by the
standard existence and geometric uniqueness theorems for regular networks
\cite[Section~5]{mannovplusch}, \cite[Theorem~3.20]{GoMePl}. On every finite
initial interval the flow satisfies hypothesis~\ref{hyp:HU} by convexity
and the maximum principle. At the finite right endpoint of any maximal
regular interval, we apply \cite[Corollary~1.1]{BMN1} to the flow starting
at a time strictly inside that interval. This bounds curvature up to the
right endpoint. The continuation criterion
\cite[Theorem~5.7 and Proposition~6.6]{mannovplusch} and
Proposition~\ref{v15:sing} give a trace in which at least one curve has
collapsed. If all collapses are interior, their points are standard
crosses, each formed by the collapse of one curve. The collapsing curves
are disjoint, so there are at most $\lfloor M/2\rfloor$ events at that time.
Theorem~\ref{v15:thmC} supplies the unique admissible restart from the
$C^2$ trace. We extend the new regular flow to its ordinary maximal time
and repeat.

If the procedure generated infinitely many singular times, they would
be locally finite below their supremum by construction, and the resulting
extended flow would contradict Theorem~\ref{v3:thmI}. The iteration therefore
produces a last regular interval, ending either at infinity or at a
finite boundary--curve collapse. This is a maximal extension among the
flows of Definition~\ref{v15:ext}.

To compare two maximal extended flows, ordinary geometric uniqueness,
in the sense of~\cite[Definition~3.1]{mannovplusch}, first gives equality
up to the earlier right endpoint of their first regular intervals.
If one has an interior event at that time and the other continues
regularly through it, the two identical incoming networks would have a
regular trace and a cross trace at the same time, a contradiction.
Neither maximal flow may stop at a singular time at which every
collapse is interior, by
Theorem~\ref{v15:thmC}.
At a common singular time with only interior collapses, the traces
coincide and the same theorem makes the two flow outs identical on a
positive interval. Ordinary uniqueness extends this equality up to the
earlier right endpoint of their next regular intervals. We argue by
induction over the finitely many singular times. If one maximal flow had
an earlier finite terminal time after this comparison, its trace would
exhibit a boundary--curve collapse.
The other flow could neither be regular there nor make an allowed
interior transition at that time, since its incoming networks coincide
with those of the first flow. Thus the maximal times agree, as do the
flows on their common domain, including the singular traces by
continuity. The identical argument on the overlap shows that any
nonmaximal extended flow is a restriction of this maximal one. All these assertions are geometric. They identify flows up to reparametrization.

If $T^*=+\infty$, we take a positive time strictly inside the last regular
interval. Theorem~\ref{v32:conv} started there supplies exponential convergence
and uniqueness of the minimizing placement. Corollary~\ref{v5:limit-embedded}
proves embeddedness and multiplicity one of the contracted limit, and
Corollary~\ref{v5:limit-degeneracies} classifies its collapsed curves.
If all limiting curve lengths are positive, this is a regular embedded
tree, so the smooth convergence theorem \cite[Theorem~13.11]{mannovplusch}
applies.
\end{proof}

\begin{oss}
For absence of a finite--time boundary collapse it suffices that, for
every finite $H$, the lengths of the boundary curves at regular times
$t<\min(H,T^*)$ have a uniform positive lower bound depending on $H$.
This is not required for finiteness or for uniqueness up to $T^*$.
Theorem~\ref{v3:corJ} concerns the continuation rule in
Definition~\ref{v15:ext}. It requires neither transversality nor
separation in time of distinct interior events. It stops at the first
boundary collision.
\end{oss}

\begin{oss}\label{v4:gluing}
A locally connected gluing extension is covered by the
comparison as soon as its restarts are weak tree continuations and the
pairing switches at tangential crosses. For the latter requirement one
can also use the length test in Corollary~\ref{vnew:compare}. In
particular one need not verify convergence of all derivatives of a
glued solution on the expander scale. For a maximal standard flow a
positive lower bound on terminal lengths on every finite horizon implies
global existence by Theorem~\ref{v3:corJ}, and the number of transitions
is finite. Theorem~\ref{vnew:bounce} explains the role of the selection
rule in this statement.
\end{oss}

\begin{oss}\label{v3:boundarylength}
We fix the end--points and let $m_\partial$ be the infimum of the sum of chord lengths, over all labeled
trivalent tree topologies with $M$ $3$--points and all placements of their $3$--points for which at
least one $3$--point incident to an end--point is placed at that end--point. If an evolving regular tree has a
boundary curve of length $a$, we move its incident $3$--point to that end--point in the straight placement
determined by its current vertices. Its displacement is at most $a$, and the other two chords
increase by at most $a$ each, while the chord of the boundary curve disappears. More precisely, writing $d$ for
the original length of this chord, the other chords increase by at most $2d$ and this
chord decreases by $d$, so $m_\partial\leqslant L(t)+d\leqslant L(t)+a$. Consequently, if
$L(0)<m_\partial$, every boundary curve satisfies $a\geqslant m_\partial-L(0)>0$ at every regular
time. Theorem~\ref{v3:corJ} then gives global existence.
\end{oss}

\subsection{A boundary--collapse example}

The same end--points can support a full Steiner minimal tree and a
standard extended flow that ends in a finite boundary collision.

\begin{proposizione}\label{v3:boundaryexample}
There are four points in strictly convex position whose Steiner minimal
tree has two regular $3$--points, and a smooth embedded regular
initial tree on the same points which admits no global evolution by
standard transitions.
\end{proposizione}
\begin{proof}
We set $A=(0,0)$, $B=(-3,4)$, $S=(1,0)$, $c=4\sqrt3-5/2$ and $d=1/2$.
The remaining terminals are
\[
 C=S+c(1/2,\sqrt3/2)\,,\qquad D=S+d(1/2,-\sqrt3/2)\,.
\]
The four points $A,B,C,D$ form a strictly convex quadrilateral in this
cyclic order, as is seen by taking successive oriented determinants.
A smooth strictly convex container through the four vertices can be constructed as follows. For
each vertex $P$, we choose an inward unit vector $v_P$ making a positive scalar product with every
nonzero vector in the tangent cone of the polygon at $P$. For a sufficiently large $R$, the
functions $h_P(x)=|x-P|^2-2R\langle x-P\,\vert\,v_P\rangle$ are strictly negative on the polygon except at
the corresponding vertex, where $h_P(P)=0$. The maximum of these functions agrees with $h_P$ in a
neighborhood of $P$. We subtract $|x|^2$, mollify the resulting maximum of affine functions by a
compactly supported smooth even kernel of sufficiently small radius, and add $|x|^2$ back. The
result is smooth, strongly convex, unchanged near each vertex, and strictly negative on the rest
of the polygon. Its negative sublevel set is a bounded smooth strictly convex domain containing
the polygon except for the four vertices on its boundary.

For the pairing $AB\mid CD$ we consider the sum of the five chord lengths as a convex function of the two $3$--point positions $J,K$,
\[
 \Phi(J,K)=\lvert J-A\rvert+\lvert J-B\rvert+
 \lvert J-K\rvert+\lvert K-C\rvert+\lvert K-D\rvert \,.
\]
Its unique minimizer is $(A,S)$. Indeed, we write
$e_{PQ}=(Q-P)/\lvert Q-P\rvert$. The three directions from $S$ toward
$A,C,D$ are balanced, and
$\lvert e_{AB}+e_{AS}\rvert=\lvert(2/5,4/5)\rvert=2/\sqrt5<1$.
At $(A,S)$ the four nonzero summands of $\Phi$ have total $K$--gradient
zero and total $J$--gradient $-e_{AB}-e_{AS}$. Their supporting--plane
inequalities give
\[
 \Phi(J,K)\geqslant m+(1-2/\sqrt5)\lvert J-A\rvert\,,
 \qquad m=\Phi(A,S)=4+4\sqrt3 \,.
\]
A minimizer therefore has $J=A$. The distance sum to the three
noncollinear points $A,C,D$ is strictly convex, forcing $K=S$.

For the pairing $AD\mid BC$ we take the $3$--points
\[
 X=(1/4,1/(4\sqrt3))\,,\qquad
 Y=(1/4,4-13/(4\sqrt3))\,.
\]
The five curves have positive lengths. To compute their sum, we take the
outward unit vectors of the four boundary curves at $A,D,B,C$,
respectively
\[
 (-\sqrt3/2,-1/2)\,,\quad(\sqrt3/2,-1/2)\,,\quad
 (-\sqrt3/2,1/2)\,,\quad(\sqrt3/2,1/2)\,.
\]
The inner curve is vertical. The sum of the five lengths is the sum
of the scalar products of the four displayed vectors with their
respective terminals, by cancellation at $X,Y$. Substitution gives
$8+3\sqrt3/2<4+4\sqrt3=m$. The three outgoing directions at $X$ have angles
$90^\circ,210^\circ,330^\circ$, and those at $Y$ have angles
$270^\circ,150^\circ,30^\circ$. The Herring condition thus minimizes
the convex sum of the five lengths. Equality in the supporting
inequalities fixes each boundary curve direction, and the two lines
from each pair of terminals fix their $3$--point, so this minimizer is unique.
For the remaining pairing $AC\mid BD$, two edge--disjoint paths give
the lower bound $d_*=\lvert C-A\rvert+\lvert D-B\rvert$. If $Z$ is the
intersection of the diagonals, $d_*=\Phi(Z,Z)>m$ by uniqueness of the
minimizer $(A,S)$. These three comparisons include all degenerate
Steiner competitors. A Steiner minimal tree can be represented by a
binary tree with four labeled end--points allowing zero--length edges. We insert
a zero--length pendant edge at every terminal of higher degree, suppress
unlabeled vertices of degree two, and resolve higher--degree vertices
with zero--length edges. Straightening each edge decreases its length or
leaves it fixed. Hence the displayed $AD\mid BC$ tree is the Steiner
minimal tree of the four terminals.

There are smooth embedded regular trees of the $AB\mid CD$ topology
with lengths arbitrarily close to $m$. In orthonormal coordinates at
$A$ along the interior bisector of $\angle BAS$, the two surviving rays
are $y=\pm kx$, where $k=\tan(\angle BAS/2)>\sqrt3$. We insert the
$3$--point $(\varepsilon,0)$ and connect it to $A$ along the bisector.
For $x\geqslant\varepsilon$ we replace the initial portions of the rays by the
two graphs
\[
 y=\pm\big((1-\rchi_\varepsilon(x))\sqrt3(x-\varepsilon)
                     +\rchi_\varepsilon(x)kx\big)\,,
\]
where $\rchi_\varepsilon(x)=\rchi(x/\varepsilon)$ for a smooth cutoff
$0\leqslant\rchi\leqslant1$ equal to zero on $(-\infty,2]$ and one on $[3,+\infty)$.
The graphs meet the new $3$--point at $120^\circ$, lie inside the old wedge
and coincide with the two old segments for $x\geqslant3\varepsilon$. The
modified portions have length $O(\varepsilon)$, and each incident arc
is straight near every $3$--point and fixed end--point. We choose one such
tree with $L(0)<d_*$.

As long as this flow is regular, its middle length $\ell$ satisfies
$L(t)+\ell(t)\geqslant d_*$ by summing the paths $AC$ and $BD$, both of which
traverse the middle curve. Length dissipation therefore gives
$\ell(t)\geqslant d_*-L(0)>0$, excluding a first standard transition.
A global extended flow would therefore be regular for all finite times.
Theorem~\ref{v32:conv} would force convergence to the unique minimizing
placement $(A,S)$ for $AB\mid CD$. At $A$ the two surviving outward unit
directions would be $e_{AB}$ and $e_{AS}$. Their sum has norm $2/\sqrt5<1$,
whereas Corollary~\ref{v5:limit-degeneracies} requires the angle $2\pi/3$ at
the end--point of a contracted boundary curve, for which the sum has norm one.
This contradiction rules out a global flow. By Theorem~\ref{v3:corJ}, the
maximal flow ends in a finite--time boundary--curve collapse. At the affected
fixed end--point the two surviving curves meet at $120^\circ$ by the
bounded--curvature boundary--collapse description \cite[Proposition~10.11]{mannovplusch}.
\end{proof}

\subsection{The polygon angle criterion}\label{vnew:polygon-sec}

A trivalent plane type is \emph{compatible with the end--point order}
if its induced cyclic order of labeled leaves agrees with the prescribed
cyclic order. We characterize the end--points protected against finite
collapse and treat the equality case by a supporting line argument.

\begin{Teorema}[Protection and prescribed boundary collapse]\label{vnew:polygon}
Let $P^1,\dots,P^n$, $n\geqslant3$, be in strictly convex position in
cyclic order, let $\Pi$ be their closed convex hull, and let $P$ be one of
the end--points.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the setting of Theorem~\ref{v3:corJ}, if a regular slice lies in a
closed sector with vertex $P$ and opening at most $2\pi/3$, the boundary
curve at $P$ cannot collapse at a later finite time. In particular this
holds for all compatible data in $\Pi$ if the polygon angle at $P$ is
at most $2\pi/3$.
\item If the polygon angle at $P$ exceeds $2\pi/3$, then for each
compatible trivalent plane type there are smooth compatible trees in
$\Pi$, with boundary curve at $P$ a straight segment of length $\eps$,
whose first singular time $T_\eps$ satisfies
\[
 c\eps^2\leqslant T_\eps\leqslant C\eps^2\,.
\]
Only the curve at $P$ collapses at $T_\eps$. The constants $c,C>0$ are
independent of sufficiently small $\eps>0$. If instead the trees are
allowed throughout a prescribed smooth bounded strictly convex container
with the end--points on its boundary, the same construction works for every
$P$, with only the end--points on the boundary of the container.
\end{enumerate}
Consequently, a specified end--point admits a first finite boundary collapse
for some compatible datum in $\Pi$ exactly when its polygon angle exceeds
$2\pi/3$. Global existence of the standard extended flow for every
compatible initial tree in $\Pi$ is equivalent to all polygon angles
being at most $2\pi/3$. This condition requires $n\leqslant6$.
\end{Teorema}

\begin{proof}
\emph{Protection.}
Convex hull confinement by Lemma~\ref{v17:hull}, applied from the specified
slice, preserves the sector through all interior restarts. At a finite
collapse the two surviving tangents at $P$ would make an angle of
$2\pi/3$ by Proposition~\ref{v15:sing}. This is impossible in a narrower
sector. At equality it suffices to exclude a tangent along one of the
two sector rays.

We take coordinates with that ray the positive $x$--axis from $P$ and $y$
the inward distance to its supporting line. At most one other end--point is on
the line, by strict convexity of the container. We take $d$ to be its distance
from $P$ if there is such an end--point and any positive number otherwise.
A $3$--point on the line would have all three outward $y$--derivatives
nonnegative, and the Herring condition would force them all to be zero.
Thus $y$ is strictly positive at all $3$--points. At a regular time $t_0$
strictly after the specified slice in the same regular interval,
the strong maximum principle gives $y>0$ on the open curves. The boundary
Hopf lemma gives strictly positive inward arclength derivative at every
end--point on the line. Thus, for some $a_0>0$, on the part of $\SS_{t_0}$
in $0\leqslant x\leqslant d$ we have
\[
 y\geqslant a_0\sin(\pi x/d)\,.
\]
Indeed at the two possible zeros $x=0,d$ on the supporting line, $y$
grows at least linearly with arclength from the end--point, whereas the sine
is bounded above by a constant times that arclength. Away from the zeros,
we use compactness and strict positivity of $y$.

We put $q=\pi/d$, $a(t)=a_0 e^{-q^2(t-t_0)}$, and $F=y-a(t)\sin(qx)$.
With $s$ the arclength and $\lambda$ the tangential velocity, on the
slab we have
\[
 (\partial_t-\partial_s^2-\lambda\partial_s)F
 =a(t)q^2\sin(qx)(1-x_s^2)\geqslant0\,.
\]
Here $x$ and $y$ solve the affine heat equation on a moving curve and
$|x_s|\leqslant1$. At a $3$--point the three outgoing derivatives of $F$
sum to zero and cannot all vanish since its ambient gradient has
$y$--component one. A negative spatial minimum therefore cannot occur
at a $3$--point, and the slab boundaries and fixed end--points have nonnegative
values. Comparison preserves $F\geqslant0$ on each regular interval. To
pass through a restart, we extend the sine by zero outside the slab and
use the Hausdorff trace on both sides. The negative part of $F$ at a
regular time just after the restart tends uniformly to zero as that
time decreases to the transition time, and comparison from those
regular times gives $F\geqslant0$ on the outgoing interval. There are
finitely many transitions by Theorem~\ref{v3:thmI}. The inequality also
holds on any finite
terminal trace, where $a(T)>0$ excludes a tangent along the positive
$x$--axis at $P$.

\emph{Construction of the initial tree.}
In the polygon choose two unit directions $e_1,e_2$ strictly inside the
sector at $P$, in boundary order and with separation
$2\pi/3<\varphi<\pi$. In the container version we choose them in the open
inward tangent half--plane at $P$. The directions to all other end--points
belong to that half--plane. A sufficiently short truncation of any closed
angular interval in this open half--plane lies in the container apart
from $P$, by smoothness of its boundary at $P$.

We contract the edge of the abstract tree at $P$ and draw the resulting tree
with two straight germs at $P$ in the chosen directions. For this, we use
polar coordinates about $P$ and assign strictly ordered auxiliary angles
to the other end--points in the interior of the allowed angular interval. Each
branch of the rooted plane tree contains a consecutive block of end--points.
We give the block the mean of its auxiliary angles. In a short initial
annulus we interpolate the two germ angles to the means of their blocks.
In each successive annulus, we take the two daughter arcs of each
branching block at that level from their common angle at the inner radius
to their two block means at the outer radius, with angles linear in the
radius. We carry singleton blocks radially. Distinct blocks occupy disjoint
ordered intervals of angles, and daughters of the same block leave their
common point with different tangent directions. Once only singleton
blocks remain, we interpolate their angles to the true end--point directions in
a last annulus and then follow radial segments to the end--points. We use a
smooth cutoff constant near the two ends of this last annulus so that
even the extreme arcs can run smoothly along polygon sides. All annuli
lie inside a sufficiently small sector neighborhood of $P$. The final
radial segments lie in $\Pi$.

The remaining corners and $3$--points are in the interior of the allowed
region. In disjoint small balls about them, the incident arcs have
strictly ordered polar angles $a_j(r)$ about the ball center for small
$r>0$. We interpolate these angular functions to fixed angles $b_j$ near
the center, preserving their cyclic order by convex interpolation of
the angle lifts. We take the $b_j$ equally spaced at a $3$--point and opposite
at a corner. This gives a fixed smooth drawing, with straight collars
at the end--points and with balanced straight collars at the interior $3$--points.

In coordinates centered at $P$ with positive $x$--axis the bisector of
$e_1,e_2$, the two germs are $y=\pm kx$, where $k=\tan(\varphi/2)>\sqrt3$.
We insert $J=(\eps,0)$ and the segment $PJ$. On the arms we use the insertion
from Proposition~\ref{v3:boundaryexample}. In these coordinates the new
graphs are $y=\pm\eps g(x/\eps)$ for $x\geqslant\eps$, where
\[
 g(u)=(1-\rchi(u))\sqrt3(u-1)+\rchi(u)ku
\]
and $\rchi$ is a smooth cutoff with values in $[0,1]$, zero for $u\leqslant2$
and one for $u\geqslant3$. The insertion is confined to a ball of radius
$O(\eps)$, remains between the two rays, and has the prescribed Herring
angles at $J$. Every vertex has straight collars, giving compatibility
as in Subsection~\ref{v14:setup}. In the polygon case the smooth strictly
convex container in the proof of Proposition~\ref{v3:boundaryexample}
applies to any number of vertices. We fix it independently of $\eps$.

\emph{Confinement on the first regular interval.}
We choose pairwise disjoint closed balls about $P$ and the fixed interior
$3$--points of the drawing. The radius $r$ at $P$ is small enough that
$\overline B_{4r}(P)$ meets only the two straight germs of the drawing
and misses the other balls and end--points. Each closed ball about an
interior $3$--point misses every nonincident arc and every end--point.
Its circle meets the drawing only in the interiors of the straight
collars of its incident arcs. Such radii exist by embeddedness and
compactness of the finitely many arcs. We write $S$ for the union of the
circles. The insertion stays strictly inside the circle about $P$ for
small $\eps$, so the drawing on a fixed neighborhood of $S$ is independent
of $\eps$. By compactness and separation of the straight spokes there
are $b,d_*>0$, independent of small $\eps$, such that
$\dist(S,\{P^1,\dots,P^n\})\geqslant d_*$ and $B_b(z)\cap\SS_0$ is
contained in a single straight segment or is empty for every $z\in S$.
Let $L_*$ be a uniform upper bound for the initial lengths. By monotonicity
at $(z,t)$ and the fixed end--point errors of~\cite[Lemma~2.3]{BMN1},
a $3$--point at $z\in S$ at a regular time $t$ would satisfy
\[
 \tfrac32\leqslant 1+\frac{L_*}{\sqrt{4\pi t}}e^{-b^2/(4t)}
            +\frac n2\operatorname{erfc}\Bigl(\frac{d_*}{2\sqrt t}\Bigr)\,.
\]
The right hand side tends to one as $t\downarrow0$, so no $3$--point can
cross these circles before a common $t_*>0$ on the first regular interval.
The closed balls are positively separated from one another and from the
end--points outside them. Thus, while the $3$--points stay in their balls,
the chords of all curves other than $PJ$ have a uniform positive lower bound.

\emph{Upper time bound.}
We choose a smooth cutoff $0\leqslant\eta\leqslant1$ equal to one on
$B_{2r}(P)$ and supported in $B_{3r}(P)$, and put $\psi=\eta^2$. We orient
the three curves incident to the moving $3$--point $J(t)$ away from it and
assign the two arms their constant vectors $w_j=e_j$ for $j=1,2$ and
the boundary curve the vector $w_0=-e_1-e_2$. We set
\[
 E=\sum_{j=0}^2\int_j\psi(1-\langle w_j\,\vert\,\tau_j\rangle)\,\dd s\,,\qquad
 K=\sum_{j=0}^2\int_j\psi |k_j|^2\,\dd s\,.
\]
We have $|w_0|=\rho=2\cos(\varphi/2)<1$, so $E>0$ while the boundary
curve has positive length. Initially the arm integrands vanish on the
unchanged rays in the support of $\psi$, giving $E(0)\leqslant A\eps$
with $A$ fixed.

For an oriented curve of velocity $V=\underline k+\lambda\tau$, we differentiate
$\int\psi\,\dd s-\int\psi \langle w\,\vert\,\dd X\rangle$ and integrate by parts in the
second term. The boundary term is $[\psi\langle\tau-w\,\vert\,V\rangle]$ and the bulk
term is
\[
 -\psi |k|^2+(1-\langle w\,\vert\,\tau\rangle)\langle\nabla\psi\,\vert\,\underline k\rangle
       +\langle\nabla\psi\,\vert\,\tau\rangle\langle w\,\vert\,\underline k\rangle\,.
\]
At $J(t)$ the boundary terms sum to zero by Herring balance and
$\sum_jw_j=0$. The other ends are fixed or outside the support of $\psi$.
Using $|\nabla\psi|\leqslant2\eta\|\nabla\eta\|_\infty$ and length
dissipation gives $E'\leqslant-K/2+B$ for a fixed $B\geqslant0$.

At $J(t)$ we have $|\tau_1+\tau_2|=1$, so at least one of the two arms
satisfies $|\tau_j(0)-e_j|\geqslant\beta=(1-\rho)/2$. Its first $r$ units
of arclength are in $B_{2r}(P)$, where
$|\tau_j(s)-\tau_j(0)|\leqslant\sqrt{sK}$. With
$1-\langle e_j\,\vert\,\tau_j\rangle=|e_j-\tau_j|^2/2$ this gives
\[
 E\geqslant\frac{\beta^2}{8}\min\bigg\{r,\frac{\beta^2}{4K}\bigg\}\,.
\]
The bound is interpreted using $r$ if $K=0$. For $E<\beta^2r/8$ it gives
$EK\geqslant q_0=\beta^4/32$. If also $BE<q_0/4$, then
$(E^2)'\leqslant-q_0/2$. For sufficiently small $\eps$ both conditions
hold initially and persist on the first regular interval for $t<t_*$.
Since $2A^2\eps^2/q_0<t_*$, positivity of $E$ forces
$T_\eps\leqslant2A^2\eps^2/q_0$. The continuation argument in
Theorem~\ref{v3:corJ} gives at least one collapsing curve at the finite
end of the first regular interval. The chord bounds exclude every curve
except $PJ$.

\emph{Lower time bound.}
The initial Gaussian integrals, for arbitrary centers and variances, are
uniformly bounded by a constant $\Lambda_*$. Each fixed smooth arc of
the drawing has a finite graph cover of bounded slopes. In the modified
region the slopes are bounded by $\|g'\|_\infty$ or the curve is straight.
Projection onto the base line of a graph of slope at most $D$ gives a
Gaussian bound $\sqrt{1+D^2}$. The part inside $B_\eps(P)$ is the straight
stem and contributes at most $1/2$ to the Gaussian with center $P$ and
variance parameter $T_\eps$. On the complement, splitting off half of
the Gaussian exponential and using the bound at parameter $2T_\eps$
gives
\[
 \Phi_{P,T_\eps}(0)\leqslant
 \tfrac12+\sqrt2\Lambda_*e^{-\eps^2/(8T_\eps)}\,.
\]
We may start the reflected double of Lemma~\ref{v17:refl} at any
positive regular time before $T_\eps$. Its Gaussian density at
$(P,T_\eps)$ is independent of the starting time because the doubles
coincide near $T_\eps$. The collapsing $3$--point and its reflection
both approach $P$, so Lemma~\ref{v3:lem:count} gives density at least two
for the double. The centered Gaussian integral of the double is twice
that of the original flow, which therefore has density at least one.
We apply the original flow's monotonicity formula~\cite[Lemma~2.3]{BMN1}
from time zero with pole $(P,T_\eps)$ and let the upper time increase to
$T_\eps$. The boundary term at $P$ is zero. With
$d_P=\min_{P^i\ne P}|P^i-P|$, the sum of the other end--point errors is at
most $\tfrac{n-1}{2}\operatorname{erfc}(d_P/(2\sqrt{T_\eps}))$. Hence
\[
 1\leqslant\tfrac12+\sqrt2\Lambda_*e^{-\eps^2/(8T_\eps)}
      +\tfrac{n-1}{2}\operatorname{erfc}\Bigl(\frac{d_P}{2\sqrt{T_\eps}}\Bigr)\,.
\]
This excludes $T_\eps<c\eps^2$ for a fixed sufficiently small $c>0$ and
all sufficiently small $\eps$.

The global assertion now follows from Theorem~\ref{v3:corJ}: if all
end--points are protected the extended flow is global, and an angle exceeding
$2\pi/3$ permits data with a finite terminal collision. Finally the sum
of the polygon angles is $(n-2)\pi$, giving $n\leqslant6$.
\end{proof}

\section{Open problems and scope of the continuation theory}\label{v3:open}

Theorems~\ref{v15:thmC} and~\ref{v3:corJ} separate the choice of a
continuation at a tangential cross from the question of accumulation of
standard transitions. Several issues remain.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Boundary collisions.}
Theorem~\ref{vnew:polygon} gives the sharp protection criterion in the
polygon of the end--points. For an individual tree outside that polygon,
one would like conditions predicting which boundary curve reaches its
end--point, if any. At such a collision one must specify the allowed
incidences and the angle conditions before asking about existence and
uniqueness beyond the collision.
\item \textbf{Tangential contacts.}
The condition $v_{\rm in}=0$ is necessary for retaining the wide
pairing. The proof of Proposition~\ref{vnew:odd} gives an additional
necessary sign condition without reflection symmetry under the
even--order trace expansion and slope bounds stated there. A negative
coefficient rules out the wide pairing. The test leaves existence and
uniqueness open for nonnegative coefficients. The examples of
Subsection~\ref{vnew:tangency} concern symmetric trees. Which traces
admit a continuation retaining the wide pairing, and when is that
continuation unique? Transversality of all interior collisions and
separation of their times for generic initial data remain open.
Corollary~\ref{vnew:threshold-generic} gives a genericity result for
the strict length thresholds as the end--point positions vary.
Smoothness of the trace beyond $C^2$ is also open
(see~\cite[Remark~10.27]{mannovplusch}).
\item \textbf{Quantitative finiteness.}
Appendix~\ref{v2:finite} bounds selected collision times under strict
threshold inequalities. At criticality even an exact initial length
can allow arbitrarily late first collisions. Can one give a quantitative
bound on the number of standard transition times in terms of the initial
geometry and the number $M$ of $3$--points? If $N_{\mathrm{time}}$ counts
standard transition times and $N_{\mathrm{events}}$ counts the
space--time events at those times, Theorem~\ref{v3:thmI} gives
$N_{\mathrm{time}}\leqslant N_{\mathrm{events}}\leqslant
\lfloor M/2\rfloor N_{\mathrm{time}}$. For $M=1$ both counts are zero.
The strict loss used in the finiteness argument has no established
uniform lower bound.
\item \textbf{Beyond trees.} The directed--tree classification, the forest identity $n_1=n_3+2c$,
the continuous tangent--angle lift for calibration, and the quotient--tree
connectivity argument in Proposition~\ref{v5:embedding} all use
the absence of cycles. The examples of \cite{BMNloops} show that unrestricted
multiplicity one fails for networks with cycles. Identifying useful restricted classes of such
networks and their possible continuation theories remains open.
\end{enumerate}

\appendix

\section{Quantitative estimates for collision times}\label{v2:finite}

Theorem~\ref{v3:thmI} gives finiteness for any number of $3$--points. We
first bound selected collision times by quantities computed from the
end--points and the initial length. For two $3$--points, the diagonal
geometry gives a sharper threshold and a logarithmic estimate near the
critical angle.

\subsection{Collision thresholds and time bounds for fixed end--points}\label{vnew:thresholds-sec}

We work in the setting of Theorem~\ref{v3:corJ}, fix the labeled end--points, and
write $\mathcal T$ for the finite set of compatible trivalent plane types.
We make the same selection for every type, choosing either all curves or,
when $M\geqslant2$, the interior curves alone. A \emph{selected collision time}
is any standard transition time, together with the finite terminal boundary
collision time when all curves are selected. Several simultaneous
collapses contribute one time. A terminal boundary collision with
simultaneous interior collapses is included only when all curves
are selected.

For $T\in\mathcal T$ we use the unit reference directions of
Definition~\ref{v32:ref} and write $F_T$ for the sum of chord lengths and
$H_T$ for the Maxwell length. We orient each curve $f$ and use the notation
$d_f(x)=x_{f^+}-x_{f^-}$ for its chord in a placement $x$. In complex
coordinates $\sum_f\overline{u_f}d_f(x)=Z_T$, where
$Z_T=\sum_r\overline{n_r}P^r$ and $H_T=|Z_T|$. This follows by cancellation
at the $3$--points as in Lemma~\ref{v32:refprop}. In particular $\sum_r n_r=0$.

For each selected curve $e$ we define two sums as follows. If $e$ is interior,
we contract it in the abstract tree. The four reference directions at the
new vertex form two opposite pairs by the $120^\circ$ rule at the original
$3$--points. We separate that vertex into two bivalent vertices according to
the opposite pairs. The resulting two trees have disjoint nonempty end--point
sets $A,B$. We put $Z_I=\sum_{r\in I}\overline{n_r}P^r$ for $I=A,B$. If $e$ is
an boundary curve ending at $P^p$, we delete it, and treat each remaining branch
at its $3$--point as rooted at a copy of $P^p$. Their original end--point sets are
$A,B$. In this case we put
$Z_I=\sum_{r\in I}\overline{n_r}(P^r-P^p)$. In both cases
$Z_A+Z_B=Z_T$. We set
\begin{equation}\label{vnew:threshold}
 D_{T,e}=|Z_A|+|Z_B|\,,\qquad D_T=\min_e D_{T,e}\,,\qquad
 d_{T,e}^{\rm ch}=\min_{x:d_e(x)=0}F_T(x)\,.
\end{equation}
The values are independent of the common reference rotation. The constrained
minimum exists by continuity and coercivity of $F_T$.

\begin{lem}\label{vnew:leaf-threshold}
For each selected curve $e$, $d_{T,e}^{\rm ch}\geqslant D_{T,e}\geqslant H_T$.
A regular slice of type $T$ and length $L$ has
$\ell_e\geqslant d_{T,e}^{\rm ch}-L\geqslant D_{T,e}-L$. At any selected
collision time with incoming type $T$, the incoming length is at least
$D_T$ and at least $\min_e d_{T,e}^{\rm ch}$.
\end{lem}

\begin{proof}
If the two end--points of $e$ coincide, we apply the complex identity separately
on the two split trees. The reference directions balance at a new bivalent
vertex in the interior case. In the boundary case a new fixed vertex at
$P^p$ contributes zero in the translated coordinates. Every other free
vertex contribution cancels, even when other chords also vanish. Thus
$F_T(x)\geqslant|Z_A|+|Z_B|\geqslant|Z_T|$. For a regular slice, we move one
incident $3$--point to the other end--point of $e$, keeping the remaining
vertices fixed. The chord of $e$ disappears and the two other incident
chords increase by at most $|d_e(x)|$ each. Hence
$d_{T,e}^{\rm ch}\leqslant F_T(x)+|d_e(x)|\leqslant L+\ell_e$. The incoming
threshold follows by taking the limit along a collapsing curve.
\end{proof}

We record a metric quantity computed from the end--points. We choose the reference
directions $w_e$ rotated to maximize the Maxwell projection. For displacements
of the $3$--points, extended by zero at the end--points, let
$(Aq)_e=\langle w_e^\perp\,\vert\,q_{e^+}-q_{e^-}\rangle$, where $w_e^\perp$ is the
counterclockwise unit normal. We set $c_T=1/\min_{|q|=1}|Aq|$.

\begin{lem}\label{vnew:fixed-gap}
There is a unique placement $y$ for which every chord is parallel to $w_e$,
with signed length $s_e=\langle w_e\,\vert\,d_e(y)\rangle$. For $\ell>H_T$, we put $z=\ell-H_T$ and
\[
 b_e(\ell)=\max\{s_e,0\}+z+2c_T\sqrt{2\ell z}\,,\qquad
 \Lambda_T(\ell)=\max\!\bigg\{\frac{\pi^2}{\ell^2},\lambda_1(G_{b(\ell)})\bigg\}\,.
\]
A regular slice of type $T$ and length $\ell>H_T$ has $\lambda_1(G)\geqslant\Lambda_T(\ell)$.
\end{lem}

\begin{proof}
The map $A$ is the scalar representation of the orthogonal components map
in Step~2 of Theorem~\ref{v32:conv}, and is injective by that proof. By balance
$\sum_e(Aq)_e=0$. Since there are $2M+1$ curves and $2M$ coordinates, its image
is the entire zero--sum hyperplane. The sum of the perpendicular chord
components of any placement vanishes, being the derivative at a maximizing
rotation of the Maxwell projection. This also holds if $H_T=0$. Solving in
that hyperplane gives $y$ uniquely. On an actual slice of placement $x$,
the nonnegative deficits $\ell_e-\langle w_e\,\vert\,d_e(x)\rangle$ sum to $z$. Also
\[
 |A(x-y)|^2\leqslant
 \sum_e 2|d_e(x)|(|d_e(x)|-\langle w_e\,\vert\,d_e(x)\rangle)\leqslant 2\ell z\,.
\]
Thus $\ell_e\leqslant s_e+2|x-y|+z\leqslant b_e(\ell)$. Lengthening an edge
can only decrease the gap \cite[Corollary~3.12]{BKKM-Surgery}. Indeed, we transfer
an eigenfunction by affine rescaling. Its energy decreases and the variance
$\min_{c\in\R}\int_G(f-c)^2\,\dd s$ increases, since the integral increases
for each fixed $c$. The conclusion now follows from
Proposition~\ref{vnew:tree-gap}.
\end{proof}

For positive prescribed edge lengths the gap in Lemma~\ref{vnew:fixed-gap}
can be evaluated by using on each edge the ansatz $a_e\cos(ks)+b_e\sin(ks)$, finding
the least positive frequency where the homogeneous vertex and end--point system
has a nonzero solution, and squaring it. The bound~\eqref{vnew:tree-gap-quant}
also gives an elementary lower estimate for this quantity.

\begin{Teorema}\label{vnew:fixed-times}
For each type $T$, fix a threshold $d_T\geqslant H_T$ that bounds the
incoming length from below at its selected collision times. In
particular one may take $D_T$ or $\min_e d_{T,e}^{\rm ch}$ in
formula~\eqref{vnew:threshold}. We write $L_0=L(0)$ and assume
$d_T>H_T$ for every $T$ with $d_T\leqslant L_0$. For any
selected collision time $t_*$ with incoming length $L_*$,
\begin{align}
 t_* &\leqslant\int_{L_*}^{L_0}
 \frac{\dd\ell}{\min_{T:d_T\leqslant\ell}
   \Lambda_T(\ell)\ell\arccos^2(H_T/\ell)} \label{vnew:fixed-times-spec}\\
 &\leqslant\frac1{\pi^2}\int_{L_*}^{L_0}
     \frac{\ell\,\dd\ell}{\arccos^2(h(\ell)/\ell)}\,,\qquad
       h(\ell)=\max_{T:d_T\leqslant\ell}H_T\,. \label{vnew:fixed-times-angle}
\end{align}
With $\delta=\min_{T:d_T\leqslant L_0}(d_T-H_T)$ and $d_{\min}=\min_T d_T$,
\begin{equation}\label{vnew:fixed-times-cubic}
 t_*\leqslant\frac{L_0^3-L_*^3}{6\pi^2\delta(1+\delta/(6L_0))}
 \leqslant\frac{L_0^3-d_{\min}^3}{6\pi^2\delta(1+\delta/(6L_0))}\,.
\end{equation}
Independently of the strict gap assumption, $L_0\leqslant d_{T_0}$ for the
initial type $T_0$ excludes a first selected collision time.
\end{Teorema}

\begin{proof}
Every regular interval up to $t_*$ ends at a selected collision time,
since an unselected boundary collision would terminate the flow. Hence
$L\geqslant d_T$ on a preceding interval of type $T$ by the incoming
bound and monotonicity. This also proves initial exclusion when
$L_0<d_{T_0}$. Equality would force constant length until the first
selected collision time, so each curve would be straight and every
$3$--point velocity would vanish by its normal projections along two
nonparallel curves. Such a tree is stationary and cannot have a collapse.

On a regular interval of type $T$ we can therefore apply
Theorem~\ref{v32:excess} and Lemma~\ref{vnew:fixed-gap} to obtain
\[
 -L'=K\geqslant\Lambda_T(L)L\arccos^2(H_T/L)\,.
\]
The minimum
in inequality~\eqref{vnew:fixed-times-spec} is positive and its reciprocal is continuous
except possibly at the finitely many thresholds. We integrate with length as
variable, splitting there and also at restarts. The length intervals have
disjoint interiors by monotonicity and continuity through the finitely many
restarts (Lemma~\ref{v15:mono} and Theorem~\ref{v3:thmI}). The lengths at an
end--point are taken by their one--sided limits. This proves
inequality~\eqref{vnew:fixed-times-spec}. Using $\Lambda_T(\ell)\geqslant\pi^2/\ell^2$
gives inequality~\eqref{vnew:fixed-times-angle}. Finally $L-H_T\geqslant\delta$ on the
same intervals. By inequality~\eqref{vnew:angular},
$-(L^3)'=3L^2K\geqslant6\pi^2\delta(1+\delta/(6L_0))$. Integration gives
inequality~\eqref{vnew:fixed-times-cubic}.
\end{proof}

\begin{corollary}\label{vnew:threshold-generic}
We select all curves and suppose $L_0\leqslant B_0$ and $D_T>H_T$ whenever
$D_T\leqslant B_0$. Then every selected collision time, including a
finite terminal boundary collision, satisfies
\begin{align*}
 t_*&\leqslant\frac1{2\pi^2}\int_0^{B_0}
        \max_{T:D_T\leqslant\ell}\frac{\ell^2}{\ell-H_T}\,\dd\ell\\
 &\leqslant\frac{B_0^2}{2\pi^2}\sum_{T:D_T\leqslant B_0}
            \log\frac{B_0-H_T}{D_T-H_T}\,.
\end{align*}
An empty maximum is taken to be zero. Every global flow under these
hypotheses converges smoothly to a nondegenerate tree. The strict gaps hold
simultaneously for all types on an open dense set of labeled end--point positions
of full product arclength measure on the fixed strictly convex boundary.
\end{corollary}

\begin{proof}
On $0\leqslant u<1$, $\arccos^2 u>2(1-u)$, by the strict inequality in the
arcsine estimate used in Theorem~\ref{v32:excess}. Thus the first assertion
follows by bounding the integral in inequality~\eqref{vnew:fixed-times-angle} and enlarging its interval.
Replacing the maximum by a sum and $\ell^2$ by $B_0^2$ gives the logarithmic
bound. The first integral can be evaluated by splitting at the thresholds
and using the largest active $H_T$ on each resulting interval.

On an infinite last regular interval of type $T$, Theorem~\ref{v32:conv} gives
$L\to H_T$. If any curve contracted at infinity, its bound in
Lemma~\ref{vnew:leaf-threshold} would give $D_T\leqslant H_T\leqslant B_0$,
a contradiction. We apply the smooth convergence clause of
Theorem~\ref{v3:corJ}.

For genericity, we fix an open cyclic order class of tuples of distinct end--points.
On each type we choose a fixed reference system for this order, independent of
the positions of the end--points. Equality $D_{T,e}=H_T$ is a closed condition
requiring collinearity of $Z_A$ and $Z_B$. With the other positions fixed,
$Z_B=0$ determines any one end--point of $B$ uniquely. In the boundary case we keep
the pin fixed. For $Z_B\neq0$, we fix all positions except one end--point in $A$.
Collinearity restricts that end--point to a line, meeting the strictly convex
boundary in at most two points. Fubini's theorem and finiteness of the types
and curves show that the union of the exceptional sets has measure zero and
empty interior in every cyclic order class. Their complement is open.
\end{proof}

The branch thresholds in formula~\eqref{vnew:threshold} give direct tests, while the
constrained chord minima can certify strict separation for additional data.

\subsection{The diagonals and transition times}\label{v2:diagonals}

The diagonal argument for two $3$--points and a coarser time estimate
appear in \cite[Section~11]{BMNprior}. We use the angular and spectral
bounds of Theorem~\ref{v32:excess} to refine that estimate.

Here $\Omega$ is again smooth, bounded and strictly convex, and the trees have two
$3$--points. The four fixed end--points
$P_1,P_2,P_3,P_4$ are labeled in the counterclockwise order of $\partial \Omega$, with
indices modulo $4$. Exactly two topologies of planar trivalent trees with these
four end--points are compatible with this cyclic order, and we denote
them by $A$ and $B$. In each type the end--points attached to the same
$3$--point are consecutive. At regular times, an extended flow has
one of these two topologies, and Lemma~\ref{v15:transition} shows that
a standard transition exchanges them.

Let $X$ be the intersection of the two diagonals $[P_1,P_3]$ and $[P_2,P_4]$ of
the convex quadrilateral of the end--points, and let
\begin{equation}\label{v19:D}
a=|P_1-P_3|\,,\qquad b=|P_2-P_4|\,,\qquad D=a+b=\sum_{i=1}^4|X-P_i|\,.
\end{equation}
For a topology $T$ we denote by $\theta_T\in(0,\pi)$ the angle under which a pair
$\{P_i,P_{i+1}\}$ of end--points of $T$ is seen from $X$, that is, the angle between the
halflines from $X$ through $P_i$ and through $P_{i+1}$. The two pairs of $T$ are
seen under the same angle, and $\theta_A+\theta_B=\pi$. The number
$\beta=\min\{\theta_A,\theta_B\}\in(0,\frac\pi2]$ is the angle between the two
diagonals (see Figure~\ref{fig:diagonals}).

\begin{lem}\label{v32:Htwo}
Let $\Gamma\subseteq\overline \Omega$ be an embedded regular tree with two $3$--points and
with end--points $P_1,\dots,P_4$, such that $\Gamma\cap\partial \Omega=\{P_1,\dots,P_4\}$, and
let $T$ be its topology. Then
\begin{equation}\label{v32:HT}
H(\Gamma)^2=a^2+b^2+2ab\cos\Big(\theta_T-2\pi/3\Big)\,.
\end{equation}
We denote by $H_T$ the number $H(\Gamma)$, which depends only on the end--points and on
$T$. We have $H_T\leqslant D$, with equality if and only if
$\theta_T=2\pi/3$. Moreover
\begin{equation}\label{v32:Hstar}
\begin{gathered}
\max\{H_A,H_B\}=H_*\,,\qquad\min\{H_A,H_B\}<D\,,\\
\text{where}\quad H_*^2=a^2+b^2+2ab\cos\Big(\beta-\frac\pi3\Big)\,.
\end{gathered}
\end{equation}
In particular $H_*\leqslant D$, with equality if and only if $\beta=\frac\pi3$.
\end{lem}

\DiagonalsFigure

\begin{proof}
Let $\{P_i,P_{i+1}\}$ and $\{P_{i+2},P_{i+3}\}$ be the pairs of $T$, joined to the
$3$--points $Q$ and $Q'$ respectively. We denote by $e_r$ the curve of the end--point
$P_r$ and by $e_0$ the curve joining $Q$ and $Q'$.

\emph{Step 1: the cyclic order at the $3$--points.} We claim that the curves at $Q$
follow each other counterclockwise in the order $e_i$, $e_{i+1}$, $e_0$, and the
curves at $Q'$ in the order $e_{i+2}$, $e_{i+3}$, $e_0$. Let $A_i$ be the open arc
of $\partial \Omega$ from $P_i$ to $P_{i+1}$, in the counterclockwise direction, which
contains no end--point. By \cite[Lemma~2.20]{BMN1}, a component $R_i$ of $\Omega\sm\Gamma$ is
bounded by the Jordan curve $Z$ formed by $\overline{A_i}$ and by the path of
$\Gamma$ from $P_i$ to $P_{i+1}$, which consists of the curves $e_i$ and $e_{i+1}$,
while the boundaries of the other components do not contain both these curves. A
small ball centered at $Q$ is divided by the three curves into three sectors of
opening $2\pi/3$, each contained in one component, whose boundary contains
the two curves bounding the sector. Hence the sector bounded by $e_i$ and
$e_{i+1}$ lies in $R_i$, the other two sectors do not, and the interior angle of
$R_i$ at $Q$ is $2\pi/3$.

We orient $Z$ positively. Since $R_i\subseteq \Omega$, the arc $A_i$ is then traversed
in the counterclockwise direction of $\partial \Omega$, from $P_i$ to $P_{i+1}$, so that
the curves are traversed from $P_{i+1}$ to $Q$ and from $Q$ to $P_i$, and at the
corner $Q$, where the interior angle is $2\pi/3$, the direction of travel
turns to the left by the angle $\frac\pi3$. Let $\tau$ and $\tau'$ be the unit
tangents at $Q$ of $e_{i+1}$ and of $e_i$, pointing into the curves. The direction
of travel is $-\tau$ before $Q$ and $\tau'$ after $Q$, hence
$\tau'=-\mathrm R_{\pi/3}\tau$, that is, $\tau=\mathrm R_{2\pi/3}\tau'$:
counterclockwise, the curve $e_{i+1}$ follows the curve $e_i$. The same argument
applies at $Q'$, and the claim is proved.

\emph{Step 2: the computation.} We orient $e_0$ from $Q$ to $Q'$ and the other
curves toward the end--points, and we put $\omega=e^{2\pi i/3}$. The unit vectors
\[
u_{e_0}=1\,,\qquad u_{e_i}=\omega\,,\qquad u_{e_{i+1}}=\omega^2\,,\qquad
u_{e_{i+2}}=-\omega\,,\qquad u_{e_{i+3}}=-\omega^2
\]
form a system of reference directions, by Step~1 and
Lemma~\ref{v32:refprop}(b). Indeed, the corresponding vectors pointing into the
curves are $\omega$, $\omega^2$ and $1$ at $Q$, and $-\omega$, $-\omega^2$ and $-1$
at $Q'$. Both triples have zero sum, and their vectors follow each other
counterclockwise in the order in which they are written. The curves of the
end--points are oriented toward the end--points, so that $n_r=u_{e_r}$. With
$p=P_i-P_{i+2}$ and $q=P_{i+1}-P_{i+3}$, formula~\eqref{v32:H} gives
\[
H(\Gamma)=|\omega^2p+\omega q|=|p+e^{-2\pi i/3}q|\,.
\]
The vectors $p$ and $q$ have the directions of the halflines from $X$ through
$P_i$ and through $P_{i+1}$. The end--points are labeled counterclockwise, so the
counterclockwise angle from $p$ to $q$ is $\theta_T$, that is,
$q=|q||p|^{-1}e^{i\theta_T}p$, and
\[
H(\Gamma)^2=|p|^2+|q|^2+2|p||q|\cos\Big(\theta_T-2\pi/3\Big)\,.
\]
This is formula~\eqref{v32:HT}, because the numbers $|p|$ and $|q|$ are $a$ and
$b$, in one of the two orders.

\emph{Step 3: the consequences.} By formula~\eqref{v32:HT} we have
$H_T\leqslant a+b=D$, with equality if and only if the cosine is equal to one,
that is, $\theta_T=2\pi/3$. One of the angles $\theta_A$ and $\theta_B$ is
$\beta$ and the other one is $\pi-\beta$, and the corresponding cosines are
$\cos(\beta-2\pi/3)$ and $\cos(\beta-\frac\pi3)$. Since
$0<\beta\leqslant\frac\pi2$, we have
$|\beta-\frac\pi3|\leqslant2\pi/3-\beta<\pi$, so that
$\cos(\beta-2\pi/3)\leqslant\cos(\beta-\frac\pi3)$ and
$\cos(\beta-2\pi/3)<1$. This gives formulas~\eqref{v32:Hstar} and the last
assertion.
\end{proof}

We now compare the length of the network at a transition with $D$.

\begin{lem}\label{v19:diagonal}
The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item At every standard transition of a tree with two $3$--points, the length of
the limit network is at least $D$.
\item Let $y_j$ be the collapse points of a sequence of transitions, possibly
from different flows with the same four fixed end--points. If the lengths of the
limit networks tend to $D$, then $y_j\to X$ and the length measures of these
networks converge to the measure of the four segments $[X,P_1],\dots,[X,P_4]$,
each counted once.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Proof of (a).} At a singular time $t_k$, the interior curve has collapsed,
and each of the four surviving curves runs from the collapse point $y$ to a
different end--point. With $G(y)=\sum_{i=1}^4|y-P_i|$, the triangle inequality gives
\[
L(\SS_{t_k})\geqslant G(y)\geqslant|P_1-P_3|+|P_2-P_4|=D\,.
\]

\emph{Proof of (b).} The function $G$ has the unique minimizer $X$, since the
equality in the two triangle inequalities forces $y$ to lie on both diagonals.
Thus, if the lengths of the limit networks tend to $D$, then $G(y_j)\to D$, and
hence $y_j\to X$. The sum of the four nonnegative excesses of the lengths of the
curves over the lengths of their chords also tends to zero. For a constant--speed parametrization $\gamma_j:[0,1]\to\R^2$ of one
such curve, with length $\ell_j$ and chord vector $v_j=\gamma_j(1)-\gamma_j(0)$,
\[
 \int_0^1|\gamma_j'-v_j|^2\,\dd x=\ell_j^2-|v_j|^2\to0\,.
\]
The lengths are bounded, so the vanishing chord excess gives the displayed
limit. Integrating the derivative difference gives uniform closeness to the
chord, and constant--speed parametrization then gives weak convergence of the
curve--length measure to the corresponding segment. Summing over the four
curves proves the assertion.
\end{proof}

\begin{proposizione}\label{v32:times}
Let $\SS_t$, $t\in[0,T^*)$, be an extended flow of a tree with two $3$--points,
and let $L(t)$ be its length.
\begin{enumerate}[label=(\alph*)]
\item If $L(0)\leqslant D$, there is no standard transition. If $t_k$ is a
standard transition time, then $L(t)\geqslant D$ for $0\leqslant t\leqslant t_k$.
\item At each such time,
\[
 L(t_k)-D\leqslant(L(0)-D)\exp\!\bigg(-2\int_0^{t_k}\lambda_1(G_t)\,\dd t\bigg)
 \leqslant (L(0)-D)e^{-2\pi^2t_k/L(0)^2}\,.
\]
\item If $\beta\neq\pi/3$, every standard transition time $t_k$ satisfies
\begin{align}
 t_k&\leqslant\int_D^{L(0)}
      \frac{\dd\ell}{\min_{T=A,B}\Lambda_T(\ell)\ell\arccos^2(H_T/\ell)}
 \label{vnew:diag-time-spec}\\
 &\leqslant\frac1{\pi^2}\int_D^{L(0)}
       \frac{\ell}{\arccos^2(H_*/\ell)}\,\dd\ell\,. \label{v32:timebound}
\end{align}
\end{enumerate}
\end{proposizione}

\begin{proof}
The length is continuous and nonincreasing through the finitely many
restarts. Lemma~\ref{v19:diagonal}(a) gives $L(t_k)\geqslant D$, so the
initial exclusion when $L(0)<D$ and the assertion for $t\leqslant t_k$ follow.
Equality $L(0)=D$ would force stationary straight segments up to a first
transition by the length dissipation identity and the independent normal
projections at each $3$--point, as in Theorem~\ref{vnew:fixed-times}.

For $t\leqslant t_k$ and away from restarts,
\begin{equation}\label{v32:diffineq}
 -L'(t)=K(t)\geqslant 2\lambda_1(G_t)(L(t)-H_*)
                      \geqslant 2\lambda_1(G_t)(L(t)-D)\,.
\end{equation}
The gap is bounded above by $(10\pi/D)^2$ by placing a full sine wave on the
longest of the five curves, whose length is at least $D/5$. Integrating across
the regular intervals gives (b), by Proposition~\ref{vnew:tree-gap}. If
$\beta\neq\pi/3$, we take the threshold $d_A=d_B=D$ in the proof of
Theorem~\ref{vnew:fixed-times}, using Lemma~\ref{v19:diagonal}(a) and
$H_T\leqslant H_*<D$ from Lemma~\ref{v32:Htwo}.
\end{proof}

The integrand in inequality~\eqref{v32:timebound} is strictly smaller than the integrand
obtained using just inequality~\eqref{v32:excess-eq} with the total length constant.
That calculation gives
\begin{align*}
 \frac1{2\pi^2}\int_D^{L(0)}\frac{\ell^2}{\ell-H_*}\,\dd\ell
 =\frac1{2\pi^2}\Bigg(&\frac{L(0)^2-D^2}{2}+H_*(L(0)-D)\\
 &+H_*^2\log\frac{L(0)-H_*}{D-H_*}\Bigg)\,.
\end{align*}

\begin{oss}\label{v32:critical}
For a topology $T$, let $m_T$ be the minimum of the lengths of the trees with straight segments, possibly of zero length, with the end--points $P_1,\dots,P_4$ and
the topology $T$, that is, the number $m(\Gamma)$ of
Subsection~\ref{v32:refsub}. We have $m_T\leqslant D$, since we can put the two
$3$--points at $X$. If $\theta_T\geqslant2\pi/3$, then $m_T=D$. Indeed, let
$v_r$ be the unit vector with the direction of $P_r-X$, so that
$v_{r+2}=-v_r$, and let the $3$--points joined to $\{P_i,P_{i+1}\}$ and to
$\{P_{i+2},P_{i+3}\}$ be placed at the points $x$ and $x'$. Since
$|x-P_r|\geqslant\langle v_r\,\vert\,P_r-x\rangle=|P_r-X|-\langle v_r\,\vert\,x-X\rangle$, the
length of the corresponding tree with straight segments is at least
\[
D-\langle v_i+v_{i+1}\,\vert\,x-x'\rangle+|x-x'|\geqslant D+\big(1-|v_i+v_{i+1}|\big)\,|x-x'|
\geqslant D\,,
\]
because $|v_i+v_{i+1}|=2\cos(\theta_T/2)\leqslant1$. Therefore, if
$\beta<\frac\pi3$ and $T$ is the topology with $\theta_T=\pi-\beta$, we have
$H_T<m_T=D$. By Theorem~\ref{v32:conv}(a), no flow with this topology is
smooth for all times. The positive gap $D-H_T$ bounds the length excess
above $H_T$ from below up to a standard transition, as used in
inequality~\eqref{v32:timebound}. The equality $H_*=D$
holds only in the critical configuration $\beta=\frac\pi3$, in which the two
diagonals form a standard cross centered at $X$. In this case
inequality~\eqref{v32:timebound} is not available. Finiteness nevertheless
follows from Theorem~\ref{v3:thmI}, with no separate critical--angle argument
needed. The critical configuration may have a degenerate straight limit,
whose embeddedness is covered by Corollary~\ref{v5:limit-embedded}.
Proposition~\ref{vnew:critical-delay} below gives arbitrarily late first
transitions at fixed initial length in the critical configuration.
\end{oss}

\subsection{The critical angle and sharp transition times}\label{vnew:critical-times-sec}

\begin{Teorema}\label{vnew:critical-log}
Let a strictly convex labeled quadrilateral tend vertexwise in cyclic order
to a strictly convex quadrilateral of diagonal angle $\pi/3$, with
$\beta\neq\pi/3$ along the family. For each quadrilateral let $X$ be its diagonal
intersection, let $g=D-H_*>0$, and let $\nu_X$ be the Kirchhoff--Neumann gap
of the abstract four--arm star with lengths $|P_i-X|$. For any extended flow
as in Proposition~\ref{v32:times} with $L(0)\leqslant B$, every standard
transition time satisfies
\begin{equation}\label{vnew:critical-coeff}
 t_k\leqslant\frac{1}{2\nu_X}\log\frac{D}{g}+C\,.
\end{equation}
The constant and the neighborhood in which the bound holds depend only on
$B$ and the limiting quadrilateral.
\end{Teorema}

\begin{proof}
The four star arms stay in a compact subinterval of $(0,+\infty)$. By
Lemma~\ref{v32:Htwo}, $g\to0$. One type, whose paired angle tends to
$2\pi/3$, uniquely realizes $H_*$. The other type satisfies $D-H_T\geqslant c_0>0$
uniformly. Up to the designated transition time, $D\leqslant L\leqslant B$ and
$z=L-H_*\geqslant g$.

On a regular slice of the maximizing type let $x$ be the $3$--point placement.
We compare it with $x^c=(X,X)$, whose chord sum is $D$. Using the maximizing
reference directions $w_e$, the sum of the chord deficits
$|d_e|-\langle w_e\,\vert\,d_e\rangle$ is bounded by $z$ at $x$ and equals $g$ at $x^c$.
The perpendicular components satisfy
$|\langle w_e^\perp\,\vert\,d_e\rangle|^2\leqslant2|d_e|(|d_e|-\langle w_e\,\vert\,d_e\rangle)$.
The inverse bound for $A$ in Lemma~\ref{vnew:fixed-gap} gives
\[
 |x-x^c|\leqslant c_T\big(\sqrt{2Bz}+\sqrt{2Dg}\big)\,.
\]
The constant is uniform since the reference directions on a fixed plane
type are unique up to common rotation. Each length exceeds its chord by at
most $z$, so all five length errors relative to the four star arms and a
zero connector are at most $z+2|x-x^c|$. Lemma~\ref{vnew:gap-contraction} gives
$\lambda_1(G_t)\geqslant\nu_X-C_1\sqrt z$ for small $z$, with uniform $C_1$.

By the sine test on one arm and Proposition~\ref{vnew:tree-gap}, $\nu_X$ is
bounded above and bounded away from zero. On the other type, $K$ is at least
$2\pi^2c_0/B^2$. There is therefore a uniform $z_0>0$ such that, on both types
when $g\leqslant z\leqslant z_0$,
\[
 -z'=K\geqslant 2z(\nu_X-C_1\sqrt z)\,,\qquad
 \nu_X-C_1\sqrt z\geqslant\nu_X/2\,.
\]
For $z\geqslant z_0$ the lower bound $2\pi^2 z_0/B^2$ on $K$ bounds the time
in this range by $B^3/(2\pi^2z_0)$. After shrinking the neighborhood so that
$g<z_0$, the duration in the small range is at most
\[
 \int_g^{z_0}\frac{\dd z}{2z(\nu_X-C_1\sqrt z)}
 \leqslant \frac1{2\nu_X}\log\frac{z_0}{g}
             +C_2\int_0^{z_0}z^{-1/2}\,\dd z\,.
\]
The integrable error follows by subtracting $1/(2\nu_X z)$. The changes of
variable telescope because length is continuous through restarts. Since $D$
stays bounded above and away from zero, replacing $z_0$ by $D$ in the
logarithm changes only the uniform constant.
\end{proof}

\begin{corollary}\label{vnew:sharp-rectangles}
For rectangles the coefficient in inequality~\eqref{vnew:critical-coeff} is
$D^2/(8\pi^2)$. For the rectangles with end--points
$(\pm(1/\sqrt3-\eps/2),\pm1)$, $\eps\downarrow0$, every standard transition
of an extended flow with bounded initial length satisfies
\[
 t_k\leqslant\frac{8}{3\pi^2}\log\frac{D}{D-H_*}+O(1)\,.
\]
The coefficient $8/(3\pi^2)$ is optimal for this family. There are smooth
compatible initial trees of bounded length for which the first transition
occurs at $(8/(3\pi^2))\log(D/(D-H_*))+O(1)$.
\end{corollary}

\begin{proof}
The four arms have length $D/4$, so Proposition~\ref{vnew:example-gaps} gives
$\nu_X=4\pi^2/D^2$. In the stated family, $D=8/\sqrt3+O(\eps)$ and
$\beta=\pi/3-3\eps/4+O(\eps^2)$. Since the diagonals have equal lengths,
Lemma~\ref{v32:Htwo} gives $H_*=D\cos((\beta-\pi/3)/2)$. In particular
$g=D-H_*$ is comparable to $\eps^2$, so the $O(\eps)$ error in the coefficient
contributes a bounded term. The coefficient from the total length estimate
preceding this subsection instead tends to $32/(3\pi^2)$.

For matching examples we put $c=1/\sqrt3$, $q=\pi/2$, and
$\mu=3\pi^2/16$. We use the signed graph solution of Lemma~\ref{vnew:signed}
with $u(y,0)=a_0\cos(qy)$, where $a_0>0$ is fixed and sufficiently small,
and take the arm
$X(y,s)=cy-\eps/2+u(y,s)$ on $0\leqslant y\leqslant1$. We reflect it in the
coordinate axes and join the two $3$--points by a horizontal curve while
$X(0,s)>0$. The signed equation is unchanged by the constant shift.
Writing $\phi=\cos(qy)$, we have $|q^2A(a\phi')-\mu|\leqslant C a$ for small
$a>0$. Thus $a_-(s)\phi$ and $a_+(s)\phi$ are respectively a subsolution
and a supersolution, where
$a_\pm'=-\mu a_\pm\pm C a_\pm^2$ and $a_\pm(0)=a_0$. Both amplitudes are
comparable to $e^{-\mu s}$, uniformly in $s\geqslant0$, by explicit
integration of the scalar equations. Comparison at $y=0$ gives
$c_1e^{-\mu s}\leqslant u(0,s)\leqslant c_2 e^{-\mu s}$ with $c_1,c_2>0$.
The first contact $u(0,s)=\eps/2$ occurs at
$s=\mu^{-1}\log(1/\eps)+O(1)=(8/(3\pi^2))\log(D/g)+O(1)$.

By the slope bound in Lemma~\ref{vnew:signed}, $X_y>c/2$ at all times. Before
contact the four arms lie in separate quadrants inside the rectangle and
have lengths at least one. The rectangle lies in the closed circumscribed ball and
meets its boundary only at the end--points. We take any fixed positive signed slice
before contact, for all sufficiently small $\eps$, as the compatible physical
initial data. Its length stays bounded uniformly. The only collapsing curve
is the horizontal one, so this is the first standard transition and the
claimed time changes only by a bounded amount.
\end{proof}

At the critical angle we use the same signed equation to prescribe the
first collision time while keeping the initial length fixed.

\begin{proposizione}\label{vnew:critical-delay}
We fix the end--points $(\pm1/\sqrt3,\pm1)$ in their circumscribed ball and $D=8/\sqrt3$.
For every sufficiently small fixed $\delta>0$, every sufficiently large
positive time is the first interior collapse time of some smooth compatible
tree with these end--points, the same initial topology, and initial length
exactly $D+\delta$. Each of these collapses is transversal.
\end{proposizione}

\begin{proof}
In the signed graph construction use $X(y,s)=cy+u(y,s)$ and initial data
\[
 u(y,0)=a\big(\cos(3qy)+z\cos(qy)\big)\,,\qquad |z|\leqslant b\,,\quad 0<b<1/2\,,
\]
with $c,q,\mu$ as in the proof of Corollary~\ref{vnew:sharp-rectangles}.
For small $a$, Lemma~\ref{vnew:signed} gives $X_y>c/2$ and smooth dependence
at positive times. At $a=0$, the extended quotient $u/a$ is the mixed
heat solution
\[
 V_z(y,s)=e^{-9\mu s}\cos(3qy)+z e^{-\mu s}\cos(qy)\,.
\]
We choose $\tau>0$ with $e^{-8\mu\tau}>b$. Then $j(\tau)=u(0,\tau)>0$ uniformly
in $z$ for all sufficiently small $a>0$. We choose $s_0>\tau$ with
$3e^{-8\mu s_0}<b/2$. For $z=\pm b$ the solutions at $s_0$ have strict
respective signs on $[0,1)$, uniformly for small $a$. Indeed,
$|\cos(3qy)|\leqslant3\cos(qy)$ and $\cos(qy)\geqslant1-y$. The convergence
$u/a\to V_z$ in $C^1$ and the common zero trace at $y=1$ preserve the sign
up to that end--point. The maximum principle preserves the signs for $s\geqslant s_0$.

We take the compatible slice at $\tau$ as physical time zero. With
$f(p)=\sqrt{1+(c+p)^2}$ its length is
\[
 4\int_0^1 f(u_y(y,\tau))\,\dd y+2j(\tau)
 =D+2f''(0)a^2\int_0^1|\partial_y V_z(y,\tau)|^2\,\dd y+O(a^3)\,.
\]
Here $4f'(0)=2$ cancels the entire term linear in $u_y$ by the boundary
condition. The quadratic coefficient is uniformly positive by orthogonality.
By smooth dependence, the quotient of the length excess by $a^2$ extends
smoothly and positively across $a=0$. Solving $a\sqrt{(L-D)/a^2}=\sqrt{\delta}$
by the implicit function theorem gives a continuous small $a(z)>0$, uniform
in $|z|\leqslant b$, with length exactly $D+\delta$. Now we fix any $S>s_0$.
The signs at $z=\pm b$ and continuity in $z$ give a solution with $j(S)=0$.

To show that this is the first zero and that it is transversal, we freeze that
solution and put $B(y,s)=A(u_y(y,s))$. Let $v$ solve $v_s=Bv_{yy}$ with the
same mixed boundary conditions and initial value $\cos(qy)$. It is positive
for $y<1$ by the maximum principle, including at the Neumann end--point.
For $0<x<y<1$, we put $P(x,y,s)=u(x,s)v(y,s)-u(y,s)v(x,s)$. Then
\[
 P_s=B(x,s)P_{xx}+B(y,s)P_{yy}\,.
\]
The determinant vanishes on the diagonal and at $y=1$, and $P_x=0$ at $x=0$.
Reflecting evenly across $x=0$ gives a Dirichlet problem on the doubled
triangle, with continuous uniformly elliptic coefficients. The determinant
is initially positive in the open triangle because
$\cos(3qy)/\cos(qy)=4\cos^2(qy)-3$ is strictly decreasing. The mixed boundary
maximum principle and its strong form give $P>0$ inside. A zero at
$x=0<y<1$ would contradict the boundary point lemma and the zero Neumann
trace there. Thus if $j(s)=0$, then $u(y,s)<0$ for $0<y<1$. The strict
maximum principle and the Neumann condition give $j<0$ at every later time.
Consequently $j>0$ from $\tau$ until $S$.

For strict transversality, $w=u/v$ is strictly decreasing on $0\leqslant y<1$
by the determinant inequality. It satisfies
$w_s=B w_{yy}+2B(v_y/v)w_y$ and $w_y(0,s)=0$. Near $y=0$ on positive--time
slabs the coefficients are smooth and uniformly parabolic. The derivative
$p=w_y\leqslant0$ solves the linear equation obtained by differentiating
this equation. The strong maximum principle gives $p<0$ at interior points
near $0$, since strict decrease rules out vanishing on any interior interval.
The boundary point lemma gives $p_y(0,S)<0$, as is also seen after absorbing
a bounded zeroth--order coefficient by multiplication by a time exponential.
Hence $j'(S)=B(0,S)v(0,S)p_y(0,S)<0$. With the slope bound, the reflected
network stays regular and embedded until $S$, and only its horizontal
connector collapses. Ordinary geometric uniqueness identifies this
incoming flow with the extended flow on its first regular interval.
Since the physical time is $S-\tau$, the conclusion holds for every
sufficiently large time.
\end{proof}

\section*{Acknowledgments}
The authors are members of INdAM--GNAMPA. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.

\clearpage
\renewcommand{\baselinestretch}{0.96}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}